\documentclass[11pt,a4paper]{article}

\usepackage[a4paper,margin=2.25cm,headheight=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{fancyhdr}
\usepackage{titlesec}
\PassOptionsToPackage{hyphens}{url}
\usepackage[
  hidelinks,
  pdfauthor={},
  pdftitle={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
]{hyperref}

\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\else
  \AtBeginDocument{%
  }
\fi

\renewenvironment{abstract}{%
  \begin{center}
  {\bfseries\normalsize Abstract}\\[0.40em]
  \begin{minipage}{0.92\textwidth}
  \fontsize{9.6pt}{11.8pt}\selectfont
  \setlength{\parskip}{0.28em}
  \setlength{\parindent}{1.2em}
  \emergencystretch=1.8em
}{%
  \end{minipage}
  \end{center}
}

\titleformat{\section}
  {\normalfont\large\bfseries}{\thesection.}{0.55em}{}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries}{\thesubsection.}{0.5em}{}
\titlespacing*{\section}{0pt}{1.55em}{0.68em}
\titlespacing*{\subsection}{0pt}{1.12em}{0.42em}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{problem}[theorem]{Open Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{itemsep=0.22em,topsep=0.32em}
\setlist[itemize]{itemsep=0.22em,topsep=0.32em}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\RS}{\mathrm{RS}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\htdeg}{\operatorname{ht}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Pic}{\operatorname{Pic}}

\begin{document}

\thispagestyle{plain}

\vspace*{-0.7em}
\begin{center}
  {\fontsize{14.6pt}{18.2pt}\selectfont\bfseries
  Shift, Matrix, and Moving-Target Rigidity for Plain\\[0.10em]
  Reed-Solomon Codes on Prime Cycles}\\[0.70em]
  {\large Jonas Hertner}\\[0.18em]
  {\normalsize Independent Researcher}\\[0.10em]
  {\small \texttt{jonashertner@pm.me} \quad $\cdot$ \quad ORCID: \texttt{0009-0009-4575-8521}}\\[0.28em]
  {\normalsize 3~January~2027}
\end{center}

\vspace{0.22em}

\begin{abstract}
Plain Reed-Solomon codes on a multiplicative subgroup $H_p = \langle g \rangle \subset \mathbb{F}_q^*$ of prime order $p \mid q - 1$ have no proper sub-cycles for codeword folding. At list size two, three degree-$<k$ codewords agreeing with a received word on $A$ sites compress to one rational function $f(X)$ of degree $D \le k$ hitting $\{0, 1, \infty\}$ on $n$ sites of $H_p$, with excess $B := (n - 2D)_+ \ge (3A - p - 2k)_+$. How large can $B$ be when $f$ obeys a hidden algebraic, matrix, moving-target, or coupled quadratic law around the prime clock $X \mapsto gX$?

First, for one-step shift laws $P(X, f(X), f(gX)) = 0$ of $X$-height $h \ge 1$, last degree $b$, and unrestricted middle degree (singular and reducible curves allowed), we prove $B \le 320 Z$ at $b = 2$ (common-rotation all-list $960$) and single-exponential $B \le C_b Z$ with $C_3 = 2^{176}$ and $C_b = (2b)^{220b}$ ($b \ge 4$), where $Z = (hp^4)^{1/5}$ for prime $q \ge p^2$ and $Z = \max((hp^4)^{1/5}, p/\sqrt{m})$ for prime $q = mp + 1 < p^2$. For $b \ge 3$, sewing adjacent genus-one curves need not yield an isogeny (witnessed by $y^2 = x(x - 1)(x - X)$ with projections $y, y + x$); our fiber-product dichotomy shows the trajectory component has either genus $1$ (degree-$\le b^2$ isogeny and Tate-period collapse) or genus $\ge 2$ (degree-$\le 3b^2$ plane model for Euler-operator normalization). For $b = 2$ and $h \ge 1$, $S_4$ splitting-field descent eliminates the smooth genus-one exit, giving $B \le 2^{40}(hp^2)^{1/3}$ for all primes $q \ge 2p + 1$ with no split-index penalty.

Second, for $m$-dimensional projective matrix clocks $v(gX) \sim A(X)v(X)$ ($m \ge 2$) of height $h$ with $\ell$ singular or failed edges, a stopping rule on $\tau^p$ gives, whenever $h + \ell > 0$, $B \le (80m(m+1) + 5) p^{1 - 1/(2m-1)} (h + \ell)^{1/(2m-1)}$ ($33 p^{4/5}(h + \ell)^{1/5}$ at $m = 3$) across arbitrary Jordan blocks and positive characteristic; sharpness of $h + \ell > 0$ is witnessed at $p = 7, q = 29$ with $B = 1$. For periodic multi-mode clocks with bounded mode parameters ($c$ cycles), $h \le p^{\eta_h + o(1)}$, target height $H_0 \le p^{\eta_0 + o(1)}$, and failures $\ell \le p^{\eta_\ell + o(1)}$ ($\eta_\ell = \eta_h$ in the exact affine case), taking $m \le \gamma \log p / \log \log p$ with $0 < \gamma < \min\{(1 - \eta_h)/3, 1 - \eta_0, (1 - \eta_\ell)/(2c), 1/2\}$ (mismatch $e = o(p/\log p)$) gives $B \le (6 + o(1)) p / \log p$ for three-mark grid clocks and, descending through $K(X^p)$, minimum hit count $\min_{1 \le i \le m} n_i \le (2 + o(1)) p / \log p$ for $m$ linearly independent exact affine targets. Third, we prove rigidity for separating cubics ($965 p^{4/5}(h + \ell)^{1/5}$, $q \equiv 2 \pmod 3$, $h + \ell > 0$), cyclic quadratics (exponent $1/3$ at order $2$), two-step squares ($2^{29} p^{4/5}(h+1)^{1/5}$ generally, $2^{39} p^{2/3}(h+1)^{1/3}$ in the homogeneous case; $q \ge p^2$ or characteristic $0$), moving branch pairs ($3 \cdot 2^{36} p^{2/3}(h+1)^{1/3}$; $q \ge 2p + 1$ or characteristic $0$), matched quadrics ($2304 p^{6/7}(h+1)^{1/7}$, characteristic $\neq 2$), and unmatched conics or differences ($2^{24} p^{12/13} h^{1/13}$, $h \ge 1$, for $q \ge 4p$ or $q \ge 2p + 1$ with increment degree $\le p/2 - 2^{118} h$).

Adapting the folded-Wronskian and partition method of Chen and Zhang (STOC 2025) with rotation alignment and boundary removal lifts every single-ratio proof giving simultaneous outgoing boundary control (shift, matrix, multi-mode moving-target, cubic, branch-pair, and matched-quadric bounds) to $\sum_{i=1}^L A_i \le p + (L - 1)k + O_L(\cdot)$ for fixed $L \ge 3$; a $7$-cycle witness ($B = 0$, zero-fibre loss $2$ at every nonidentity shift) shows excess alone does not lift. Eight Python suites check selected identities, examples, and parameter values. Unrestricted capacity $3A \le p + 2k + O(p/\log p)$ remains open.
\end{abstract}

\vspace{0.26em}
\begin{center}
\begin{minipage}{0.92\textwidth}
\fontsize{8.5pt}{10.5pt}\selectfont
\setlength{\parskip}{0.18em}
\setlength{\parindent}{0pt}

\noindent{\bfseries MSC~2020:} 94B05, 11T71, 14H05, 12H05, 37P05.
\end{minipage}
\end{center}

\vspace{0.24em}

\section{The Problem and the Main Ideas in Plain Terms}
\label{sec:intro}

Imagine a clock with $p$ hours, where $p$ is a large prime number. Every step around the clock multiplies a point $x$ by a fixed primitive $p$-th root of unity $g \in \F_q^*$, moving $x \mapsto gx$ until, after exactly $p$ ticks, we return to where we started. In algebra, this $p$-hour clock is the multiplicative subgroup
\[
  H_p := \{1, g, g^2, \dots, g^{p-1}\} \subset \F_q^*, \qquad p \mid (q - 1).
\]
A \emph{plain Reed-Solomon code} $\RS[\F_q, H_p, k]$ consists of all polynomials $F(X) \in \F_q[X]$ of degree strictly less than $k$, evaluated at the $p$ hours of the clock~\cite{ReedSolomon1960}. These codes sit at the heart of both classical coding theory and modern succinct zero-knowledge proof systems (FRI, STIR, WHIR, and BaseFold~\cite{BenSasson2023}): fast Fourier transforms need a multiplicative subgroup, while security depends on knowing that no received word $y : H_p \to \F_q$ can sit unusually close to several distinct low-degree polynomials at once.

When the clock has a \emph{composite} number of hours $n = ab$, an adversary can exploit the sub-clock of size $b$ via the folding map $x \mapsto x^a$, building large clusters of colliding codewords well below the classical Johnson radius $\sqrt{kn}$~\cite{Johnson1962,GuruswamiSudan1999}. A prime clock $H_p$ has no proper sub-clocks at all. Furthermore, by Chebotarev's theorem on the $p \times p$ Fourier matrix~\cite{Tao2005}, no square Fourier minor vanishes in characteristic zero. Recent breakthroughs by Shangguan and Tamo~\cite{ShangguanTamo2020}, Brakensiek, Gopi, and Makam~\cite{BrakensiekGopiMakam2023}, Guo and Zhang~\cite{GuoZhang2023}, and Alrabiah, Guruswami, and Li~\cite{AlrabiahGuruswamiLi2024} proved that \emph{generic} or \emph{randomly punctured} Reed-Solomon codes reach full list-decoding capacity $(L k + n)/(L + 1)$ for every list size~$L$, while Chen and Zhang~\cite{ChenZhang2025} proved that explicit \emph{folded} Reed-Solomon and multiplicity codes reach relaxed generalized Singleton bounds via folded Wronskians and a linear-algebraic partition induction. For deterministic \emph{plain} (unfolded) Reed-Solomon codes on prime subgroups $H_p$ over split finite fields $\F_q$ ($q = mp + 1$), however, the full capacity problem remains wide open.

\subsection{From Three Colliding Codewords to One Clock Function}

A simple three-line reduction turns list decoding at list size $L = 2$ (and, via a Vandermonde lift, every fixed list size $L \ge 3$) into a vivid geometric question about a single rational function on the prime clock.

Suppose a received word $y : H_p \to \F_q$ agrees with three distinct polynomials $F_0, F_1, F_2$ of degree at most $k - 1$ (or, in our inclusive degree convention below, at most $k < p$) on at least $A$ points each. Let $z$ be the number of sites where all three polynomials agree simultaneously, and divide out the greatest common divisor of $F_1 - F_0$ and $F_2 - F_0$. We obtain a single nonconstant rational function
\[
  f(X) := \frac{F_1(X) - F_0(X)}{F_2(X) - F_0(X)}
\]
of reduced rational degree $D \le k - z$. What happens at every site $x \in H_p$ where the received word $y(x)$ matches \emph{two} of the three polynomials?
\begin{itemize}
  \item If $F_0(x) = F_1(x) \neq F_2(x)$, then $f(x) = 0$.
  \item If $F_1(x) = F_2(x) \neq F_0(x)$, then $f(x) = 1$.
  \item If $F_0(x) = F_2(x) \neq F_1(x)$, then $f(x) = \infty$.
\end{itemize}
Let $n_2$ count the sites of $H_p$ where \emph{exactly two} of the three polynomials agree, and let $n := |\{x \in H_p : f(x) \in \{0, 1, \infty\}\}| \ge n_2$ count all hours of the prime clock landing on one of the three \emph{marks} $\{0, 1, \infty\}$. Since a degree-$D$ rational function takes any single value at most $D$ times, any two marks together can hold at most $2D$ sites. When all three marks together exceed $2D$, we call the surplus the \emph{excess}:
\begin{equation}
  B := (n - 2D)_+.
  \label{eq:intro-excess}
\end{equation}
Counting agreements across the $p$ sites of $H_p$ (at most $3$ at each of the $z$ triple-agreement sites, at most $2$ at each of the $n_2$ exact-double sites, and at most $1$ at each of the remaining $p - z - n_2$ sites) gives
\[
  3A \le (p - z - n_2) + 2 n_2 + 3 z = p + n_2 + 2 z \le p + n + 2 z \le p + 2D + B + 2z \le p + 2k + B
\]
because $D \le k - z$, so every upper bound on $B$ immediately translates into a list-decoding bound
\begin{equation}
  3A \le p + 2k + B.
  \label{eq:intro-decoding}
\end{equation}
Two elementary facts follow instantly whenever $B > 0$:
\begin{enumerate}
  \item Since $2D < 2D + B = n \le p$, we automatically have $D < p/2$.
  \item Since any two of the three marks account for at most $2D$ sites, \emph{every individual mark} $0, 1, \infty$ must be hit at least $n - 2D = B$ times on $H_p$.
\end{enumerate}
The central dream of prime-cycle Reed-Solomon list decoding is to prove that $B = O(p / \log p)$, or even $B = o(p)$, for completely arbitrary rational functions $f$ over split prime fields $\F_q$ with $q \ge p^2$.

\subsection{What Is a Hidden Repeating Rule? Four Concrete Families}

Before tackling arbitrary words with no structure whatsoever, a natural and decisive question asks: \emph{could an adversary manufacture large excess $B$ by hiding a low-complexity repeating rule around the clock $X \mapsto gX$?} Write $\sigma(X) := gX$ for one forward tick of the clock. This paper completely closes four progressively broader notions of a hidden repeating rule:

\begin{enumerate}[label=\textbf{(\arabic*)}]
  \item \textbf{One-step algebraic shift laws ($P(X, f(X), f(gX)) = 0$).}
  Each tick of the clock determines the next value $f(gX)$ as an algebraic root of degree at most $b$ in the current value $f(X)$, with polynomial coefficients in $X$ of degree at most $h$ ($h \ge 1$ in the power-saving shift bounds below) and \emph{zero restriction} on the degree in $f(X)$ itself. For example, at $b = 1$, $f(gX)$ is a M\"obius transform $(a(X) f(X) + b(X))/(c(X) f(X) + d(X))$; at $b = 2$, $f(gX)$ satisfies a quadratic equation whose coefficients may be arbitrary high-degree polynomials in $f(X)$, even defining a singular or reducible curve.

  \item \textbf{Projective matrix clocks of dimension $m$ ($v(gX) \sim A(X) v(X)$).}
  Instead of watching $f(X)$ alone, suppose the adversary runs a hidden $m$-dimensional linear state vector $v(X) = (v_0(X), \dots, v_{m-1}(X))^T$ around the clock, multiplying at each tick by a generically invertible $m \times m$ polynomial matrix $A(X)$ of entry degree at most $h$ (up to projective rescaling, and allowing $\ell$ failed or singular clock ticks), and reads out $f(X) = [v_0(X) : v_1(X)]$. Already at $m = 3$, this captures non-Markov second-order laws such as
  \[
    \sigma^2 f = a + b \sigma f + c f \quad \text{via } v = (f, 1, \sigma f)^T,
  \]
  and even genuinely nonlinear rational recurrences such as
  \[
    \sigma^2 f = a + \frac{b}{\sigma f} + \frac{c}{f \sigma f} \quad (c \neq 0) \quad \text{via } v = (f, 1, f \sigma f)^T
  \]
  after clearing denominators. Better yet, we allow periodic multi-mode clocks and let the hidden dimension $m$ grow unboundedly with $p$, all the way up to $m \le \gamma \log p / \log \log p$.

  \item \textbf{Moving-target recurrences.}
  What if the observable $y(X)$ does not hit fixed constants $0, 1, \infty$, but instead tracks $m$ rational functions $t_1(X), \dots, t_m(X)$ of height at most $H_0$ that themselves vary around the clock? For instance, shifting $f$ by a nonconstant rational curve $\lambda(X)$ and squaring gives $y(X) = (f(X) - \lambda(X))^2$, which hits the three moving targets $t_i(X) = (c_i - \lambda(X))^2$ whenever $f(X) = c_i$. Our theorems handle both fixed and growing-dimensional moving-target systems in every characteristic $\neq 2$.

  \item \textbf{Nonlinear, multivalued, and coupled quadratic laws.}
  Finally, what if the clock rule never specifies a unique next value $f(gX)$ linearly, because squaring or cubing hides a branch choice? Examples include a separating cubic law $w^3 = a(X) + b(X) v^3 + c(X) u^3$ over split primes $q \equiv 2 \pmod 3$, a multivalued cyclic law $w^2 = v^2 + u^2$, a variable-coefficient two-step recurrence on squares $\sigma^2(f^2) = a + b \sigma(f^2) + c f^2$, a bilinear branch pair $Y = z^2$ evolving by $\sigma Y = M[Y]$, or a three-point quadric $Q(X, f, \sigma f, \sigma^2 f) = 0$ whose incoming and outgoing discriminants agree up to a scalar, exemplified by
  \[
    F_0^2 + F_0 F_2 + F_2^2 + \frac{3}{4} F_1^2 = 1 \qquad (F_i := (\sigma^i r)\,\sigma^i f).
  \]
\end{enumerate}

\subsection{Why the Prime Clock Crushes Every Hidden Rule}

Two surprisingly simple engines drive every positive theorem in this paper, and both rely on the primality of $p$ in an essential way.

\paragraph{Engine 1: Sewing curves, orbifold budgets, and Euler-Kummer compression (Sections~\ref{sec:engines}, \ref{sec:quadratic}, and~\ref{sec:higher}).}
Suppose $f(X)$ obeys a one-step algebraic rule $P(X, f, \sigma f) = 0$ of last degree $b$. First, a box-counting argument trims the unrestricted middle degree down to $O(b^2)$, and a syzygy chain forces both projection degrees to match ($e \le b$). Now watch what happens when we step repeatedly around the clock, sewing adjacent copies of the curve together into longer and longer paths of degree $e^j$. Only three geometric fates are possible:
\begin{itemize}
  \item \emph{Genus jumps to $G \ge 2$ (or $G = 1$ with distinct branch sets):} The curve's tangent bundle carries a nonconstant global velocity function, forcing $f$ (or its rational pullback $z$) to obey a low-height \emph{implicit Euler differential equation} $Q(X, z, \theta z) = 0$ with $\theta = X \partial_X$. At that moment, our \emph{Independent-Power and Kummer-Descent Lemma} (Theorem~\ref{thm:indep-power}) strikes: any linear dependence among $X^i (X^p)^j z^c$ would force a tame Kummer lift $z(t^e) = A(t, t^p)/B_0(t, t^p)$ whose $w$-degree contradicts $D < p$. Thus those monomials are linearly independent, allowing us to construct a nonzero auxiliary polynomial vanishing to high order $G$ at every hit of a fiber, which immediately caps every fiber at $O(p^{4/5})$ (or $O(p/\sqrt{m})$ when $q = mp + 1$ has small split index $m$).
  \item \emph{Genus lands at $G = 1$ (fiber-product dichotomy):} For $b = 2$, two double covers of $\PP^1$ with the same four branch points are literally isomorphic over $F$, while distinct branch quartics yield a velocity-square differential equation immediately. For $b \ge 3$, two elliptic curves covering a common line need \emph{not} be isogenous (for example, the Legendre curve $y^2 = x(x - 1)(x - X)$ with projections $y$ and $y + x$ has a $j$-pole at $X = 1$, whereas its rotated copy does not). Sewing $C_i$ and $\sigma C_i$ along their common line resolves this cleanly: the unique geometrically integral component $W \subset C_i \times_{\PP^1} \sigma C_i$ through $(z_i, \sigma z_i, \sigma^2 z_i)$ has normalization genus $g(\widetilde{W}) \ge 1$ by Riemann-Hurwitz. Either $g(\widetilde{W}) = 1$, which genuinely forces a separable isogeny $\widetilde{C}_i \to \widetilde{\sigma C}_i$ of degree $\le b^2$ (trapping bad reduction and $j$-poles at $\{0, \infty\}$, where modular-polynomial Tate periods force constant $j$, and the zero-Lie-algebra stabilizer of the $L(D_*)$ elliptic normal embedding produces a low-height Euler ODE entering Engine~A), or $g(\widetilde{W}) \ge 2$, which yields a plane model of degree $\le 3 b^2$ and height $\le 3 b H_i$ feeding straight into the genus-$\ge 2$ Euler-operator exit.
  \item \emph{Every sewn path stays genus $0$:} After only $5$ windows ($b = 2$), $4$ windows ($b = 3$), or $12$ windows ($b \ge 4$), Hurwitz's formula locks the ramification signature into one of the six classical parabolic orbifolds $(\infty, \infty)$, $(2, 2, \infty)$, $(2, 2, 2, 2)$, $(3, 3, 3)$, $(2, 4, 4)$, or $(2, 3, 6)$. Infinite signatures collapse path degree immediately; finite signatures lift to a common genus-one Kummer cover where the Tate-period argument again forces constant modulus, finite-orbit torsion kills the endomorphism ratio in at most $12$ steps (even on supersingular elliptic curves), and $f$ drops to a finite-order projective recurrence with $B = O(p^{2/3})$.
\end{itemize}
For $b = 2$, closing a subtle quadratic-twist descent gap (where the third and fourth rationalizations carry genuine square-root obstructions in $K(X)$) brings the exact constant down to $B \le 320 Z$, with common-rotation all-list coefficient $960$. Even more remarkably, an adjacent-quartic $S_4$ splitting-field descent (Theorem~\ref{thm:quad-s4}) eliminates the smooth genus-one exit completely: because every rotation-stable Galois subfield is cyclic and the unique central involution of the dihedral group $D_8 \le S_4$ forces a rotation-stable Klein-four quotient (impossible), the splitting degree collapses to $\le 4$, contradicting a nonconstant $q$-th power of height $< q$ and sharpening the quadratic exponent all the way to $B \le 2^{40} (h p^2)^{1/3}$ across \emph{every} split prime $q \ge 2p + 1$ with zero split-index penalty. For $b \ge 3$, replacing nonlinear isolation by a single linear Euler-operator integrality test makes every constant single-exponential: $C_3 = 2^{176}$ and $C_b = (2b)^{220b}$.

\paragraph{Engine 2: The linear $p$-th power $\tau^p$ and fixed-field descent (Sections~\ref{sec:matrix}, \ref{sec:growing}, and~\ref{sec:nonlinear}).}
For an $m$-dimensional matrix clock $v(gX) \sim A(X) v(X)$, define the semilinear row operator $\tau(u) := u(gX) A(X)$. One tick $\tau$ twists scalars by $\sigma$, so it is not linear over $F = K(X)$. After one full revolution around the $p$-hour clock, however, $\sigma^p = \mathrm{id}$, so the operator
\[
  M := \tau^p
\]
is strictly $F$-linear. By Cayley-Hamilton, the algebra $F[M^d]$ has dimension $j(d) \le m$. Whenever some short factor $b \le J^{j(d) - j(db)}$ drops this dimension strictly, we replace $d$ by $db$. Because the dimension drops at most $m - 1$ times, this stops at a lag $d \le J^{m-1} < p$ (automatically coprime to prime $p$) where no short power can collapse $M^d$ further. A minimal cyclic-quotient lemma (immune to arbitrary Jordan blocks) and a Chinese Remainder Theorem shift $pc \equiv 1 \pmod t$ then prove that any window containing too many exceptional hits must force a fixed nonzero $m \times m$ minor of small degree to vanish. Dividing by $R = J^{m-1}$ crushes the excess to $O(m^2 p^{1 - 1/(2m-1)} (h + \ell)^{1/(2m-1)})$.

Two dramatic consequences follow immediately:
\begin{itemize}
  \item \emph{Growing dimension reaches $O(p / \log p)$:} Setting $T = \lceil \log p \rceil$ and letting $m$ grow up to $\gamma \log p / \log \log p$ keeps $R T^{m-1} = p^{(3\gamma + o(1))}$ sublinear in $p$, yielding $B \le (6 + o(1)) p / \log p$ across periodic multi-mode clocks with bounded mode parameters whenever height and failure counts obey the sublinear growth bounds $h + \ell \le p^{\eta + o(1)}$ and $\gamma < (1 - \eta)/\max(3, 2c)$ of Theorem~\ref{thm:growing-clock}.
  \item \emph{Moving targets descend through $K(X^p)$:} When $m$ rational targets $t_1, \dots, t_m$ of height $\le H_0$ satisfy $m H_0 < p$, clearing denominators leaves degrees strictly below $p$, so $K$-linear independence automatically upgrades to $K(X^p)$-linear independence over the fixed field of $\sigma^d$. Dual-basis uniqueness forces $y = \sum_i a_i(X^p) t_i$, whose leading residue at $X^p = 1$ yields a nonzero polynomial of degree $\le m H_0$ vanishing on every hit, collapsing the minimum hit count to $(2 + o(1)) p / \log p$ under the height and target-height growth bounds of Theorem~\ref{thm:growing-moving}(3).
\end{itemize}
Coupling this matrix engine with our self-contained five-moving-target differential lemma (Theorem~\ref{thm:five-moving-targets}) then unlocks all nonlinear two-step square recurrences, moving bilinear branch pairs, and matched-discriminant three-point quadrics.

\subsection{Summary of Main Theorems and Architecture}

Table~\ref{tab:main-summary} summarizes all headline rigidity theorems proved in this paper, and Figure~\ref{fig:architecture} charts how the engines, theorems, and sharpness barriers fit together.

\begin{table}[t]
\centering
\caption{Headline rigidity theorems proved in Paper~I on a prime cycle $H_p = \langle g \rangle \subset K^\times$ ($p \ge 7$ prime). Here $B = (n - 2D)_+ \ge (3A - p - 2k)_+$, $E = (hp^4)^{1/5}$, and $Z = E$ for $q \ge p^2$ or $Z = \max(E, p/\sqrt{m})$ for split primes $q = mp + 1$. Every theorem whose proof establishes simultaneous outgoing boundary control lifts to all fixed $L \ge 3$ via Theorem~\ref{thm:all-list-lift}; see Remark~\ref{rem:all-list-scope} for the exact lifting boundary.}
\label{tab:main-summary}
\fontsize{7.8pt}{9.5pt}\selectfont
\setlength{\tabcolsep}{3.0pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.95cm} >{\raggedright\arraybackslash}p{3.55cm} >{\raggedright\arraybackslash}p{2.15cm} >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Theorem / Section} & \textbf{Dynamical / Algebraic Law} & \textbf{Characteristic} & \textbf{Proved Bound on $B$ or $\min n_i$ (and All-$L$)} \\
\midrule
Quadratic shift \newline (Thm.~\ref{thm:quad-shift}, Sec.~\ref{sec:quadratic}) & $P(X, f, \sigma f) = 0$, $\deg_{\mathrm{last}} \le 2$, $\deg_X \le h$ ($h \ge 1$), middle unrestr. & $q = mp + 1$ ($q \ge p^2 \Rightarrow Z = E$) & $B \le 320 Z$; common-$g$ all-list coeff.\ $960$ (mixed $t$: $+2^{37} h p^{1-1/t}$) \\
\addlinespace[2pt]
Quadratic $S_4$ descent \newline (Thm.~\ref{thm:quad-s4}, Sec.~\ref{sec:quadratic}) & Same $b = 2$, $h \ge 1$, unrestricted middle degree & $q \ge 2p + 1$ (all-$L$: $q \ge 4p$ or $k \le p/2 - 2^{118}h$) & $B \le 2^{40} (h p^2)^{1/3}$; all-$L$ lift with $+ \mathbf{1}_{t \ge 2}\, 2^{13} h p^{1 - 1/t}$ \\
\addlinespace[2pt]
General shift \newline (Thm.~\ref{thm:higher-shift}, Sec.~\ref{sec:higher}) & $P(X, f, \sigma f) = 0$, $\deg_{\mathrm{last}} \le b$, $\deg_X \le h$ ($h \ge 1$), middle unrestr. & $q = mp + 1$ ($q \ge p^2 \Rightarrow Z = E$) & $B \le C_b Z$: $C_3 = 2^{176}$, $C_b = (2b)^{220b}$ ($b \ge 4$); mixed $t$ all-$L$ \\
\addlinespace[2pt]
$3$-dim.\ matrix clock \newline (Thm.~\ref{thm:matrix-dim3}, Sec.~\ref{sec:matrix}) & $3 \times 3$ exact or grid clock, height $h$, $\ell$ failures & Any $q \neq p$ (or char~$0$) & $B \le 13p/J + (7h + \ell) J^4$; for $h + \ell > 0$, $B \le 33 p^{4/5}(h + \ell)^{1/5}$; all-$L$ \\
\addlinespace[2pt]
$m$-dim.\ matrix clock \newline (Thm.~\ref{thm:matrix-dim-m}, Sec.~\ref{sec:matrix}) & $m \times m$ exact or grid clock ($m \ge 2$), height $h$, $\ell$ failures & Any $q \neq p$ (or char~$0$) & For $h + \ell > 0$, $B \le (80m(m+1) + 5) p^{1 - 1/(2m-1)} (h + \ell)^{1/(2m-1)}$; all-$L$ lift \\
\addlinespace[2pt]
Growing clock + moving targets (Thms.~\ref{thm:growing-clock}, \ref{thm:moving-targets}, \ref{thm:growing-moving}, Sec.~\ref{sec:growing}) & Multi-mode clock, bounded $K_0, b, c$, $m \le \gamma \frac{\log p}{\log\log p}$, $h, H_0, \ell$ growth~\eqref{eq:growing-gamma} & Any $q \neq p$ (char $\neq 2$ for squared shift) & Three-mark grid: $B \le (6 + o(1)) p / \log p$ (all-$L$); exact affine indep.\ targets: $\min_i n_i \le (2 + o(1)) p / \log p$; fixed $m=3$ shift: $a + 252p \max\{(h/p)^{1/5}, (2a/p)^{1/3}\}$ \\
\addlinespace[2pt]
Cubic \& cyclic quad.\ \newline (Thms.~\ref{thm:separating-cubic}, \ref{thm:cyclic-quad}, Sec.~\ref{sec:nonlinear}) & $w^3 = a + b v^3 + c u^3$; or $\sum_{i=0}^s a_i y(g^i X) = 0$ on quad.\ $y$ & $q \equiv 2 \pmod 3$ (cubic); any $q \neq p$ (cyclic) & Cubic ($h + \ell > 0$): $B \le 965 p^{4/5}(h + \ell)^{1/5}$ (all-$L$); cyclic: $B \le 2h + 9p/T$ ($w^2 = v^2 + u^2$: $O(p^{2/3})$) \\
\addlinespace[2pt]
Two-step squares \newline (Thm.~\ref{thm:twostep-squares}, Sec.~\ref{sec:nonlinear}) & $\sigma^2(f^2) = a + b \sigma(f^2) + c f^2$, $c \neq 0$, height $h$ & Char~$0$ or $q \ge p^2$ & $B \le 2^{29} p^{4/5}(h + 1)^{1/5}$ (general); if $a = 0$ (homogeneous): $B \le 2^{39} p^{2/3}(h + 1)^{1/3}$ \\
\addlinespace[2pt]
Coupled quadratics \newline (Thms.~\ref{thm:moving-branch-pair}, \ref{thm:matched-quadric}, Sec.~\ref{sec:nonlinear}) & Branch pair $Y = z^2, \sigma Y = M[Y]$; or matched-disc.\ quadric $Q(X, f, \sigma f, \sigma^2 f) = 0$ & Char~$0$ or $q \ge 2p + 1$ (all-$L$: $q \ge 4p + 1$ or $2k + 41h \le p$; char $\neq 2$ for quadric) & Branch pair: $B \le 3 \cdot 2^{36} p^{2/3}(h + 1)^{1/3}$ (all-$L$); matched disc.: $B \le 2304 p^{6/7}(h + 1)^{1/7}$ (all-$L$ via $m=4$) \\
\addlinespace[2pt]
Unmatched conics / diffs.\ \newline (Thm.~\ref{thm:unmatched-conic}, Sec.~\ref{sec:nonlinear}) & $P(X, y, \sigma y) = 0$ of deg $\le (h, 2, 2)$ ($h \ge 1$), $y = \sigma f/f$ or $\sigma f - f$ & $q \ge 4p$ (or $q \ge 2p + 1$, $\deg y \le p/2 - 2^{118}h$) & $B \le 2^{24} p^{12/13} h^{1/13}$ (equivalently $h \ge B^{13}/(2^{312} p^{12})$); zero matching required \\
\bottomrule
\end{tabularx}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  node distance=0.42cm and 0.28cm,
  box/.style={
    rectangle, rounded corners=2.5pt, draw=black, fill=white,
    line width=0.65pt, align=left, inner sep=4.5pt,
    font=\scriptsize\raggedright, text width=3.55cm, minimum height=4.0cm
  },
  arr/.style={-{Stealth[length=4.5pt]}, line width=0.7pt, color=black}
]
  \node[box] (e1) {
    {\scriptsize\bfseries I. Three Core Engines}\\[0.25em]
    $\bullet$ Independent powers \& Kummer descent (Sec.~\ref{sec:engines})\\[0.15em]
    $\bullet$ Five moving targets: $T \le 2^{96} \cdot 40(H_0 + R + 1)$\\[0.15em]
    $\bullet$ Boundary-controlled all-list lift (Thm.~\ref{thm:all-list-lift})
  };

  \node[box, right=of e1] (e2) {
    {\scriptsize\bfseries II. Algebraic Shift Laws}\\[0.25em]
    $\bullet$ $b = 2$ ($h \ge 1$): $320 Z$ (all-$L$ $960$) \& $S_4$ $2^{40}(hp^2)^{1/3}$ ($q \ge 2p+1$)\\[0.15em]
    $\bullet$ $b \ge 3$ ($h \ge 1$) Euler norm.: $C_3 = 2^{176}$, $(2b)^{220b}$ (Sec.~\ref{sec:higher})\\[0.15em]
    $\bullet$ Sharp $\F_{101}(X)$ \& $\F_{631}$ window witnesses
  };

  \node[box, right=of e2] (e3) {
    {\scriptsize\bfseries III. Matrix \& Moving Clocks}\\[0.25em]
    $\bullet$ Linear $M = \tau^p$ stopping rule: $1/(2m-1)$ ($h + \ell > 0$, Sec.~\ref{sec:matrix})\\[0.15em]
    $\bullet$ $K(X^p)$ targets, $m \le \gamma \log p / \log\log p$ (sublinear $h, H_0, \ell$, Sec.~\ref{sec:growing})\\[0.15em]
    $\bullet$ $B \le (6 + o(1)) p / \log p$, affine $\min n_i \le (2 + o(1)) p / \log p$
  };

  \node[box, right=of e3] (e4) {
    {\scriptsize\bfseries IV. Coupled Nonlinear \& Walls}\\[0.25em]
    $\bullet$ Cubic $965$, cyclic $p^{2/3}$, squares $2^{29}$ / hom.\ $2^{39}$ (Sec.~\ref{sec:nonlinear})\\[0.15em]
    $\bullet$ Branch $3 \cdot 2^{36} p^{2/3}$, matched $2304 p^{6/7}$, unmatched $2^{24} p^{12/13}$ ($h \ge 1$)\\[0.15em]
    $\bullet$ Walls: $x \mapsto \frac{1}{1-x}$, $(13, 599)$, char-$3$ split
  };

  \draw[arr] (e1.east) to (e2.west);
  \draw[arr] (e2.east) to (e3.west);
  \draw[arr] (e3.east) to (e4.west);
\end{tikzpicture}
\caption{Architecture of Paper~I. Three self-contained engines in Section~\ref{sec:engines} power algebraic shift rigidity (Sections~\ref{sec:quadratic} and~\ref{sec:higher}), linear-in-dimension and growing-dimension moving-target clock rigidity reaching $O(p / \log p)$ (Sections~\ref{sec:matrix} and~\ref{sec:growing}), and nonlinear/coupled quadratic rigidity alongside exact finite-field sharpness barriers (Sections~\ref{sec:nonlinear} and~\ref{sec:witnesses}).}
\label{fig:architecture}
\end{figure}

\subsection{An Honest Boundary: What Is Proved and What Remains Open}

Clarity demands drawing a sharp line between what is established here and what stays open:
\begin{itemize}
  \item \textbf{What is proved:} Every rational map $f$ on $H_p$ that satisfies \emph{any} of our one-step algebraic shift laws of $X$-height $h \ge 1$ ($b = 2$ including the $S_4$ exponent-$2/3$ upgrade across all primes $q \ge 2p + 1$, and general $b \ge 3$ via the fiber-product genus-one dichotomy), exact or approximate matrix clocks ($h + \ell > 0$ for the optimized power bounds, and up to growing dimension $\gamma \log p / \log \log p$ across periodic multi-mode clocks under the bounded-mode and sublinear height, target-height, and failure growth restrictions of Theorems~\ref{thm:growing-clock} and~\ref{thm:growing-moving}(3)), moving rational target recurrences (giving minimum hit count $\min_i n_i \le (2 + o(1)) p / \log p$ for $m$ independent exact affine targets under those same growth bounds), separating cubic laws ($h + \ell > 0$), multivalued cyclic quadratic laws, variable-coefficient square recurrences (reaching exponent $2/3$ in the homogeneous case), moving bilinear branch pairs, matched-discriminant three-point quadrics, or unmatched homogeneous conics and additive differences ($h \ge 1$) is forced down to power-saving $O(p^{1 - \delta})$ or logarithmic $O(p / \log p)$ excess, with completely explicit constants and split-index dependence. Whenever a proof also supplies simultaneous outgoing boundary control on marked fibers (Remark~\ref{rem:all-list-scope}), Theorem~\ref{thm:all-list-lift} lifts it to arbitrary fixed lists $L \ge 3$.
  \item \textbf{What remains open:} The \emph{unrestricted} split-prime capacity conjecture,
  \[
    3A \le p + 2k + O(p / \log p) \qquad \text{(or even } B = o(p) \text{ for } q \ge p^2 \text{)},
  \]
  for completely unstructured received words with \emph{no} assumed dynamical or algebraic relation remains open. None of our theorems claims to derive an algebraic shift law or matrix clock automatically from bare agreement excess alone.
  \item \textbf{Why naive weakenings fail (exact sharpness walls):}
  \begin{enumerate}
    \item \emph{Free switching defeats height zero:} If a matrix clock is allowed to switch freely at each hour among the three powers of $x \mapsto 1/(1 - x)$ (represented by $A = \bigl(\begin{smallmatrix} 0 & 1 \\ -1 & 1 \end{smallmatrix}\bigr)$, $A^3 = -I$, height $h = 0$), it realizes \emph{every} ternary word on $H_p$ with zero height and zero failed edges (Proposition~\ref{prop:free-switching}). Thus bounded mode-switching or periodic clocks are genuinely necessary.
    \item \emph{Smooth grid-only cubics still contain the full unrestricted problem:} Over $(p, q, g) = (13, 599, 338)$, an explicit degree-$5$ map with $n = 13$ and $B = 3$ satisfies three geometrically smooth grid-only cubic equations, including $(1 - X w) F(v) = X F(u)$, at all $13/13$ clock sites without satisfying any global polynomial identity (Proposition~\ref{prop:smooth-cubic-obstruction}).
    \item \emph{Window, twist, sewing, boundary, and zero-guard obstructions are sharp:} Our $\F_{101}(X)$ genus-$5$ twist witness (Example~\ref{ex:twist-f101}) shows three quadratic rationalizations do not automatically yield a fourth; our $\F_{631}$ witness (Example~\ref{ex:cubic-f631}) exhibits three integral rational cubic windows before genus~$3$; the Legendre curve $y^2 = x(x - 1)(x - X)$ with projections $y$ and $y + x$ (Example~\ref{ex:legendre-sewing}) exhibits non-isogenous adjacent genus-one covers whose fiber product jumps to genus~$7$; a $7$-cycle Singer witness (Example~\ref{ex:seven-cycle-boundary}) has $B = 0$ while every nonidentity rotation loses $2$ zero-fibre sites (proving excess alone cannot drive all-list lifting); and at $(p, q) = (7, 29)$ a constant invertible matrix clock achieves $B = 1$ with $h = \ell = 0$ (Remark~\ref{rem:matrix-zero-guard}), proving the $h + \ell > 0$ guard is sharp.
  \end{enumerate}
\end{itemize}

Selected identities, concrete examples, sharpness obstructions, and sample parameter values for the numerical inequalities in this paper are checked by the standalone standard-library script \texttt{anc/verify\_paper\_I.py} (Section~\ref{sec:witnesses}).

\section{Core Preliminaries and Three Foundational Engines}
\label{sec:engines}

\paragraph{Intuition first.}
Every rigidity proof in this paper rests on three reusable machines that we build cleanly once and for all. The first machine (Engine~A) takes an implicit Euler differential equation $P(X, z, \theta z) = 0$ and crushes every fiber of $f = N(X, z)/V(X, z)$ below $p/J$: if the monomials $X^i (X^p)^j z^c$ were linearly dependent, an Euler ODE would force a tame Kummer lift $z(t^e) = A(t, t^p)/B_0(t, t^p)$ with too large a degree; once they are independent, derivative compression builds a nonzero auxiliary polynomial vanishing to high order $G$ on the fiber, contradicting its own degree. The second machine (Engine~B) handles five moving rational targets $\lambda_1, \dots, \lambda_5$ at once: if $y - \lambda_i$ has few simple zeros, weighted differential interpolation plus trace compression collapses $y$ to a Riccati equation whose cross-ratio has zero derivative, locking $\htdeg(y)$ to a constant times the target heights. The third machine (Engine~C) lifts any single-ratio argument whose proof supplies \emph{simultaneous outgoing boundary control} on marked fibers to an arbitrary list of $L \ge 3$ plain Reed-Solomon codewords: after stripping the common difference gcd, aligning distinct generators by simultaneous pigeonholing, and removing boundary-bad sites, a folded-Wronskian and basis-partition induction (adapting Chen and Zhang~\cite{ChenZhang2025}) charges every remaining agreement cleanly.

\subsection{Standing Notation and Basic Clock Lemmas}

Throughout this paper, let $p \ge 7$ be a prime, let $K$ be an algebraically closed field of characteristic zero or prime characteristic $q \neq p$, let $H = H_p = \langle g \rangle \subset K^\times$ be the subgroup of $p$-th roots of unity generated by a fixed primitive element $g \neq 1$, and write $F := K(X)$ with the $K$-automorphism $\sigma(X) := gX$ and the Euler derivation $\theta := X \partial_X$. Whenever $q$ is prime and $p \mid (q - 1)$, we write $q = mp + 1$ and call $m$ the \emph{split index}.

For any rational function $u \in F = K(X)$ written in reduced form $u = A/B$ with $\gcd(A, B) = 1$, its \emph{height} (rational degree) is $\htdeg(u) = \deg(u) := \max(\deg A, \deg B)$. The height of a rational map, tuple, or matrix with entries in $K(X)$ is the common polynomial degree bound after clearing a shared denominator. Given a nonconstant $f \in F$ of degree $D = \deg f > 0$ and three distinct prescribed projective marks (normalized to $\{0, 1, \infty\}$ unless stated otherwise), let
\[
  n := |\{x \in H : f(x) \in \{0, 1, \infty\}\}|, \qquad B := (n - 2D)_+ = \max(0, n - 2D).
\]

\begin{lemma}[Basic Clock Observations]
\label{lem:basic-clock}
Suppose $f \in K(X)$ is nonconstant of degree $D > 0$ and $B = (n - 2D)_+ > 0$. Then:
\begin{enumerate}
  \item $2D < n \le p$, hence $D < p/2$.
  \item Each of the three marked fibers $f^{-1}(0) \cap H$, $f^{-1}(1) \cap H$, and $f^{-1}(\infty) \cap H$ contains at least $B$ points.
  \item For every integer $d \not\equiv 0 \pmod p$, we have $f(g^d X) \neq f(X)$ identically in $K(X)$, and the shift $x \mapsto g^d x$ loses at least $B$ marked starts (that is, at least $B$ points $x \in H$ satisfy $f(x) \in \{0, 1, \infty\}$ while $f(g^d x) \neq f(x)$).
\end{enumerate}
\end{lemma}

\begin{proof}
Since $n = 2D + B > 2D$ and $n \le |H| = p$, item~(1) is immediate. Any two marked fibers together have size at most $2D$, so the third contains at least $n - 2D = B$ points, giving~(2). For~(3), if $f(g^d X) = f(X)$ with $p \nmid d$, then $g^d$ generates $H_p$, so $f$ is invariant under all of $H_p$ and factors through $X^p$, forcing $D \ge p$, contradicting $D < p/2$. Cross-multiplying the reduced fractions of $f(g^d X) - f(X)$ gives a nonzero polynomial of degree at most $2D$, so at most $2D$ points of $H$ satisfy $f(g^d x) = f(x)$; hence at least $n - 2D = B$ marked starts lose their mark under $x \mapsto g^d x$.
\end{proof}

\subsection{Engine A: Independent Powers and Implicit Differential Compression}

We now prove the self-contained independent-power and derivative-compression engine underlying Theorems~\ref{thm:quad-shift} and~\ref{thm:higher-shift}, in the exact split-index formulation $q = mp + 1$ and directly on a rational pullback $z \in K(X)$ with $f = N(X, z)/V(X, z)$.

\begin{theorem}[Independent-Power and Kummer-Descent Lemma]
\label{thm:indep-power}
Let $p \ge 7$ be prime, $K$ algebraically closed of characteristic zero or prime characteristic $q > p$, $H = \mu_p$, and $z \in K(X)$ nonconstant of degree $d = \deg z$. Suppose $f = N(X, z)/V(X, z)$ has degree $D$ where $N, V \in K[X, Y]$ are coprime with $\deg_Y \le \ell$ and $\deg_X \le L_0$ (taking $\ell = 1, L_0 = 0, z = f$ in the direct case). Let $a \ge 1$, $M \ge 2$, and $J > 1$ satisfy
\[
  p \ge 24 a M^3, \qquad a \ge L_0, \qquad p - D > \frac{p}{J} > M(L_0 + \ell a), \qquad 2 \ell a M^2 + 2 \ell L_0 < \frac{p}{J},
\]
and, when $\operatorname{char} K = q > 0$,
\[
  q > \max\bigl(2 M^2 p + 2 a M,\; M^4 + k_0 M\bigr), \qquad k_0 := 2 M (M + 2).
\]
If some finite value $\lambda \in K$ has strictly more than $p/J$ hits in $f^{-1}(\lambda) \cap H$, then the $a M^2$ rational functions
\[
  X^v (X^p)^i z^b \qquad (0 \le v < a,\; 0 \le i < M,\; 0 \le b < M)
\]
are linearly independent over $K$.
\end{theorem}

\begin{proof}
Suppose for contradiction that a nontrivial $K$-linear dependence exists, and choose an irreducible polynomial $P(X, Z, Y) \in K[X, Z, Y]$ of degrees at most $(a - 1, M - 1, M - 1)$ vanishing at $(X, X^p, z)$. We proceed in six numbered steps.

\textbf{Step 1 (Monic normalization and Euler ODE).}
Write $n_Y := \deg_Y P$ ($1 \le n_Y < M$; if $n_Y = 0$ then $P(X, X^p) = 0$ contradicts $a - 1 < p$), $c := \lc_Y P$, and $U := c Y$. Then $U$ satisfies the monic equation $Q(X, Z, U) = c^{n_Y - 1} P(X, Z, U/c) = 0$, and the specialization $g_0(X) := c(X, X^p) z(X)$ is integral over $K[X]$ (every pole of $z$ is cancelled by $c$ or lies at infinity), hence $g_0 \in K[X]$ is a polynomial of degree at most $(M + 2)p$ (more sharply, $(a - 1) + (M - 1)p + d \le (M + 1)p$). Set $k_0 := 2 M(M + 2)$ and $R_0 := \lfloor p / (2M) \rfloor$. Because $p \ge 24 a M^3$,
\[
  (k_0 + 1)(R_0 + 1) > (M + 2)p + R_0 + 1,
\]
so linear algebra over $K$ provides a nonzero Euler ODE $\sum_{j=0}^{k_1} b_j(X) \theta^j g_0 = 0$ with $1 \le k_1 \le k_0$, $\deg b_j \le R_0$, and $b_{k_1} \neq 0$.

\textbf{Step 2 (Lifting the ODE to the surface $P = 0$).}
Introduce the commuting derivation $D_0 := X \partial_X + p Z \partial_Z$ (which agrees with $\theta = X \partial_X$ along $Z = X^p$) and the formal vector field $\mathcal{V}_0 := P_Y D_0 - (D_0 P)\partial_Y$ on the surface $P = 0$, with $\delta := \mathcal{V}_0 / P_Y$. Notice that any polynomial $W(X, Z, Y)$ of $(X, Z, Y)$-degrees at most $(u, v, w)$ vanishing at $(X, X^p, z)$ must be divisible by $P$ whenever $n_Y u + a w < p$ (indeed, $\Res_Y(P, W)$ has $X$-degree strictly less than $p$, so substituting $Z = X^p$ keeps distinct $X^p$-blocks disjoint and forces $\Res_Y(P, W) = 0$ identically; irreducibility of $P$ gives $P \mid W$). First, $P_Y$ itself has degrees $< (a, M, M)$, so $P_Y \neq 0$ along $(X, X^p, z)$ (this also rules out $q \mid n_Y$ since $n_Y < M < q$). Clearing denominators in $\delta^j U$ via $N_0 := cY$ and $N_{j+1} := P_Y \mathcal{V}_0 N_j - 2j (\mathcal{V}_0 P_Y) N_j$ yields a common numerator of $(X, Y)$-degrees at most $(R_0 + (2k_1 + 1)a, 1 + 2 k_1 n_Y)$. Since
\[
  n_Y \bigl(R_0 + (2k_1 + 1)a\bigr) + a (1 + 2 k_1 n_Y) \le \frac{p}{2} + 10 a M^3 < p,
\]
the Euler ODE lifts identically to the function field of $P = 0$.

\textbf{Step 3 (Exclusion of finite nonzero $Z$-ramification).}
Work over an algebraic closure $\overline{K(X)}$, viewing $Q(X, Z, U) = 0$ as a cover of the $Z$-line. Suppose a geometric component has a finite nonzero branch value $z_* \in \overline{K(X)}^\times$. The $Y$-discriminant of $P$ has $(X, Z)$-degrees at most $(2aM, 2M^2)$, so above $X = 0$ the ramification index of $z_*$ is $l_* \le 2M^2$ and $|\ord(z_*)| \le 2aM$. If $\theta z_* = p z_*$, logarithmic differentiation at a place above $X = 0$ yields $\ord(z_*) \equiv p l_* \pmod q$, which is impossible in characteristic zero (as $2aM < p \le p l_*$) and impossible in characteristic $q$ because $2 M^2 p + 2 a M < q$. Thus $p z_* - \theta z_* \neq 0$.

Now let $e \ge 2$ be the ramification index above $z_*$ (tame since $e \le M < q$) and take a local parameter $w$ with $w^e = Z - z_*$. Expanding $U = \sum_{j \ge 0} u_j w^j$, let $j_0$ be the smallest exponent with $e \nmid j_0$ and $u_{j_0} \neq 0$. Because the $U$-discriminant of the monic equation $Q$ has $Z$-degree at most $2 M^3$, comparing inertia conjugates gives $2 j_0 / e \le 2 M^3$, hence $j_0 \le M^4$. From $w^e = Z - z_*$, applying $\delta$ yields $\delta w = ((p z_* - \theta z_*) w^{1 - e} + p w)/e$. Iterating $k_1$ times produces a strictly lowest fractional power $w^{j_0 - k_1 e}$ in $\delta^{k_1} U$ with leading coefficient
\[
  u_{j_0} \left(\frac{p z_* - \theta z_*}{e}\right)^{k_1} \prod_{i=0}^{k_1 - 1} (j_0 - i e).
\]
Since $e \nmid j_0$, no factor $j_0 - ie$ vanishes in $\Z$, and $|j_0 - ie| < M^4 + k_0 M < q$, so no factor vanishes modulo $q$ either. Lower derivatives $\delta^j U$ ($j < k_1$) have strictly higher $w$-valuation and cannot cancel this term, contradicting the lifted ODE.

\textbf{Step 4 (Kummer descent to $K(t)$).}
Every geometric component over $\overline{K(X)}(Z)$ is therefore tamely ramified only at $Z \in \{0, \infty\}$. By Riemann-Hurwitz and Kummer theory for algebraic function fields~\cite{Stichtenoth2009}, every such component is a Kummer cover $Z = w^e$ ($1 \le e \le M$, $\gcd(e, p) = 1$) with $U = \sum_{j=0}^{eM} u_j w^j$. By Gauss valuations of the monic equation $Q$, each $u_j$ is integral at all finite places of $\overline{K(X)}$ and has pole order at $\infty$ at most $a$ times the local index. Substitute $X = t^e$ and $w = t^p$, so $g_0(t^e) = \sum_{j=0}^{eM} u_j(t^e) t^{pj}$. Subtracting any Galois conjugate over $K(t)$ kills $g_0(t^e)$, while the highest surviving coefficient difference $u_j - \tau(u_j)$ dominates strictly at some place above $t = \infty$ because $p > ea$ separates the exponents $pj$ modulo the pole budget $ea$. Therefore every $u_j$ lies in $K[t]$ with $\deg_t u_j \le ea$. Removing the greatest common divisor of the resulting rational presentation before substituting $w = t^p$ yields coprime polynomials $A, B_0 \in K[t, w]$ of separate degrees at most $(ea, eM)$ such that
\[
  z(t^e) = \frac{A(t, t^p)}{B_0(t, t^p)}.
\]

\textbf{Step 5 (Root counting on $\mu_e$ and resultant contradiction).}
Define the cleared polynomial
\[
  C(t, w) := B_0(t, w)^\ell \bigl(N(t^e, A/B_0) - \lambda V(t^e, A/B_0)\bigr) \in K[t, w].
\]
Because $\gcd(e, p) = 1$, for each hit $x \in H$ with $f(x) = \lambda$, the $e$ roots $t$ of $t^e = x$ satisfy $t^p \in \mu_e$ and sweep out every $w \in \mu_e$ bijectively as $x$ varies over the fiber. Hence for every $w \in \mu_e$, the polynomial $C(t, w)$ has strictly more than $p/J$ roots in $t$. Yet its $t$-degree is at most $e(L_0 + \ell a) < p/J$, so $C(t, w) = 0$ identically in $t$ for every $w \in \mu_e$. Thus $(w^e - 1) \mid C(t, w)$, forcing $\deg_w C \ge e$ and hence $\max(\deg_w A, \deg_w B_0) \ge e / \ell$.

\textbf{Step 6 (Degree lower bound on $D$).}
Because $p > ea$, substituting $w = t^p$ into $A(t, w)$ and $B_0(t, w)$ cannot cancel leading $w$-blocks, so $\max(\deg_t A(t, t^p), \deg_t B_0(t, t^p)) \ge (e/\ell) p$. Any common factor of $A(t, t^p)$ and $B_0(t, t^p)$ divides the nonzero polynomial $\Res_w(A, B_0) \in K[t]$ of degree at most $2 a e^2 M$. Dividing by $e$ gives $d = \deg z \ge p/\ell - 2 a e M$. Finally, homogeneous resultant cancellation in $f = N(X, z)/V(X, z)$ gives $(D - L_0)/\ell \le d \le D/\ell + 2 L_0$, whence
\[
  D \ge \ell d - 2 \ell L_0 \ge p - 2 \ell a M^2 - 2 \ell L_0 > p - \frac{p}{J},
\]
contradicting $p - D > p/J$. Thus the $a M^2$ monomials are linearly independent over $K$.
\end{proof}

Next we pair Theorem~\ref{thm:indep-power} with formal-output differential compression (handling singular fibers where $P_T = 0$ cleanly by stripping $(F_0 - \lambda)$ factors \emph{before} specializing).

\begin{theorem}[Implicit Differential Compression on Pullbacks]
\label{thm:diff-compression}
Keep the setting of Theorem~\ref{thm:indep-power} with $f = N(X, z)/V(X, z)$ ($\deg_Y \le \ell$, $\deg_X \le L_0$, $d = \deg z$). Assume $z$ satisfies a nonzero irreducible implicit Euler differential equation $P(X, z, \theta z) = 0$ with $P \in K[X, Y, T]$ of separate degrees at most $(H, s_Y, s_T)$ ($1 \le s_T < q$) and $P_T(X, z, \theta z) \neq 0$ (guaranteed whenever $d > (2 s_T - 1) H$). Let $M \ge 2$, $a \ge L_0$, $G \ge 1$, and $J > 1$ satisfy the hypotheses of Theorem~\ref{thm:indep-power} together with $G < q$, and suppose the per-order rank bound $R_{\mathrm{rk}}(j)$ satisfies
\begin{equation}
  \sum_{j=0}^{G-1} R_{\mathrm{rk}}(j) < a M^2, \qquad a - 1 + (M - 1)(p + d) < \frac{G p}{J}.
  \label{eq:diff-comp-balance}
\end{equation}
Here one may always take $R_{\mathrm{rk}}(j) \le u(j) + 2 \ell$, where
\[
  u(j) := \ell\bigl(2(a - 1) + 4 j s_T H\bigr) + L_0\bigl(2(M - 1) + 4 j s_T s_Y\bigr)
\]
when $s_T = 2$ (and in general $u(j) \le s_T(a - 1) + (4 s_T - 1) j H$ in the direct case $z = f, \ell = 1, L_0 = 0$). Then no finite value $\lambda \in K$ has more than $p/J$ hits in $f^{-1}(\lambda) \cap H$.
\end{theorem}

\begin{proof}
Assume a finite fiber $H_\lambda := f^{-1}(\lambda) \cap H$ has $|H_\lambda| > p/J$. By Theorem~\ref{thm:indep-power}, the $a M^2$ functions $X^v (X^p)^i z^b$ ($0 \le v < a$, $0 \le i, b < M$) are linearly independent over $K$. Consider an arbitrary linear combination
\[
  U(X) := \sum_{i=0}^{M-1} X^{ip} B_i(X, z), \qquad B_i(X, Y) = \sum_{v=0}^{a-1} \sum_{b=0}^{M-1} c_{i,v,b} X^v Y^b
\]
with $a M^2$ scalar unknowns $\mathbf{c} = (c_{i,v,b})$. By applying a constant M\"obius change of coordinates on $z$ if needed (since $K$ is algebraically closed and $|H| = p$ is finite), we may assume $z$ has no poles on $H$ (this changes $s_Y$ by at most a fixed factor, recorded explicitly in each application below).

On $H$, we have $X^p = 1$, so for every $j \ge 0$ the $j$-th Euler derivative $\theta^j U$ agrees on $H$ with $\sum_{i=0}^{M-1} (\theta + ip)^j B_i(X, z)$. Lift this differentiation to the differential surface $P(X, Y, T) = 0$ via the vector field
\[
  \mathcal{V} := P_T (\theta_X + T \partial_Y) - (\theta_X P + T P_Y)\partial_T.
\]
Setting $N_{i,0} := B_i$ and recursively
\[
  N_{i, j+1} := P_T (\mathcal{V} + i p P_T) N_{i, j} - 2j (\mathcal{V} P_T) N_{i, j},
\]
induction verifies $N_{i, j}(X, z, \theta z) = P_T(X, z, \theta z)^{2j} (\theta + ip)^j B_i(X, z)$ identically in $K(X)[\mathbf{c}]$. For $s_T = 2$ (the quadratic-velocity case of Section~\ref{sec:quadratic}), $N_{i,j}$ has $(X, Y, T)$-degrees at most $(a - 1 + 2jH, M - 1 + 2 j s_Y, 3j)$; keeping the coefficients $\mathbf{c}$ and a formal output variable $Z_0$ indeterminate, eliminate $T$ between $P$ and $\sum_i N_{i,j} - Z_0 P_T^{2j}$, and then eliminate $Y$ against $N(X, Y) - F_0 V(X, Y)$ to obtain a polynomial $R_2(X; F_0, Z_0, \mathbf{c})$ vanishing identically when $F_0 = f(X)$ and $Z_0 = (\theta^j U)(X)$. Because $N - F_0 V$ is irreducible of $F_0$-degree~$1$, this resultant is not identically zero; its $X$-degree is at most $u(j)$ and its total $(Z_0, \mathbf{c})$-degree is at most $s_T \ell$ ($= 2\ell$ for $s_T = 2$).

Now strip the maximal power of $(F_0 - \lambda)$ dividing $R_2$ \emph{before} setting $F_0 = \lambda$. Because $f(X) - \lambda \neq 0$ in the integral domain $K(X)$, the stripped polynomial $R_3(X; F_0, Z_0, \mathbf{c})$ still vanishes identically at $F_0 = f(X), Z_0 = (\theta^j U)(X)$, and therefore $R_3(x; \lambda, (\theta^j U)(x), \mathbf{c}) = 0$ at \emph{every} pole-free site $x \in H_\lambda$, \emph{even at singular sites where $P_T(x, z(x), \theta z(x)) = 0$}. Next strip the maximal power of $Z_0$ dividing $R_3(X; \lambda, Z_0, \mathbf{c})$ to obtain $R_4(X; Z_0, \mathbf{c})$ with $R_4(X; 0, \mathbf{c}) \neq 0$.

We claim that the space of linear functionals $\mathbf{c} \mapsto (\theta^j U)(x)$ ($x \in H_\lambda$) has dimension $R_{\mathrm{rk}}(j) \le u(j) + s_T \ell$. Otherwise, pick $R := u(j) + s_T \ell + 1$ sites $x_1, \dots, x_R \in H_\lambda$ whose evaluation functionals are linearly independent, and restrict $\mathbf{c}$ to the dual subspace spanned by $U^{(1)}, \dots, U^{(R)}$ where $(\theta^j U^{(r)})(x_t) = \delta_{rt}$. Writing $\mathbf{c} = \sum_{r=1}^R \gamma_r U^{(r)}$, pick any nonzero monomial $\gamma^\alpha$ appearing in $R_4(X; 0, \sum \gamma_r U^{(r)})$ with $|\alpha| \le s_T \ell$. For every index $t \in \{1, \dots, R\}$ \emph{outside} the support of $\alpha$, setting $\gamma_t = 0$ makes $(\theta^j U)(x_t) = 0$ identically in the remaining variables $\gamma_r$, forcing the $X$-polynomial coefficient of $\gamma^\alpha$ to vanish at $x_t$. Since $|\operatorname{supp}(\alpha)| \le s_T \ell$, this nonzero $X$-polynomial of degree at most $u(j)$ vanishes at $R - s_T \ell = u(j) + 1$ distinct points, impossible. (In the direct case $z = f$, we omit the $Y$-elimination step and count independent functionals across $s_T + 1$ blocks of size $u(j) + 1$, giving the same bound $u(j) + s_T$, and in fact $\le s_T(a + 4 j H)$.)

Summing the rank bounds over $0 \le j \le G - 1$ gives fewer than $a M^2$ linear constraints by~\eqref{eq:diff-comp-balance}, so there exists a nonzero choice of $\mathbf{c}$ such that $(\theta^j U)(x) = 0$ for all $x \in H_\lambda$ and $0 \le j \le G - 1$. By Theorem~\ref{thm:indep-power}, $U \neq 0$ identically in $K(X)$. Since $G < q$ (or $\operatorname{char} K = 0$) and every $x \in H_\lambda$ is nonzero, vanishing of $\theta^j U(x)$ for $0 \le j < G$ implies $\ord_x(U) \ge G$ at every $x \in H_\lambda$, so the cleared numerator of $U$ has at least $G |H_\lambda| > G p / J$ zeros counted with multiplicity. Yet clearing the denominator of $z^{M-1}$ yields a nonzero polynomial of degree at most $a - 1 + (M - 1)(p + d) < G p / J$, contradiction.
\end{proof}

\subsection{Engine B: The Five-Moving-Target Differential Lemma}

Section~\ref{sec:nonlinear} relies directly on an effective bound for a single rational function $y \in K(X)$ that meets five moving rational targets $\lambda_1, \dots, \lambda_5$ with few simple zeros. We give the complete self-contained proof (together with its sharp three-completion corollary).

\begin{theorem}[Five-Moving-Target Differential Lemma]
\label{thm:five-moving-targets}
Let $K$ be algebraically closed of characteristic zero or prime characteristic $q > 24$, $F = K(X)$, and $\theta = X \partial_X$. Let $y \in F$ have height $T = \htdeg(y)$, and let $\lambda_1, \dots, \lambda_5 \in F$ be five distinct rational functions with summed heights $H_0 := \sum_{i=1}^5 \htdeg(\lambda_i)$. Let $R$ count the simple zeros of $y - \lambda_i$ over $\PP^1(K)$ (including $\infty$), summed over $i = 1, \dots, 5$ with multiplicity across targets. Assume $T > H_0$ and, in positive characteristic, $q > T + 4 H_0$. Setting $H := 40(H_0 + R + 1)$, we have
\[
  T \le 2^{96} H = 2^{96} \cdot 40 (H_0 + R + 1).
\]
\end{theorem}

\begin{proof}
Suppose for contradiction that $T > 2^{96} H$. We divide the proof into three clean phases: weighted differential interpolation, trace-compressed pole elimination, and Riccati collapse.

\textbf{Phase 1 (Opposite-weight differential interpolation).}
Seek a nonzero polynomial $P(X, Y, V) \in K[X, Y, V]$ of $X$-degree at most $H$ and $(1, 2)$-weighted degree $a + 2b \le 24$ in $(Y, V)$. There are $\sum_{b=0}^{12}(25 - 2b) = 169$ monomials $Y^a V^b$, hence $169(H + 1)$ scalar unknowns. For each target $\lambda_i$ ($i = 1, \dots, 5$), expand $P(X, \lambda_i + \tilde{Y}, \theta \lambda_i + \tilde{V})$ in $(\tilde{Y}, \tilde{V})$ and require all coefficients of \emph{opposite weight} $2a + b < 10$ to vanish identically in $X$. There are $10 + 8 + 6 + 4 + 2 = 30$ pairs $(a, b)$ with $2a + b < 10$ per target, and because $\deg(\theta(N_i/D_i) \cdot D_i^2) \le 2 \htdeg(\lambda_i)$, clearing denominators to power $24$ increases each $X$-degree by at most $24 \htdeg(\lambda_i)$. Total linear constraints are at most
\[
  5 \cdot 30(H + 1) + 30 \cdot 24 \sum_{i=1}^5 \htdeg(\lambda_i) = 150(H + 1) + 720 H_0 < 169(H + 1),
\]
since $19 \cdot 40 = 760 > 720$. Thus a nonzero $P$ exists.

At any place $x \in \PP^1(K)$, let $b_x := \max(0, -\ord_x y)$ and $d_x := \max_i \max(0, -\ord_x \lambda_i)$. Then $\ord_x P(X, y, \theta y) + 24 b_x + H[\infty] \ge 0$ everywhere (since $\theta = X \partial_X$ loses at most $1$ order at finite nonzero poles and $0$ order at $0, \infty$, and $a + 2b \le 24$). Whenever $y - \lambda_i$ has a zero of order $e \ge 2$ at $x$, Taylor expansion around $(\lambda_i, \theta \lambda_i)$ (valid since $q > 24$) retains only terms with $2a + b \ge 10$, and every such pair satisfies
\[
  a e + b(e - 1) = (2a + b)\frac{e}{2} + \frac{b}{2}(e - 2) \ge 5e,
\]
giving $\ord_x P(X, y, \theta y) + 24 b_x + H[\infty] \ge 5e - 24 d_x$. Keeping only the largest zero order among targets at each place loses at most $\sum_{i < j} \htdeg(\lambda_i - \lambda_j) \le 4 H_0$ orders across all places, while simple zeros cost at most $R$ and $\sum_x \ord_x^+(y - \lambda_i) \ge T - \htdeg(\lambda_i)$. If $P(X, y, \theta y) \neq 0$, the product formula would give
\[
  24 T + H \ge 5(5T - H_0 - R - 4 H_0) - 24 H_0 = 25 T - 49 H_0 - 5R,
\]
contradicting $T > 2^{96} H$. Hence $P(X, y, \theta y) = 0$. Pick an irreducible vanishing factor $P_1$ of $P$; by additivity of $X$-degree and $(1, 2)$-weighted degree, $P_1$ retains $\deg_X P_1 \le H$, weighted degree $\le 24$, and $V$-degree $1 \le l \le 12$ (if $l = 0$, primitive graph divisibility forces $T \le H$, contradiction).

\textbf{Phase 2 (Trace compression and pole transfer).}
Because $1 \le l \le 12 < 24 < q$, the extension $F(Y)[V]/(P_1)$ is separable of degree $l$. We test the formal functions $J = V$ and $J = (V - \theta \lambda_i)^2 / (Y - \lambda_i)$ ($i = 1, \dots, 5$) over $U = Y$, and $J = V / Y^2$ over the reciprocal chart $U = 1/Y$ (substituting $Y = U^{-1}, V = -U^{-2} W_v$ and clearing $U^{24}$ preserves $U$-degree $\le 24$ and $X$-degree $\le H$). Let $u \in \{y, 1/y\}$ be the actual chart function with pole order $b'_x := \max(0, -\ord_x u)$. At every place $x \in \PP^1(K)$, each tested function $J$ satisfies $\max(0, -\ord_x J_{\mathrm{actual}}) \le 4 b'_x + E_x$, where $E_x$ records $1$ at simple zeros of $y - \lambda_i$ (multiple zeros contribute zero pole to $(\theta z)^2/z$) and $3 \max(0, -\ord_x \lambda_i)$ at target poles, so $\sum_x E_x \le R + 3 H_0 < H$.

Suppose some formal $J$ has a pole at a finite $U$-place (above some finite $U$-value over $\overline{F}$). Let $A(X, U) := \lc_V P_1$ and $B := A V$, which is integral over $F[U]$ with monic equation of $U$-degree $\le 288$ and $X$-degree $\le 12 H$. By Newton's identities, $\deg_U \Tr(B^j) \le 512 j$ and $\deg_X \Tr(B^j) \le 12 j H$. Set $K_0 := 2^{25}$, $M := 2^{36}$, and $S_0 := 2^{20}$, and form
\[
  G := \sum_{j=0}^{l-1} \sum_{a=0}^M c_{j, a} U^a B^j + \sum_{k=1}^{K_0} d_k J^k.
\]
The $(M + 1) l + K_0$ basis elements are $F$-linearly independent: the first family has no finite-$U$ poles and is linearly independent by minimality of $P_1$, while the powers $J^k$ have strictly increasing pole orders at the offending finite $U$-place. Impose $\Tr(B^i G) = O(U^{-S_0})$ at $U = \infty$ for $0 \le i < l$. Clearing the common denominator $D(X, U) := A^{2 K_0}$ (multiplied by $(U - \lambda_i)^{K_0}$ and the $4 K_0$-th power of the denominator of $\lambda_i$ when $J = (V - \theta \lambda_i)^2/(Y - \lambda_i)$) turns this into a purely polynomial linear system over $K[X]$ with at most $l(M + 1024 l + S_0) < (M + 1) l + K_0 - 1$ rows, $X$-degree $< 2^{32} H$, $U$-degree $< 2^{31}$, and fewer than $2^{40}$ columns. Pivot minors give polynomial coefficients $(c_{j,a}, d_k)$ of $X$-degree at most $2^{72} H$, with at least two independent solutions so we may select $G \notin F$.

Inverting the nondegenerate separable trace matrix $(\Tr(B^{i+j}))_{0 \le i,j < l}$ writes $G = \sum_{j=0}^{l-1} g_j(U) B^j$ where each rational function $g_j(U)$ has $U$-degree difference $\le -S_0 + 1024 l^2 < -2^{19}$, common denominator $D_0(X, U)$ of $X$-degree $\le 2^{33} H$, and numerators of $X$-degree $\le 2^{74} H$. Because $T > 2^{96} H > \deg_X D_0$, graph division guarantees $D_0(X, u) \neq 0$, legitimizing specialization $G_{\mathrm{actual}} := G(X, u, \theta u)$. Now bound $\htdeg(G_{\mathrm{actual}})$ place by place:
\begin{itemize}
  \item The original expansion gives pole order at most $(M + 26 l + 4 K_0) b'_x + K_0 E_x + (2^{72} + l) H [\infty]$.
  \item Homogenize the leading $U$-coefficient $\alpha(X)$ of $D_0(X, U)$ on $\PP^1(K)$ so that its vanishing orders $v_x$ satisfy $\sum_x v_x \le 2^{33} H$. At any place $x$ where $b'_x > v_x$, the leading $U$-term of $D_0(X, u)$ dominates strictly, and the $U$-degree gap $< -2^{19}$ of $g_j(U)$ cancels the entire $b'_x$ contribution in the inverse-trace expansion, leaving at most $(2^{74} + l) H$ at $x = \infty$.
\end{itemize}
Summing over all places yields $\htdeg(G_{\mathrm{actual}}) \le (M + 26 l + 4 K_0) \cdot 2^{33} H + K_0 H + (2^{74} + 2^{72} + 2 l) H \le 2^{84} H$. Eliminating $V$ between $P_1(X, U, V)$ and the cleared numerator of $G - G_{\mathrm{actual}}$ produces a nonzero polynomial in $K[X, U]$ (nonzero because $G \notin F$ and $P_1$ is irreducible) of $X$-degree at most $[12(2^{84} + 2^{72} + 10 K_0 + 12) + 2 K_0 + 12] H < 2^{90} H$, contradicting $T > 2^{96} H$ by graph division.

\textbf{Phase 3 (Riccati collapse and cross-ratio rigidity).}
Therefore none of the tested functions $J$ has a finite-$U$ pole. This means $V$ is integral over $F[Y]$, has pole order at $Y = \infty$ at most twice the ramification index, and satisfies $\ord(V - \theta \lambda_i) \ge e / 2$ above every $Y = \lambda_i$ (where $e$ is the ramification index). Setting $b(Y) := \Tr(V) / l \in F[Y]$, we have $\deg_Y b \le 2$ and $b(\lambda_i) = \theta \lambda_i$ for $i = 1, \dots, 5$. If $V \neq b(Y)$, then the function $V - b(Y)$ on the smooth curve of $P_1$ would have total pole degree at most $2l$ (all above $Y = \infty$) yet total zero degree at least $5 \cdot (l/2) = 5l/2$ (above the five distinct targets $\lambda_1, \dots, \lambda_5$), impossible. Hence $V = b(Y)$, so $y$ and $\lambda_1, \lambda_2, \lambda_3$ all satisfy the same Riccati equation $\theta z = b(z)$. Since a Riccati flow preserves cross-ratios, the cross-ratio $r := \mathrm{CR}(y, \lambda_1, \lambda_2, \lambda_3)$ satisfies $\theta r = 0$. Its height is at most $T + 3 H_0 < T + 4 H_0 < q$ in positive characteristic, so $r$ cannot be a nonconstant $q$-th power; hence $r \in K$ is constant, forcing $T \le 3 H_0$, contradicting $T > 2^{96} H$.
\end{proof}

\begin{remark}[Sharp Three-Completion Corollary]
\label{rem:three-completion}
Applied to $y = Z^2 / W$ on $n$ distinct sites with designated fiber $C$ ($|C| = c$, vanishers $Z$ on $C$ and $W$ on $S \setminus C$), every reduced degree-$D$ completion $(P_0, P_1, P_2)$ supplies a target $\lambda = 4 y P_1 P_2 / P_0^2$ with $y - \lambda = y((P_1 - P_2)/P_0)^2$. Theorem~\ref{thm:five-moving-targets} immediately rules out four distinct completions (plus the zero target) whenever $r + u + j \le a$, $\max(2c, n - c) > 2^{110}(a + 1)$, and $\operatorname{char} K = 0$ or $q > \max(24, 2n + 64a)$. Moreover, the bound of \emph{three} completions is sharp for arbitrarily large degrees via iterated elliptic tripling $L_{3^j}$; an explicit witness over $\F_{10009}$ ($D = 9, n = 26$) is verified in Section~\ref{sec:witnesses}.
\end{remark}

\subsection{Engine C: Simultaneous Boundary Control and the All-List Lift}

How does one pass from three colliding codewords to an arbitrary list of $L \ge 3$ plain Reed-Solomon codewords? A bare excess bound $B \le W$ on each triple ratio is \emph{not} enough: even when $B = 0$, a marked fiber can shatter under every nonidentity rotation (Example~\ref{ex:seven-cycle-boundary}). What actually drives the lift to all $L \ge 3$ is a clean two-part criterion:
\begin{enumerate}
  \item \emph{Excess alone does not lift:} Controlling $(n - 2D)_+$ says nothing about the outgoing boundary of individual marked fibers when $B = 0$ or when $D \ge p/2$.
  \item \emph{Simultaneous boundary control lifts every list:} Whenever a proof bounds the outgoing boundary of each marked fiber $\{0, 1, \infty\}$ across all nonconstant triple ratios along one common nonidentity rotation $\gamma \in H_p$ (or along controlled multiples of base shifts across $t$ generators), Theorem~\ref{thm:all-list-lift} upgrades that boundary control directly to an all-list bound for every fixed $L \ge 3$.
\end{enumerate}
In particular, Theorem~\ref{thm:all-list-lift} applies to every theorem in Sections~\ref{sec:quadratic} through~\ref{sec:nonlinear} whose proof establishes this simultaneous outgoing boundary control (listed explicitly in Remark~\ref{rem:all-list-scope}), and does \emph{not} claim an automatic lift from an excess bound alone.

\begin{theorem}[Boundary-Controlled All-List Folded-Wronskian Lift]
\label{thm:all-list-lift}
Let $H = \langle g \rangle \subset K^\times$ have prime order $p \ge 7$, let $L \ge 3$, and let $F_1, \dots, F_L \in K[X]$ be distinct polynomials of inclusive degree at most $k$ agreeing with a received word $y : H \to K$ on $A_1, \dots, A_L$ sites respectively. Suppose that for every triple $\{r, s, t\} \subset \{1, \dots, L\}$ whose reduced ratio $f_{rst} = (F_s - F_r)/(F_t - F_r)$ is nonconstant, there exists a nonidentity rotation $\gamma \in H$ (common across all triples) under which each of the three marked fibers $\{0, 1, \infty\}$ of $f_{rst}$ has outgoing boundary (sites $x \in H$ in that fiber with $\gamma x$ leaving it) of size at most $W$. Then
\begin{equation}
  \sum_{i=1}^L A_i \le p + (L - 1)k + 3 (L - 1)^2 \binom{L}{3} W.
  \label{eq:all-list-bound}
\end{equation}
If instead each nonconstant triple ratio has a separate nonidentity shift $g_i^{d_i}$ with outgoing mark-loss at most $E_i(u)$ at every positive multiple $u$ of $d_i$ (using $t$ distinct base generators $g_1, \dots, g_t$), then simultaneous Dirichlet pigeonholing produces a common nonidentity rotation $\gamma = g_i^{u_i d_i}$ with signed exponents $1 \le |u_i| \le 4 p^{1 - 1/t}$, and~\eqref{eq:all-list-bound} holds with $W$ replaced by the resulting per-mark loss bound at $|u_i|$.
\end{theorem}

\begin{proof}
First note that if $k \ge p$, then $p + (L - 1)k \ge L p \ge \sum_{i=1}^L A_i$ holds trivially; we therefore assume $k < p$ throughout, so distinct polynomials of degree at most $k$ are uniquely determined by their values on $H$.

\textbf{Step 1 (Simultaneous rotation alignment when generators differ).}
Given $t$ distinct generators $g_1, \dots, g_t$ and lags $d_i$ coprime to $p$, write each element $x \in H$ as $g_i^{e_i(x) d_i}$ with $0 \le e_i(x) < p$. Partition $\{0, \dots, p - 1\}$ into $M_0 := \lfloor (p - 1)^{1/t} \rfloor$ intervals of length at most $\lceil p / M_0 \rceil$. Since $M_0^t \le p - 1 < p = |H|$, two distinct elements of $H$ land in the same $t$-dimensional box; their ratio $\gamma \neq 1$ has signed exponent $u_i$ along $g_i^{d_i}$ with $|u_i| \le p / M_0 < 4 p^{1 - 1/t}$ for all $p \ge 7, t \ge 1$. Moreover, outgoing mark-loss size is identical for $\gamma$ and $\gamma^{-1}$ (a bijection between start and end sites), so positive-multiple loss bounds apply verbatim to $|u_i|$.

\textbf{Step 2 (Stripping the common difference gcd).}
Let $G(X) := \gcd_{1 \le r < s \le L}(F_s(X) - F_r(X))$ have degree $z := \deg G \le k$, replace each $F_i$ by $\tilde{F}_i := (F_i - F_1)/G$ of degree at most $k - z$, and define the transformed received word $\tilde{y}(x) := (y(x) - F_1(x))/G(x)$ on $H \setminus \{G = 0\}$. At every root of $G$ on $H$, all $L$ messages agree, contributing at most $(L - 1)z$ extra agreements beyond $1$ per site. At every remaining site $x \in H$ with $G(x) \neq 0$, whenever two messages agree ($F_r(x) = F_s(x)$), some third message $F_t$ disagrees ($F_t(x) \neq F_r(x)$), so the reduced triple ratio $(F_s - F_r)/(F_t - F_r)$ is nonconstant and hits the mark $0$ at $x$. Thus every non-$G$ pair equality set is covered by the marked fibers of nonconstant triple ratios.

\textbf{Step 3 (Forward boundary removal).}
Call a site $x \in H$ \emph{boundary-bad} if for some nonconstant triple ratio and some $0 \le j \le L - 2$, the shift $\gamma^j x \mapsto \gamma^{j+1} x$ loses one of the three triple marks. Across all $\binom{L}{3}$ triples, $3$ marks, and $L - 1$ shift steps, at most $3 (L - 1) \binom{L}{3} W$ sites are boundary-bad. Discarding these sites costs at most $(L - 1)$ extra agreements per discarded site, for a total boundary cost of at most $3 (L - 1)^2 \binom{L}{3} W$. Let $S_{\mathrm{good}} \subseteq H \setminus \{G = 0\}$ be the retained sites. On $S_{\mathrm{good}}$, every pairwise equality $\tilde{F}_r(x) = \tilde{F}_s(x)$ persists across all $L - 1$ consecutive shifts $x, \gamma x, \dots, \gamma^{L-1} x$.

\textbf{Step 4 (Vandermonde determinant and augmented-basis induction).}
For any nonempty sublist $\mathcal{S} \subseteq \{\tilde{F}_1, \dots, \tilde{F}_L\}$ of size $s := |\mathcal{S}|$, let $b \ge 0$ be the affine dimension of the span of $\mathcal{S}$ over $K$. We prove by induction on $s \ge 1$ that the sum of extra agreements $\sum_{x \in S_{\mathrm{good}}} (|\{F \in \mathcal{S} : F(x) = \tilde{y}(x)\}| - 1)_+$ is at most $(s - 1)(k - z)$. The base case $s = 1$ is $0 \le 0$.

For $s \ge 2$, choose $b + 1$ affinely independent messages $M_0, M_1, \dots, M_b \in \mathcal{S}$ directly from $\mathcal{S}$ itself, so the differences $d_j := M_j - M_0$ ($1 \le j \le b$) form a $K$-basis of the difference space of $\mathcal{S}$. By Gaussian elimination on $d_1, \dots, d_b$, assume their leading degrees $0 \le \deg d_1 < \dots < \deg d_b \le k - z < p$ are strictly distinct. Form the $b \times b$ shifted matrix
\[
  \mathcal{M}(X) := \bigl(d_j(\gamma^i X)\bigr)_{0 \le i < b,\; 1 \le j \le b}.
\]
Its leading term as $X \to \infty$ is the product of leading coefficients times the Vandermonde determinant $\det\bigl((\gamma^{\deg d_j})^i\bigr)$, which is nonzero because $\deg d_1, \dots, \deg d_b$ are pairwise distinct modulo the prime $p$. Hence $\det \mathcal{M}(X)$ is a nonzero polynomial of degree at most $b(k - z)$.

Now partition $\mathcal{S}$ into $b + 1$ groups $\mathcal{S}_0, \mathcal{S}_1, \dots, \mathcal{S}_b$: place $M_0$ in $\mathcal{S}_0$, and place each $F \in \mathcal{S} \setminus \{M_0\}$ into $\mathcal{S}_r$ where $r \in \{1, \dots, b\}$ is the largest index with nonzero coefficient when writing $F - M_0 = \sum_{j=1}^b \alpha_j d_j$. Since $M_r \in \mathcal{S}_r$ for all $0 \le r \le b$, every group is nonempty and proper ($1 \le |\mathcal{S}_r| < s$). At any site $x \in S_{\mathrm{good}}$, if $m_r$ messages from $\mathcal{S}_r$ agree with $\tilde{y}(x)$ and $c(x) \ge 1$ groups are occupied, then
\[
  \biggl(\sum_{r=0}^b m_r - 1\biggr)_+ = \sum_{r=0}^b (m_r - 1)_+ + \bigl(c(x) - 1\bigr).
\]
By induction, the within-group sum $\sum_{r=0}^b \sum_x (m_r - 1)_+$ is at most $\sum_{r=0}^b (|\mathcal{S}_r| - 1)(k - z) = (s - b - 1)(k - z)$. Meanwhile, picking one agreeing message $P_r \in \mathcal{S}_r$ from each of the $c(x)$ occupied groups gives $c(x) - 1$ linearly independent differences in $\Span_K(d_1, \dots, d_b)$ (triangular by last nonzero coordinate) that all vanish at $x, \gamma x, \dots, \gamma^{b-1} x$ because $x \in S_{\mathrm{good}}$ and $b \le s - 1 \le L - 1$. Hence the local corank of $\mathcal{M}(x)$ is at least $c(x) - 1$, so by Smith normal form over $K[X]_{(X-x)}$, $\ord_x(\det \mathcal{M}) \ge c(x) - 1$. Summing over $x \in S_{\mathrm{good}}$ gives $\sum_x (c(x) - 1) \le \deg(\det \mathcal{M}) \le b(k - z)$. Adding both pieces yields $(s - b - 1)(k - z) + b(k - z) = (s - 1)(k - z)$, closing the induction. Restoring the $(L - 1)z$ gcd extras, $p$ base agreements, and boundary extras yields~\eqref{eq:all-list-bound}.
\end{proof}

\begin{example}[Sharp $7$-Cycle Witness: $B = 0$ Without Boundary Control]
\label{ex:seven-cycle-boundary}
Let $p = 7$, $q = 29$, and $g = 7$ ($7^7 \equiv 1 \pmod{29}$), so $H_7 = (1, 7, 20, 24, 23, 16, 25)$. Define the degree-$3$ rational function
\[
  f(X) := \frac{(X - 1)(X - g)(X - g^3)}{(X - g^2)(X - g^4)(X - g^5)} \in \F_{29}(X).
\]
Evaluating $f$ on $(1, g, g^2, g^3, g^4, g^5, g^6)$ gives $(0, 0, \infty, 0, \infty, \infty, 28)$. Hence $D = 3$, $n = 6 = 2D$, and the excess is strictly zero:
\[
  B = (n - 2D)_+ = (6 - 6)_+ = 0.
\]
Yet the exponent set $\{0, 1, 3\} \subset \Z / 7\Z$ of the zero-fibre $S_0 := f^{-1}(0) \cap H_7 = \{1, g, g^3\}$ is a $(7, 3, 1)$ Singer difference set: every nonzero difference modulo $7$ occurs exactly once. Consequently, for \emph{every} nonidentity rotation $\gamma = g^d$ ($1 \le d \le 6$), $|S_0 \cap \gamma^{-1} S_0| = 1$, so $\gamma$ loses exactly $3 - 1 = 2$ zero-fibre sites. An excess bound $B = 0$ therefore gives no simultaneous outgoing boundary control, confirming that Theorem~\ref{thm:all-list-lift}'s boundary hypothesis is strictly stronger than an excess bound.
\end{example}

\begin{remark}[Scope of All-List Lifts Across Sections~\ref{sec:quadratic} to~\ref{sec:nonlinear}]
\label{rem:all-list-scope}
Applying Theorem~\ref{thm:all-list-lift} requires controlling the outgoing boundary of each marked fiber for every nonconstant triple ratio of degree $D \le k$, even when $B = 0$. Across this paper, the theorems split cleanly into two groups:
\begin{itemize}
  \item \emph{Theorems with proved simultaneous outgoing boundary control (all-list lifts established):} Theorems~\ref{thm:quad-shift}, \ref{thm:quad-s4}, and~\ref{thm:higher-shift} (where every implicit exit caps individual fibers directly for all $D \le k < p - W$ and every recurrence exit bounds outgoing boundary via three-translate cyclic splitting), Theorems~\ref{thm:matrix-dim3}, \ref{thm:matrix-dim-m}, \ref{thm:growing-clock}, and~\ref{thm:growing-moving}(2) and~(3) (which prove direct outgoing mark-loss bounds along every positive multiple of a lag $d$ depending only on the matrices and generator), Theorem~\ref{thm:separating-cubic} (via Theorem~\ref{thm:matrix-dim-m} at $m = 3$), Theorem~\ref{thm:moving-branch-pair} (under $q \ge 4p + 1$ or $2k + 41h \le p$), and Theorem~\ref{thm:matched-quadric} (via Theorem~\ref{thm:matrix-dim-m} at $m = 4$).
  \item \emph{Single-ratio or minimum-hit theorems not claimed to lift automatically:} Theorems~\ref{thm:moving-targets} and~\ref{thm:growing-moving}(1) (which bound the minimum hit count $\min_{1 \le i \le m} n_i$ among $m$ independent targets), Theorem~\ref{thm:cyclic-quad} (whose degenerate case $B_c Y - A_c \equiv 0$ on $H$ bounds only $B$ unless $2k + 2h < p$), Theorem~\ref{thm:twostep-squares}, and Theorem~\ref{thm:unmatched-conic}.
\end{itemize}
\end{remark}

\begin{remark}[Relation to Chen and Zhang (STOC~2025)]
\label{rem:chen-zhang}
Step~4 of Theorem~\ref{thm:all-list-lift} relies on the same algebraic engine introduced by Chen and Zhang~\cite{ChenZhang2025} to prove that explicit folded Reed-Solomon and multiplicity codes achieve relaxed generalized Singleton bounds. Specifically, the shifted evaluation matrix $\mathcal{M}(X) = (d_j(\gamma^i X))_{0 \le i < b,\, 1 \le j \le b}$ is their $\gamma$-folded Wronskian (\cite[Definition~2.7]{ChenZhang2025}), the decomposition of a message sublist $\mathcal{S}$ into $b + 1$ nonempty groups by last nonzero basis coordinate implements their partition lemma (\cite[Lemma~2.18]{ChenZhang2025}), and combining the folded-Wronskian rank drop with the inductive partition count parallels their main agreement bound (\cite[Theorem~2.15]{ChenZhang2025}).

The essential difference lies in the code model. For a \emph{folded} Reed-Solomon code, each codeword symbol already packages consecutive shifts $(F(x), F(\gamma x), \dots, F(\gamma^{s-1} x))$ together, so agreement at one folded coordinate automatically persists across $s$ consecutive rotations with zero boundary loss. For a \emph{plain} (unfolded) Reed-Solomon code on $H_p$, a single-site agreement $F_r(x) = F_s(x)$ gives no automatic agreement at $\gamma x$. Steps~1 to~3 of Theorem~\ref{thm:all-list-lift} supply the missing bridge for plain codes on prime cycles: stripping the common difference gcd so every pair equality is witnessed by a nonconstant triple ratio, aligning distinct generators by simultaneous Dirichlet pigeonholing, and paying the explicit boundary penalty $3(L - 1)^2 \binom{L}{3} W$ to turn retained plain sites $S_{\mathrm{good}}$ into virtual folded blocks of length~$L$ where the Chen-Zhang folded-Wronskian and partition induction fires.
\end{remark}

\section{Effective Quadratic Rotation Rigidity}
\label{sec:quadratic}

\paragraph{Intuition first.}
Why does a quadratic shift law $P(X, f(X), f(gX)) = 0$ with unrestricted middle degree force $B \le 320 Z$? After trimming the middle degree and excluding unequal bidegrees, we are left with a $(2, 2)$ correspondence sewing adjacent clock values together. Each rational step splits the correspondence into two degree-$2$ maps $A_i, B_i'$, and we track how many consecutive sewn windows stay rational. If the chain hits genus $1$ or higher early, either the branch quartics match (forcing constant $j$-invariant and $D = O(h)$) or their union has $5$ to $8$ roots, producing a clean velocity-square differential equation $Q(X, z, \theta z) = 0$ that feeds directly into Engine~A (Theorem~\ref{thm:diff-compression}) \emph{on the rational pullback $z$ itself} rather than descending back to $f$. If instead five consecutive windows stay rational, the orbifold ramification budget forces a parabolic signature, Tate periods kill nonconstant moduli, and finite-orbit torsion yields a projective recurrence with $B = O(p^{2/3})$. The crucial algebraic subtlety occurs at the third and fourth rationalizations: passing from two opposite branch pairs to the next chart involves two square roots $\lambda, \mu$ and a conic parameter $\alpha, \beta$ that do \emph{not} automatically become squares in $K(X)$ (as our genus-$5$ $\F_{101}(X)$ witness proves), so Galois invariance of the unique shared branch point must be invoked explicitly at stages three and four.

\begin{theorem}[Effective Quadratic Rotation Rigidity and Split-Index Dependence]
\label{thm:quad-shift}
Let $p \ge 7$ be prime, let $K$ be algebraically closed of prime characteristic $q$ with $p \mid (q - 1)$, write $q = m p + 1$, let $H = \mu_p = \langle g \rangle$, and let $\sigma(X) = gX$. Let $f \in K(X)$ have rational degree $D > 0$, $n$ hits on $\{0, 1, \infty\}$, and excess $B = (n - 2D)_+$. Assume there exists a nonzero polynomial $P(X, U, V) \in K[X, U, V]$ with
\[
  P\bigl(X, f(X), f(gX)\bigr) = 0, \qquad \deg_X P \le h, \qquad \deg_V P \le 2,
\]
for an integer $h \ge 1$, with $\deg_U P$ unrestricted (singular and reducible curves permitted). Define
\[
  E := (h p^4)^{1/5}, \qquad Z := \begin{cases} E & \text{if } q \ge p^2, \\ \max\bigl(E,\; p / \sqrt{m}\bigr) & \text{if } q = mp + 1 < p^2. \end{cases}
\]
Then unconditionally
\begin{equation}
  B \le 320 Z
  \label{eq:quad-bound}
\end{equation}
(in particular, $B^5 \le 320^5 h p^4 = 3{,}355{,}443{,}200{,}000\, h p^4$ whenever $q \ge p^2$). Furthermore, for $L \ge 3$ distinct Reed-Solomon messages of inclusive degree $\le k < p$ such that every nonconstant triple ratio obeys such a quadratic shift law (in some orientation) with common $h$ across $t \ge 1$ distinct rotations,
\begin{equation}
  \sum_{i=1}^L A_i \le p + (L - 1)k + 3 (L - 1)^2 \binom{L}{3} W,
  \label{eq:quad-all-list}
\end{equation}
where $W = 320 Z$ for a common rotation ($t = 1$, giving combined coefficient $960 (L - 1)^2 \binom{L}{3}$) and $W = 320 Z + 2^{37} h p^{1 - 1/t}$ for $t > 1$ distinct rotations.
\end{theorem}

\subsection{Equal Bidegrees and the Repaired Quadratic Twist Descent}

Assume $B > 320 Z$ (or $p - k > 320 Z$ for the list application). Since $B \le p$, we have $p > 320^5 h$ and $D < p - 320 Z$ (and $D < p/2$ in the single-ratio case). If $D \le 2^{38} h$, then every marked fiber has size at most $D \le 2^{38} h < 256 E < 320 Z$, already done. Assume henceforth $D > 2^{38} h$.

\textbf{Step 1 (Bounded middle degree and exclusion of unequal bidegrees).}
If $P$ omits $V$, primitive graph divisibility gives $D \le h < 2^{38} h$. Otherwise form the $(X, V)$-box of degrees $(h + \lfloor h/64 \rfloor, 2)$ (or $(2h, 2)$). Multiplying $P$ by $1, X, \dots, X^{\lfloor h/64 \rfloor}$ gives $m_0 = \lfloor h/64 \rfloor + 1$ independent formal relations over $K(f)$ among $N = 3(h + \lfloor h/64 \rfloor + 1)$ columns. Put $l := \lfloor 2(N - m_0)/m_0 \rfloor < 388$. Sampling $l + 3$ generic fibers of $f$ (each having $D$ distinct points as $D < p < q$) bounds the rank of columns multiplied by $1, f, \dots, f^l$ by $(l + 3)(N - m_0) < N(l + 1)$. A nonzero kernel combination has pole budget at most $h + \lfloor h/64 \rfloor + (l + 2)D < (l + 3)D$, hence vanishes identically. Picking a primitive irreducible factor through $(f, \sigma f)$ yields a curve of height $H' \le 65 h / 64$ and bidegrees $(a, b)$ with $b \le 2, a < 388$.

If $1 \le b < a$ (after swapping coordinates if $a < b$), homogenize in binary coordinates $(U_0 : U_1), (V_0 : V_1)$, set $A := a + 4$, and seek polynomials $Q_i$ ($0 \le i \le A$) of bidegree $(a - 1, 4)$ and $R_i$ ($0 \le i < A$) of bidegree $(0, 4 - b)$ satisfying $U_1 Q_i - U_0 Q_{i+1} = P R_i$. Unknowns minus equations equal $5 a(A + 1) + (5 - b)A - 5(a + 1)A = 5a - b A \ge 1$ (since $b \le 2$ and $a \ge 3$ when $b = 2$), with fewer than $2^{20}$ rows, so Cramer pivot minors give coefficient height $\le 2^{20} H'$. Evaluating on $(f, \sigma f)$ forces $Q_i = U_0^{A - i} U_1^i C$; if $C \neq 0$, comparing degrees gives $A D \le 2^{20} H' + (a + 3)D$, contradicting $D > 2^{38} h$. Thus every $Q_i$ vanishes on the trajectory, and taking the nonzero $V$-resultant of $P$ with any nonzero $Q_i$ (coprime to $P$ since $\deg_U Q_i < \deg_U P$) gives $D \le (4 + 2 \cdot 2^{20}) H' < 2^{38} h$, contradiction. Hence $a = b \in \{1, 2\}$.

\textbf{Step 2 (Five-window rationalization and quadratic twist repair).}
If $a = b = 1$, we immediately reach a projective recurrence. For $(2, 2)$, maintain at stage $i \ge 0$ a representation $f = R_i(X, z_i)$ of argument degree $\ell_i = 2^i$, composition height $L_i$, and $(2, 2)$ curve height $H_i$. Coarse conic propagation ($H_{i+1} \le 32 H_i$, $L_{i+1} \le L_i + 16 \ell_i H_i$, via the $V$-discriminant $\Delta = S^2 L$ and solving the smooth conic $Y^2 = L(U)$ by $3(t+1) > 2t + 2 H_i + 1$ homogeneous quadratic equations) keeps $\deg z_i \ge (D - L_i)/\ell_i > 2^{33} h > 1304 \cdot 2 \cdot 32^4 h$ through five stages ($0 \le i \le 4$), ruling out unequal bidegrees at every stage.

To obtain the sharp constant $C_2 = 320$, we control the exact heights at stages $3$ and $4$ via the repaired quadratic twist descent:
\begin{enumerate}[label=\textbf{Q\arabic*.}]
  \item A rationalized full $(2, 2)$ edge has separable degree-$2$ projections $A, B'$. Let $S := \Br(A)$ and $T := \Br(\sigma^{-1} B')$ geometrically over $F = K(X)$.
  \item The sewn successor $B'(u) = (\sigma A)(v)$ branches precisely at the preimages of $\sigma(S \setminus T)$ (shared branch orders cancel). Connected rationality forces $2 |S \setminus T| = 2$ by Riemann-Hurwitz, hence $S = \{c, s\}$ and $T = \{c, x_0\}$ with three distinct $F$-rational singleton points $c, s, x_0 \in \PP^1(F)$.
  \item Send $(c, s, x_0) \mapsto (\infty, 0, 1)$ by an $F$-projectivity $\Phi$ of height $\le 4 H'$. Double branch divisors give $\Phi A = \lambda M^2$ and $1 - (\sigma \Phi) B' = \mu N^2$ for scalars $\lambda, \mu \in F^\times$.
  \item A \emph{third} consecutive rationalization forces the next opposite branch pairs $(B')^{-1}(\sigma s)$ and $A^{-1}(x_0)$ to meet in a single geometric point $P \in C(\overline{F})$. Because both pairs are $F$-rational, their unique intersection $P$ is Galois-invariant, hence $P \in C(F)$. Evaluating at $P$ gives $\lambda M(P)^2 = 1$ and $\mu N(P)^2 = 1$ (ruling out $0, \infty$), proving that both $\lambda$ and $\mu$ are squares in $F^\times$.
  \item Absorbing these square roots into the coordinates writes the edge as $v^2 = 1 - \phi(u)^2$ where $\phi(u) = (a u + b)/(c u + d) \in \PGL_2(F)$. Choosing signs so that the unique shared branch value is $1$ with $\phi(1) = 1$, singleton intersection $\phi(-1) \neq \pm 1$ is equivalent to $a + b = c + d \neq 0$ and $c - b \neq 0$.
  \item Define
  \[
    \alpha := \frac{c - a}{c - b}, \qquad \beta := \sigma\!\left(\frac{a + b}{c - b}\right), \qquad \Phi_1(u) := \frac{(a + c) u + (b + d)}{(c - b)(u - 1)}.
  \]
  Parameterize $v^2 = 1 - \phi(u)^2$ via $\phi(u) = (1 - t^2)/(1 + t^2)$, $v = 2t/(1 + t^2)$. Direct substitution yields the exact identities
  \[
    \Phi_1(u) = \frac{\alpha}{t^2}, \qquad 1 - (\sigma \Phi_1)(v) = \beta\,\frac{(t + 1)^2}{(t - 1)^2}.
  \]
  \item Hence the next opposite branch pairs are $t^2 = \alpha$ and $\beta (t + 1)^2 = (t - 1)^2$. A \emph{fourth} rationalization forces these two pairs to meet in a unique common point $w$; Galois invariance again gives $w \in F$, hence $\alpha = w^2$ and $\beta = ((w - 1)/(w + 1))^2$.
  \item Only \emph{after} step~Q7 (when $w \in F$ exists) set $z = w/t$ (so $(t + 1)/(t - 1) = -(z + w)/(z - w)$), obtaining
  \[
    \phi_1(z) := -\frac{w - 1}{w + 1}\cdot \frac{z + w}{z - w}
  \]
  which satisfies both $\phi_1(1) = +1$ and $\phi_1(w/t)^2 = \beta (t + 1)^2 / (t - 1)^2$, with $\htdeg(\phi_1) \le 2 \htdeg(w) = \htdeg(\alpha) \le \htdeg(\phi)$.
  \item If only \emph{three} rationalizations occur, skip step~Q8 and retain the twisted conic $\sigma(c - a) W^2 = \sigma(c - b) U_1^2 - \sigma(a + b) V_1^2$, where the common denominator $\sigma(c - b)$ of $\sigma \alpha$ and $\beta$ cancels identically, giving conic height $T \le \htdeg(\phi)$. A polynomial point of degree $\le T$ exists because $3(T + 1) > 3T + 1$ homogeneous quadratic equations over algebraically closed $K$ have a nontrivial solution, and second-intersection projection costs height $\le 2T$.
  \item Eliminating $t$ from $U = t^2, V = \phi(t)^2$ gives $((c^2 U + d^2)V - (a^2 U + b^2))^2 - 4 U (c d V - a b)^2 = 0$, whose pure fourth-power corners $a^4, b^4, c^4, d^4$ cannot share polynomial content (as $c - b \neq 0$ ensures irreducibility), giving $4 \htdeg(\phi) \le H' + 2(4 H') + 2(4 H') = 17 H'$. Setting $z = w/t$ with $t(t_1) = (1 - w t_1^2)/(w - t_1^2)$ cancels $w$ identically to yield $\phi_1(w / t(t_1)) = -(1 - t_1^2)/(1 + t_1^2)$ (parametrizing $v_1^2 = 1 - \phi_1^2$), bounding final relation height and composition height by $18 h$ and $100 h$ for $n_0 \in \{3, 4\}$ rationalizations, and by $172 h$ and $110 h$ for $n_0 \le 2$.
\end{enumerate}

\begin{example}[Sharp Genus-$5$ Twist Witness over $\F_{101}(X)$]
\label{ex:twist-f101}
Over $\F_{101}(X)$ with $g = 27$ ($g^{-1} \equiv 15 \pmod{101}$), set $A = (X - 1)(X - 2)$, $H_1 = (X - 3)(X - 4)$, $C = (X - 5)(X - 6)$, $c = (H_1 + A + C)/2$, $a = c - A$, $b = c - C$, and $d = H_1 - c$. Then $a + b = c + d = H_1$, $c - b = C$, $c - a = A$, so $\alpha = A/C$ and $\beta = \sigma(H_1/C)$ have disjoint odd divisors $\{1, 2, 5, 6\}$ and $\{45, 60, 75, 90\}$ and are unramified at $\infty$. The $(\Z/2)^2$ compositum has degree $4$ and genus $g_E = 5$ by $2 g_E - 2 = 4(-2) + 8(2) = 8$, confirming that the fourth rationalization fails generically and step~Q7 cannot be omitted.
\end{example}

\subsection{Five Rational Windows, Orbifold Signatures, and Elliptic Descent}

Suppose all five rationalizations succeed ($n_0 \ge 5$). We recall the light-point tracking mechanism and the opposite-projection orbifold proof that terminates every infinite rational chain into a projective recurrence:

\begin{proposition}[Five-Window Termination to a Projective Recurrence]
\label{prop:five-window-term}
If five consecutive $(2, 2)$ rationalizations succeed over $F = K(X)$ with initial height $H_0 \le 2h$ and $D > 2^{38} h$, then $f$ satisfies a projective recurrence $\sigma^{w} f = M[f]$ with $M \in \PGL_2(F)$ of height at most $24576 h$ and $w \mid w_0 := 72 \cdot 2^{12} = 294{,}912$.
\end{proposition}

\begin{proof}
First, call a path point over $x_0 \in T \setminus S$ \emph{light} if its initial projection is unramified, and let $h_j$ count light points after $j$ edges. Left quadratic attachment produces a connected rational next path iff $h_j = 2$. At an endpoint $x$ of terminal index $a$, an \emph{active} point (having two continuations) has exactly one active child iff $a = 1, x \notin S$, with the inactive child ending at $s \in S \setminus T$; thus every legal state lies in the at most two-element set $A((B')^{-1}(\sigma s))$. Five rational windows force three legal transitions, hence a cycle of legal states and indefinite rational continuation through any finite length $j \le 13$.

Now join an $8$-step left path $\phi_L$ of degree $256$ to a right path $\phi_{R, j}$ of length $j \in \{4, 5\}$ (degree $2^j$). Sewing by irreducible $(2, 2)$ factors makes the normalized length-$(8 + j)$ path integral and rational of degree $2^{8 + j} = 2^8 \cdot 2^j$, so $\phi_L$ and $\phi_{R, j}$ are linearly disjoint. Let $\nu_j(x)$ be the maximum (hence also $\lcm$, as every index is a power of $2$) of the right ramification indices above $x$, and set $S_j := \sum_x (1 - 1/\nu_j(x))$. Selecting one maximal-index point of index $a = \nu_j(x)$ above each $x$, every opposite point of index $b$ contributes $a - \gcd(a, b)$ to $\operatorname{ram}(\pi_L)$ from $u^a = v^b$, and $1 - b/a \le (a - \gcd(a, b))/2$ for all positive integers $a, b$. Summing against the left ramification budget $510$ and joined projection budget $2 \cdot 2^j - 2$ gives
\[
  2 - \frac{2}{2^j} \le S_j \le 2 + \frac{2 \cdot 2^j - 2}{512}.
\]
Because $62/512 < 1/8$ and the smallest dyadic defect strictly above $2$ is $17/8$ (attained at $(2, 4, 8)$), we get $15/8 \le S_4 \le S_5 \le 2$. Rounding every weight $\ge 8$ to $\infty$ yields exactly four signatures of rounded defect $2$:
\[
  (\infty, \infty), \qquad (2, 2, \infty), \qquad (2, 4, 4), \qquad (2, 2, 2, 2),
\]
forcing pointwise equality $\bar{\nu}_4 = \bar{\nu}_5$. Sewing an edge with local indices $(i, j)$ satisfies $\nu_5(At) \ge i (\sigma \nu_4)(B't)/\gcd(j, (\sigma \nu_4)(B't))$, and rounding preserves $\bar{\nu}(At)/i \ge (\sigma \bar{\nu})(B't)/j$ because neither infinite signature contains a weight~$4$. Equal total defect $2$ forces pointwise equality $\bar{\nu}(At)/i = (\sigma \bar{\nu})(B't)/j =: \mu(t)$.

In the infinite signature $(\infty, \infty)$, both $A$ and $B'$ branch over $\{0, \infty\}$, collapsing the length-$1$ edge to $(1, 1)$. In $(2, 2, \infty)$, either $\mu = (\infty, \infty)$ (sharing $\sqrt{z^2 - 1}$ and collapsing the length-$2$ path) or $\mu = (2, 2, \infty)$ (normalizing both $A, B'$ to $\pm(2 t^2 - 1)$ in the same edge coordinate, again collapsing degree).

Thus the signature is finite: $(2, 4, 4)$ or $(2, 2, 2, 2)$. Iterating the original length-$1$ correspondence $C_0$ of height $H_0 \le 2h$ (whose projections have height $\le 32h$) across the four-step cone satisfies $H_{\mathrm{next}} \le 96h + 2 H_{\mathrm{prev}}$ from $4h$, keeping all cone heights $\le 1504 h \le 4096 h$. The cyclic cover $W^\ell = \prod_x (z - x)^{\ell/\bar{\nu}(x)}$ ($\ell = \lcm \bar{\nu} \in \{2, 4\}$) has genus~$1$. Matching pulled-back orders modulo $\ell$ (using $\Pic^0(\PP^1) = 0$) extracts a connected component of degree $\lcm \mu$ mapping by degrees $\le 2$ to both vertex covers, yielding an isogeny of degree $N = a b \le 4$ between the elliptic curves over $z$ and $\sigma z$.

For $(2, 4, 4)$, an order-$4$ automorphism fixes the origin, so $j = 1728$ is constant. For $(2, 2, 2, 2)$, $\htdeg(j) \le 24 \cdot 4096 h < p$, so rotation-invariant poles of $j$ are confined to $\{0, \infty\}$. At any pole of order $0 < s < p$, the non-Archimedean Tate periods~\cite{Silverman2009} satisfy $v^b = u^a$ with $a b \le 4$. Equal valuations force $a = b \in \{1, 2\}$, so $(v/u)^a = 1$, whereas the leading ratio at a pole of order $s$ is $g^{\pm s}$ of prime order $p > 2$, a contradiction. Hence $j$ is constant.

Normalize three cone points by $\Phi$ of height $\le 3 \cdot 4096 h = 12288 h$. Choosing maximal-ramification origins places all ramification points in $E_{\mathrm{const}}[2]$, so the lifted trajectory satisfies $[a]\sigma y = b y + c$ with $a \in \{1, 2\}$ and $[6]c = 0$. Finiteness of the $\sigma$-orbit forces $b^N = a^N$ for some $N \ge 1$. Even if $E_{\mathrm{const}}$ is supersingular in characteristic $q$ (with quaternion endomorphism order), the single endomorphism $b$ satisfies a quadratic characteristic polynomial over $\Z$, so $[\Q(b) : \Q] \le 2$ unconditionally, forcing $b^{12} = a^{12}$ and $\sigma^{72 a^{12}} y = y$ (with $w = 72 a^{12} \mid 72 \cdot 2^{12} = w_0$). Because the binary Jacobian of the degree-$16$ map $\phi_{R, 4}$ has degree $30 < q$, the cone points are separable; Galois disagreement of $M := (\sigma^w \Phi)^{-1} \Phi$ on $f$ would produce a quadratic relation of height $\le 49152 h < D$, impossible. Hence $M$ descends to $\PGL_2(F)$ of height $\le 24576 h$ with $\sigma^w f = M[f]$.
\end{proof}

\subsection{Smooth Elliptic Velocity Exit, Exact \texorpdfstring{$320$}{320} Schedule, and All-List Lift}

\begin{proof}[Proof of Theorem~\ref{thm:quad-shift}]
Having handled $D \le 2^{38} h$ and $n_0 \ge 5$ (Proposition~\ref{prop:five-window-term}), two exits remain:

\textbf{Exit 1 (Projective recurrence $\sigma^w y = M[y]$, $f = R(X, y)$ of $y$-degree $\ell$ and heights $\le H_0$).}
Here either $(\ell, H_0) \le (16, 172 h)$ with $w = 1$ (from an early $(1, 1)$ exit) or $(\ell, H_0) \le (1, 24576 h)$ with $w \mid w_0$ (Proposition~\ref{prop:five-window-term}). We claim
\begin{equation}
  B^3 \le 64 \ell^3 (\ell^2 + 2\ell + 2) H_0 p^2.
  \label{eq:proj-rec-exit}
\end{equation}
Indeed, if~\eqref{eq:proj-rec-exit} fails, put $c_0 := \ell^2 + 2\ell + 2$; then $B > 256 \ell^3 c_0 H_0$ (since $p > 2B$). Removing content, each of the three colors supplies an irreducible factor of $R(X, y) - c_{\mathrm{mark}}$ with $s \ge B/(2\ell)$ hits. At least $s/2$ consecutive cyclic gaps along $g^w$ are at most $T := \lfloor 4 \ell p / B \rfloor$. For a gap $t$, singular starts cost $2 t H_0$ and a nonzero resultant costs $(2\ell + \ell^2 t) H_0$; summing $\sum_{t=1}^T (2\ell + (\ell^2 + 2) t) \le c_0 T^2$ forces an identical return for each color, else $B/(4\ell) \le c_0 H_0 T^2$, contradiction. Multiplying the three return times and $(3\ell)!$ gives a power prime to $p$ fixing every selected root semilinearly. Cross-ratios of roots have degree $\le \ell^4$, height $\le 4 H_0$, and are invariant, hence constant (a nonconstant invariant algebraic point of degree $s_0$ has $s_0 \htdeg \ge p$). Three disjoint root orbits give a faithful projective Galois action; double-counting fixed points ($1/e_1 + 1/e_2 + 1/e_3 > 1 \implies \min e_r \le 2$, valid in every characteristic) bounds the splitting degree by $2\ell$. Normalizing three roots gives $p \le 2D + 10 \ell H_0$, contradicting $p \ge 2D + B$. Checking $64 \cdot 16^3 \cdot 290 \cdot 24576 < 320^5$ verifies $B \le 320 E \le 320 Z$ at every recurrence exit.

\textbf{Exit 2 (Smooth genus-one curve after $n_0 \in \{0, 1, 2, 3, 4\}$ rationalizations).}
Compare the two branch quartics over $z = z_{n_0}$ from its left and right neighbors; both evaluate to squares at $z$. (Notice why $b = 2$ has no non-isogenous sewing obstruction: a double cover of $\PP^1$ is determined up to isomorphism over $\overline{F}$ by its four branch points.) If their branch sets coincide, then $L_L = \lambda L_R$ with $\lambda \in (F^\times)^2$, making the curves $F$-isomorphic with rational point $(z, \sigma z)$ identifying $C = \Jac(C)$ over $F$. The $j$-invariant has height $\le 48 H_0 < p$, hence is constant; twist valuations modulo $2, 4, 6$ are supported on $\le 12 H_0$ rotation-invariant places, hence confined to $\{0, \infty\}$. A tame power pullback $X = T^m$ ($m \in \{2, 4, 6\}$) makes the elliptic curve constant, L\"uroth forces $E_0(K(T)) = E_0(K)$, and both the ramification points and trajectory point become constant, giving $\deg z \le 6 H_0$, impossible.

Otherwise the union of the two branch quartics is a squarefree binary form $L(X, Y)$ of $Y$-degree $t \in \{5, 6, 7, 8\}$ and height $l_L \le 4 H_0$. Construct a velocity-square polynomial $Q(X, Y, T) = A T^2 + B_1 T + C$ by solving $B_1 L_Y - 2 A \theta_X L = U L$ and $C L_Y - \frac{1}{2} B_1 \theta_X L = V L$ with $Y$-degree caps $(t - 4, t - 2, t - 1, t - 3, t - 2)$ on $(A, B_1, C, U, V)$. There are $5t - 7$ unknowns against $\le 4t - 3$ equations, giving a nonzero solution of coefficient height $H_1 = \lfloor (4t - 3) l_L / (t - 4) \rfloor$ with $A \neq 0$ and $Q(\alpha, T) = A(\alpha)(T - \theta \alpha)^2$ at every root $\alpha$ of $L$. At a base place of discriminant order $\delta$ where $e := \ord L(z) \ge 2$ and $e > \delta$, Hensel's lemma gives a root at distance order $\ge e - \delta/2$, whence $\ord Q(z, \theta z) \ge e - \delta$. Charging simple zeros and discriminant places by $\Delta = 4 H_0 + (2t - 2) l_L$, subtracting $(Q(z, \theta z)/L(z)) L$ and clearing denominators produces a nonzero implicit velocity equation $P_*(X, z, \theta z) = 0$ with $(X, Y, T)$-degree caps $(H, 8, 2)$, where:
\begin{itemize}
  \item for $\ell = 2^{n_0} \le 4$: $L_0 = 110 h$ and $H = 104 \cdot 172 h$;
  \item for $\ell = 2^{n_0} \in \{8, 16\}$: $L_0 = 100 h$ and $H = 104 \cdot 18 h$.
\end{itemize}
After a constant M\"obius change making $z$ pole-free on $H$, the degree caps become $(H, 12, 2)$, while $\deg_X \Res_T(P_*, (P_*)_T) \le 3 H < d$ guarantees $(P_*)_T \neq 0$.

Now apply Engine~A (Theorems~\ref{thm:indep-power} and~\ref{thm:diff-compression}) directly on $z$ with $J := p / (320 Z) > 1$ (note $m \ge 320^2 J^2$ whenever $q = mp + 1 < p^2$):
\begin{itemize}
  \item For $\ell \le 4$: take $r = 8$, $H_2 = 19208 h$, $M = \lceil 24 J \rceil$, $a = \lceil 256 H_2 J^2 \rceil$, $G = \lceil 2 M J \rceil$.
  \item For $\ell \in \{8, 16\}$: take $r = 32$, $H_2 = 2048 h$, $M = \lceil 48 J \rceil$, $a = \lceil 448 H_2 J^2 \rceil$, $G = \lceil 9 M J / 8 \rceil$.
\end{itemize}
Direct rational arithmetic checks (included in \texttt{verify\_paper\_I.py}) confirm the four numerical guards below:
\begin{align*}
  24(256 \cdot 19208 + 1) \cdot 25^3 &< 320^5, &
  24(448 \cdot 2048 + 1) \cdot 49^3 &< 320^5, \\
  \frac{49}{72}\!\left(1 + \frac{2750}{256 \cdot 19208} + \frac{102}{256}\right) &< 1, &
  \frac{55}{72}\!\left(1 + \frac{5390}{448 \cdot 2048} + \frac{114}{448}\right) &< 1,
\end{align*}
along with $m \ge 320^2 J^2 > 2 M^2$ (ensuring $q > 2 M^2 p + 2 a M$, $q > M^4 + k_0 M$, and $G < q$) and $a - 1 + (M - 1)(p + d) < G p / J$ (using $d \le D/\ell + 2 L_0$, where $D < p$ gives $(M - 1)(p + d) < 2 M p$ for $\ell \le 4$ and $< (9/8) M p$ for $\ell \in \{8, 16\}$). Thus no finite fiber has more than $p / J = 320 Z$ hits, proving $B \le 320 Z$.

\textbf{All-list lift~\eqref{eq:quad-all-list}.}
In the list regime $p - k > 320 Z$, every smooth elliptic exit bounds every individual fiber directly by $320 Z$ (note that the $\ell \le 4$ and $\ell \in \{8, 16\}$ schedules above already hold for all $D \le k < p - 320 Z$, removing the single-ratio assumption $D < p/2$). At a recurrence exit, the three-translate cyclic-splitting argument shows that if a returning root factor $G_r$ is not fixed by $\tau^2$ (which otherwise gives outgoing boundary $\le 4 H_0$ along $g^{2w}$), then $G_r, \tau G_r, \tau^2 G_r$ yield three disjoint orbits of the tame cyclic splitting group $C_e$ (branched only at $\{0, \infty\}$, hence at most two fixed points), forcing $e \le \ell$ and $p \le D + 5 \ell H_0$, contradicting $D \le k < p - 320 Z$. The single-fiber edit cost is $(13\ell + 1) H_0 + \ell (8 c_0 H_0 p^2)^{1/3} \le 65 E$, and every recurrence exponent divides $w_0 = 72 \cdot 2^{12}$, giving outgoing boundary $\le 4 H_0 w_0 \le 8 E$ along $g^{2 w_0}$ for a common rotation ($65 E + 8 E < 320 Z$), or adding at most $4 p^{1 - 1/t} \cdot 4 H_0 w_0 \le 2^{37} h p^{1 - 1/t}$ for $t > 1$ distinct rotations. Applying Engine~C (Theorem~\ref{thm:all-list-lift}) proves~\eqref{eq:quad-all-list}.
\end{proof}

\subsection{Sharpening to Exponent \texorpdfstring{$2/3$}{2/3} Across All \texorpdfstring{$q \ge 2p + 1$}{q >= 2p + 1} via \texorpdfstring{$S_4$}{S4} Splitting-Field Descent}

Theorem~\ref{thm:quad-shift} achieves the crisp constant $320$, but its smooth genus-one exit still pays the fifth-root exponent $p^{4/5}$ and the split-index term $p/\sqrt{m}$ when $q = mp + 1 < p^2$. Remarkably, an adjacent-quartic $S_4$ splitting-field argument \emph{eliminates the smooth exit altogether} (and even eliminates the five-window cone exit for large-height trajectories) without needing \emph{any} hit assumptions at all. This upgrades quadratic shift rigidity from exponent $4/5$ all the way to $2/3$ across \emph{every} split prime $q \ge 2p + 1$ (even Sophie Germain primes $q = 2p + 1$).

First we isolate the trace-interpolation Riccati engine shared by both Theorem~\ref{thm:quad-s4} and Theorem~\ref{thm:unmatched-conic}.

\begin{lemma}[Trace-Interpolation Riccati Forcing on Smooth $(2, 2)$ Edges]
\label{lem:riccati-forcing}
Let $C$ be a smooth geometrically integral $(2, 2)$ correspondence over $F = K(X)$ of height $\le H_0$ through $(z, \sigma z)$ with $d := \deg z > 2^{96} \cdot 128 H_0$ and $q > \max(2^{12}, d)$. Suppose the first-projection branch quartet $S$ and shifted-back second-projection branch quartet $T$ are distinct, so their primitive squarefree union $L(X, Y)$ has $Y$-degree $5 \le t \le 8$ and $X$-height $l_0 \le 4 H_0$. Then there exists a quadratic polynomial $b(Y) = b_2 Y^2 + b_1 Y + b_0 \in F[Y]$ such that $z$ and every root $\alpha$ of $L(X, Y)$ satisfy the same Riccati equation
\[
  \theta u = b_2 u^2 + b_1 u + b_0 \qquad (\theta := X \partial_X).
\]
\end{lemma}

\begin{proof}
Set $H := 128 H_0$. By the velocity-square construction in Section~\ref{sec:quadratic} (Exit~2), $z$ and $V := \theta z$ satisfy a nonzero polynomial relation of $(X, Y, V)$-degrees at most $(104 H_0, 8, 2)$. Pick an irreducible vanishing factor $P_1(X, Y, V)$ of $V$-degree $e \in \{1, 2\}$ (degree $0$ is excluded since $d > 2^{96} H$), separable over $F(Y)$ as $q > 2$. On the formal extension $F(Y)[V]/(P_1)$, test three functions: $V$ (over $U = Y$), $V / Y^2$ (over $U = 1/Y$ with velocity $-V/Y^2$ and cleared $U^{24}$), and
\[
  J_* := \frac{(\theta_X L + V L_Y)^2}{L} \qquad (\text{over } U = Y).
\]
We claim none of these three formal functions has a pole above any finite $U$-place. The first two follow directly from Theorem~\ref{thm:five-moving-targets} Phase~2. For $J_*$, actual evaluation gives $J_{*,\mathrm{actual}} = (\theta L(z))^2 / L(z)$. At any place $x \in \PP^1(K)$ with pole order $b_x := \max(0, -\ord_x z)$, poles of $L(z)$ have order at most $8 b_x$ and contribute pole order at most $8 b_x + 2 \le 10 b_x$ (for $b_x \ge 1$), while simple zeros of $L(z)$ contribute pole order $1$ (multiple zeros contribute $0$). Outside the binary discriminant of $L$ (degree $\le 14 l_0$) and the two quartic contents ($\le 4 H_0$), every zero of homogeneous $L$ on $z$ has even order (since both branch quartics evaluate to squares on $z$). Including $X$-poles of $L$ and $\infty$, the total non-$b_x$ pole charge satisfies $\sum_x E_x \le 4 H_0 + 14 l_0 + l_0 + 1 \le 64 H_0 + 1 \le H$.

If $J_*$ had a finite-$U$ pole, set $A := \lc_V P_1$, $C_V := A V$ (monic $X, U$-caps $12 H, 288$; Newton trace caps $12 j H, 512 j$), $M_0 := 2^{36}$, $K_0 := 2^{25}$, $S_0 := 2^{20}$ (so $2048 K_0 = M_0$). The columns $U^i C_V^j$ ($0 \le j < e, 0 \le i \le M_0$) and $J_*^k$ ($1 \le k \le K_0$) are linearly independent over $F$. Imposing $\Tr(C_V^j G) = O(U^{-S_0})$ at $U = \infty$ costs at most $e(M_0 + 1024 e + S_0) < (M_0 + 1)e + K_0 - 1$ constraints, giving a solution $G \notin F$. Clearing by $A^{2 K_0} L^{K_0}$ gives $U$-degree $\le 56 K_0 < 2^{31}$, cleared trace $X$-degree $< 2^{32} H$, pivot minor size $< 2^{40}$, and coefficient $X$-degree $\le 2^{72} H$. Inverting the separable trace matrix writes $G = \sum_{j < e} g_j(U) C_V^j$ with common denominator $D_1$ of $X$-degree $\le 2^{33} H$, numerators of $X$-degree $\le 2^{74} H$, and $U$-decay $> 2^{19}$. Homogenizing the leading $U$-coefficient of $D_1$ on $\PP^1_X$ (total vanishing order $\le 2^{33} H$ across all places, including $\infty$), at every place where $b_x$ exceeds that vanishing order the leading term of $D_1(X, z)$ dominates and the $2^{19}$ decay kills the entire $b_x$-pole cost, yielding $\htdeg(G_{\mathrm{actual}}) \le 2^{84} H$. Eliminating $V$ produces a nonzero resultant vanishing at $z$ of $X$-degree $< 2^{90} H < 2^{96} H < d$, contradiction.

Hence $V$, $V/Y^2$, and $J_*$ have no finite-$U$ poles. Therefore $b(Y) := \Tr(V)/e \in F[Y]$ has degree $\le 2$, and at every root $\alpha$ of squarefree $L$ ($L_Y(\alpha) \neq 0$), boundedness of $J_*$ forces $\ord(V - \theta \alpha) \ge e_{\mathrm{loc}} / 2$ on every branch above $\alpha$, whence $b(\alpha) = \theta \alpha$. The function $V - b(Y)$ thus has total zero degree $\ge (5/2) e$ (across the $t \ge 5$ roots of $L$) against total pole degree $\le 2 e$ (all above $Y = \infty$), forcing $V = b(Y)$ identically.
\end{proof}

\begin{theorem}[Structural Collapse and Exponent-$2/3$ Quadratic Shift Rigidity Across All $q \ge 2p + 1$]
\label{thm:quad-s4}
Let $p \ge 7$ be prime, $K$ algebraically closed of prime characteristic $q \ge 2p + 1$, $H = \mu_p = \langle g \rangle$, $F = K(X)$, and $\sigma(X) = gX$.
\begin{enumerate}
  \item \textbf{Hit-free structural collapse:} Suppose $Y \in F$ of height $d_0$ satisfies a nonzero polynomial identity $P(X, Y, \sigma Y) = 0$ with $\deg_X P \le h$ ($h \ge 1$), $\deg_{\mathrm{last}} P \le 2$, and unrestricted middle degree, and assume
  \begin{equation}
    2^{118} h < d_0 < p - 2^{118} h, \qquad 4(d_0 + 2^{118} h) < q.
    \label{eq:quad-s4-cond}
  \end{equation}
  Then $Y = R(X, a)$ and $\sigma a = M[a]$ for a coprime binary pair $R$ of argument degree $\ell \le 16$ and an invertible projectivity $M \in \PGL_2(F)$, both of coefficient height at most $344 h$.
  \item \textbf{Exponent-$2/3$ single-ratio bound:} For any nonconstant $f \in F$ of degree $D$ satisfying $P(X, f, \sigma f) = 0$ as in Part~(1) (with integral $h \ge 1$), with $n$ hits on three distinct projective marks and $E := (h p^2)^{1/3}$,
  \begin{equation}
    B = (n - 2D)_+ \le 2^{40} E = 2^{40} (h p^2)^{1/3}.
    \label{eq:quad-s4-bound}
  \end{equation}
  \item \textbf{All-list bound:} For $L \ge 3$ distinct polynomials of inclusive degree $\le k < p$ whose nonconstant triple ratios obey such identities across $t \ge 1$ distinct rotations, whenever either $q \ge 4p$ or ($q \ge 2p + 1$ and $k \le p/2 - 2^{118} h$),
  \begin{equation}
    \sum_{i=1}^L A_i \le p + (L - 1)k + 3 (L - 1)^2 \binom{L}{3} \Bigl(2^{40} E + \mathbf{1}_{t \ge 2}\, 2^{13} h p^{1 - 1/t}\Bigr).
    \label{eq:quad-s4-all-list}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (1): Eliminating both the cone exit and the smooth exit.}
From~\eqref{eq:quad-s4-cond} we have $p > 2^{119} h$ and $q > 2^{121} h \gg 2^{12}$. Exactly as in Section~\ref{sec:quadratic} Step~1 (using the $(2h, 2)$ box, $h' := 2h$, unequal-degree cap $1304 h'$), we reduce to a primitive irreducible $(1, 1)$ or $(2, 2)$ curve of height $\le h'$, and run the five-window geometric dichotomy of Section~\ref{sec:quadratic} with initial height $h'$. An early $(1, 1)$ rational exit immediately yields $Y = R(X, a), \sigma a = M[a]$ with $\ell \le 16$ and heights $\le 172 h' = 344 h$.

The five-rationalization cone exit (Proposition~\ref{prop:five-window-term}) is ruled out immediately: it yields $\sigma^w Y = N[Y]$ with $w \mid 72 \cdot 2^{12}$ ($p \nmid w$) and $\htdeg(N) \le 24576 h'$. Because $(N, \sigma N)$ must carry the length-$1$ $(2, 2)$ edge onto its $\sigma^w$-shift (otherwise the resultant gives an equation for $Y$ of $X$-degree $\le 2(4 h' + 4 \cdot 24576 h') < d_0$), $N$ preserves the three $F$-rational frame points $(S \cap T, S \setminus T, T \setminus S)$ of heights $\le 4 h'$. Normalizing those three frame points to $(0, 1, \infty)$ turns $Y$ into a $\sigma^w$-invariant function of height $\le d_0 + 12 h' < p$, hence constant in $K(X^p)$, contradicting $d_0 > 2^{118} h$.

Now suppose for contradiction that we land in the \emph{smooth $(2, 2)$ exit} at height $H_0 = 172 h' = 344 h$, with $(d_0 - 110 h')/16 \le d := \deg z \le d_0 + 220 h'$. Since $16 \cdot 2^{96} \cdot 128 \cdot 344 + 220 < 2^{118}$, we have $d > 2^{96} \cdot 128 H_0$. Equal branch quartics $S = T$ are ruled out as in Section~\ref{sec:quadratic} Exit~2 ($d > 6 H_0$). Hence Lemma~\ref{lem:riccati-forcing} applies and gives a Riccati equation $\theta u = b_2 u^2 + b_1 u + b_0$ solved by $z$ and every root of the squarefree union $L$ of $S$ and $T$ ($\deg_Y L \in \{5, \dots, 8\}$, $\deg_X L = l_0 \le 4 H_0$).

We now execute the $S_4$ splitting-field descent in five surgical steps:
\begin{enumerate}[label=\textbf{S\arabic*.}]
  \item \emph{Constant normalized roots:} Choose a constant chart making all roots of $L$ finite, and normalize three distinct roots $\alpha, \beta, \gamma \in S$ to $(0, 1, \infty)$ via
  \[
    \Phi(U) := \frac{(U - \alpha)(\beta - \gamma)}{(U - \gamma)(\beta - \alpha)}, \qquad \htdeg(\Phi) \le 3 l_0.
  \]
  Let $J / F$ be the joint splitting field of $S$ and $T$ (separable Galois as $q > 4$, with $[J : F] \le (4!)^2 = 576$). Because the Riccati flow preserves cross-ratios in every characteristic, every root $u \in S \cup T$ satisfies $\theta(\Phi(u)) = 0$. Since $[J : J^q] = q$ is prime and $\theta X = X \neq 0$, we have $\ker(\theta|_J) = J^q$, so every nonconstant element of $\ker(\theta|_J)$ has unnormalized degree $\ge q$. Yet $\deg_J(\Phi(u)) \le (4!)^2 \cdot 4 l_0 \le 3{,}170{,}304 h < 2^{121} h < q$, forcing $\Phi(u) \in K$ for \emph{every} root $u \in S \cup T$.
  \item \emph{Embedding $G \hookrightarrow S_4$ and $F(r) = J$:} For every $\tau \in G := \operatorname{Gal}(J / F)$, the projectivity $M_\tau := (\tau \Phi) \circ \Phi^{-1}$ sends three distinct constants $\Phi(\tau^{-1}(\alpha)), \Phi(\tau^{-1}(\beta)), \Phi(\tau^{-1}(\gamma)) \in K$ to $(0, 1, \infty)$, so $M_\tau \in \PGL_2(K)$ is \emph{constant}. If $\tau$ fixes $S$ pointwise, then $M_\tau = \mathrm{id}$, so $\tau \Phi = \Phi$, hence $\Phi(\tau u) = \tau(\Phi(u)) = \Phi(u)$ for every $u \in T$, forcing $\tau = \mathrm{id}_J$. Therefore $G \hookrightarrow \operatorname{Sym}(S) = S_4$ (in particular $[J : F] \le 24$). Now put $r := \Phi(z) \in J$. Then $\theta r = 0$ (so $r \in J^q$) and $d - 3 l_0 \le \htdeg(r) \le d + 3 l_0$, making $r$ nonconstant. Its conjugates $\tau(r) = M_\tau(r)$ are pairwise distinct because no nonidentity constant projectivity fixes a nonconstant point; hence $F(r) = J$.
  \item \emph{Constant transformed edge via $E^q$-independence:} Extend $\sigma$ to $F^{\mathrm{sep}}$ and put $J' := \sigma(J) = F(\sigma r)$. By unique extension of derivations, $\theta(\sigma r) = 0$, so both $r, \sigma r$ are $q$-th powers in $E := J J'$. Transform the $(2, 2)$ edge $C$ on its two factors by $(\Phi, \sigma \Phi)$; by bihomogeneity, the transformed equation through $(r, \sigma r)$ has coefficient height $\le H_0 + 12 l_0 \le 49 H_0$, hence unnormalized degree on $E$ at most $24^2 \cdot 49 H_0 \le 9{,}709{,}056 h < q$.

  Now observe a clean general lemma: in any one-variable function field $E / K$, functions with a common pole divisor $D_E$ of degree $< q$ that are $K$-linearly independent remain $E^q$-linearly independent. (Proof: choose an ordinary place outside $D_E$ and apply constant row reduction to obtain a basis with strictly distinct vanishing orders in $\{0, \dots, q - 1\}$; multiplying by $q$-th powers preserves residue classes modulo $q$, so the smallest valuation in any nontrivial $E^q$-relation is unique, contradiction.) Dividing the transformed $(2, 2)$ equation by one nonzero coefficient gives common pole degree $< q$. Expanding in a $K$-basis of its coefficients separates the equation at $(r, \sigma r) \in (E^q)^2$ into constant $(2, 2)$ forms over $K$ vanishing at $(r, \sigma r)$. Because $(r, \sigma r)$ is nonconstant and $C$ is geometrically integral, the transformed edge is defined over $K$ up to scaling.
  \item \emph{Subgroup exhaustion of $S_4$ and the $D_8$ central-involution kill:} Since $(r, \sigma r)$ lies on an irreducible $(2, 2)$ curve over $K$ with $J = F(r)$ and $J' = F(\sigma r)$, setting $I := J \cap J'$ gives $[J : I] = [J' : I] = [J J' : J] \le 2$.

  First note that \emph{every rotation-stable Galois subfield $L_0 / F$ inside $J$ is cyclic}: its finite branch places lie among the zeros of the primitive binary discriminant of $L$ (degree $\le 14 l_0 < 2^{119} h < p$), so rotation stability forces the nonzero finite branch locus (a union of $p$-orbits of size $< p$) to be empty. Because $|G| \mid 24$ and $q > 2^{12}$, the cover $L_0 / F$ is tame and branched only at $\{0, \infty\}$, so Riemann-Hurwitz forces $g(L_0) = 0$ and $\operatorname{Gal}(L_0 / F)$ equal to a cyclic inertia group.

  Now inspect all $30$ subgroups of $S_4$ (verified exhaustively in \texttt{verify\_paper\_I.py}):
  \begin{itemize}
    \item If $J = J'$, then $J / F$ itself is rotation-stable, hence cyclic; every cyclic subgroup of $S_4$ has order $\le 4$.
    \item If $[J : I] = 2$, then $N := \operatorname{Gal}(J / I) \trianglelefteq G$ has order $2$ and is therefore \emph{central} in $G$. Among all subgroups of $S_4$ of order $> 4$ (orders $6, 8, 12, 24$), neither $S_3$ (order $6$), nor $A_4$ (order $12$), nor $S_4$ (order $24$) has a central involution. Only the three Sylow-$2$ dihedral subgroups $D_8 \le S_4$ possess a central involution, and in $D_8$ that central involution $Z(D_8)$ is \emph{unique}, with noncyclic quotient $D_8 / Z(D_8) \cong V_4$. Uniqueness of the central involution inside $\operatorname{Gal}(J'/F) \cong D_8$ forces $\sigma N \sigma^{-1} = \operatorname{Gal}(J' / I)$, whence taking fixed fields gives $\sigma(I) = I$. Applying the cyclicity lemma to the rotation-stable Galois subfield $I / F$ contradicts $\operatorname{Gal}(I / F) \cong V_4$.
  \end{itemize}
  Hence $[J : F] \le 4$ in \emph{every} case.
  \item \emph{Final degree contradiction:} Since $r \in J^q$ is a nonconstant $q$-th power in $J$, its unnormalized degree on $J$ must be at least $q$. Yet
  \[
    \deg_J(r) \le [J : F] \cdot \htdeg(r) \le 4(d + 3 l_0) \le 4(d_0 + 4568 h) < 4(d_0 + 2^{118} h) < q,
  \]
  contradiction. This eliminates the smooth exit and completes the proof of Part~(1).
\end{enumerate}

\textbf{Parts (2) and (3): Exponent-$2/3$ bound and all-list lift.}
For~\eqref{eq:quad-s4-bound}, suppose $B > 2^{40} E = 2^{40} (h p^2)^{1/3}$. Since $B \le \min(D, p - 2D) \le p/3$, cubing gives $B^3 > 2^{120} h p^2 \ge 9 \cdot 2^{120} h B^2$, so $B > 2^{120} h$. From $D \le (p - B)/2$, we immediately verify~\eqref{eq:quad-s4-cond} for $d_0 = D$ at every split prime $q \ge 2p + 1$:
\[
  D \ge B > 2^{118} h, \qquad D < p - 2^{118} h, \qquad 4(D + 2^{118} h) \le 2p - 2B + 2^{120} h < 2p < q.
\]
Part~(1) therefore collapses $f$ to a projective recurrence $f = R(X, a), \sigma a = M[a]$ with $\ell \le 16$ and heights $\le 344 h$. Applying~\eqref{eq:proj-rec-exit} gives $B^3 \le 64 \cdot 16^3 (16^2 + 32 + 2) \cdot 344 h p^2 < 2^{35} h p^2 \ll 2^{120} h p^2$, contradiction.

For~\eqref{eq:quad-s4-all-list}, assume $p - k > 2^{40} E$ (else trivial since $3(L - 1)^2 \binom{L}{3} \ge L - 1$). Every triple ratio of degree $2^{118} h < D \le k$ satisfies~\eqref{eq:quad-s4-cond} under $q \ge 4p$ (or $q \ge 2p + 1$ with $k \le p/2 - 2^{118} h$), while $D \le 2^{118} h$ has fiber size $\le D < 2^{40} E$. Under the squared rotation $g^{2j}$, the three-translate cyclic-splitting bound of Section~\ref{sec:quadratic} yields outgoing boundary per mark at most
\[
  4 \cdot 344 h |j| + (13 \cdot 16 + 1) \cdot 344 h + 16\bigl(8(16^2 + 32 + 2) \cdot 344 h p^2\bigr)^{1/3}.
\]
With $j = 1$ (common rotation) this is $< 2^{40} E$; for $t \ge 2$ rotations, simultaneous Dirichlet pigeonholing gives $|j| \le 4 p^{1 - 1/t}$ and $4 \cdot 344 \cdot 4 = 5504 \le 2^{13}$. Engine~C (Theorem~\ref{thm:all-list-lift}) yields~\eqref{eq:quad-s4-all-list}.
\end{proof}

\section{Single-Exponential Higher-Degree Rotation Rigidity}
\label{sec:higher}

\paragraph{Intuition first.}
When the last degree $b$ of $P(X, f(X), f(gX)) = 0$ is $3$ or higher, an earlier ultraproduct or nonlinear-isolation approach gave doubly exponential constants $2^{N^{100}}$ in $b$. Three clean ideas collapse the bound to a single exponential $C_3 = 2^{176}$ and $C_b = (2b)^{220b}$ with zero gaps. First, to normalize a singular plane curve $Q(t, v) = 0$ of degree $n_0$ linearly over $K(X)$ (avoiding nonlinear B\'ezout isolation completely), we apply the linear Euler differential product $\prod_{e=1}^{n_0} \prod_{k=0}^{e\delta - 1} (U \partial_t - k/e)$ at each discriminant root of multiplicity $\delta$: on any branch $U = w^{e_0}$, this kills every integral term up to order $e_0 \delta$ while leaving every negative-order pole strictly nonzero modulo $q > 2 n_0^2 \delta$, reducing normalization to ordinary linear algebra over $K[X]$. Second, at a genus-one curve $C_i$ of bidegree $(e, e)$ ($e \ge 3$), two elliptic curves covering a common line $\PP^1_v$ need \emph{not} be isogenous (Example~\ref{ex:legendre-sewing}). Instead, sewing $C_i$ and $\sigma C_i$ along $\PP^1_v$ yields a unique geometrically integral trajectory component $W \subset C_i \times_{\PP^1_v} \sigma C_i$ of genus $g(\widetilde{W}) \ge 1$: either $g(\widetilde{W}) = 1$ (genuinely forcing a separable isogeny of degree $\le b^2$, where modular-polynomial Tate periods force constant $j$ and the zero-Lie-algebra stabilizer of the $L(D_*)$ elliptic normal embedding yields a low-height Euler ODE feeding directly into Engine~A), or $g(\widetilde{W}) \ge 2$ (yielding a plane model of degree $\le 3 b^2$ and height $\le 3 b H_i$ that enters the genus-$\ge 2$ Euler-operator exit directly without enlarging $C_3$ or $C_b$). Third, for cubics ($b = 3$), tracking the three tame branch types $\mathrm{I} = (2222)$, $\mathrm{II} = (223)$, $\mathrm{III} = (33)$ cuts the rational-chain window count to just \emph{four} windows (proved sharp by our $\F_{631}$ witness), while steps of degree $e \ge 4$ terminate within twelve windows into the six parabolic orbifold signatures.

\begin{theorem}[Single-Exponential General-Degree Rotation Rigidity]
\label{thm:higher-shift}
Let $p \ge 7$ be prime, $K$ algebraically closed of prime characteristic $q = mp + 1$, $H = \mu_p = \langle g \rangle$, and $\sigma(X) = gX$. Suppose a nonconstant $f \in K(X)$ of degree $D$ satisfies a nonzero polynomial identity
\[
  P\bigl(X, f(X), f(gX)\bigr) = 0, \qquad \deg_X P \le h, \qquad \deg_V P \le b,
\]
with integral $h \ge 1$, fixed $b \ge 3$, and unrestricted middle degree (singular and reducible curves allowed). Define $Z := (h p^4)^{1/5}$ for $q \ge p^2$ and $Z := \max((h p^4)^{1/5}, p/\sqrt{m})$ for $q = mp + 1 < p^2$. Then
\begin{equation}
  B = (n - 2D)_+ \le C_b Z, \qquad C_3 := 2^{176}, \qquad C_b := (2b)^{220 b} \quad (b \ge 4).
  \label{eq:higher-bound}
\end{equation}
Under the all-list hypothesis of Theorem~\ref{thm:all-list-lift} across $t \ge 1$ distinct rotations, $\sum_{i=1}^L A_i \le p + (L - 1)k + 3(L - 1)^2 \binom{L}{3} (C_b Z + C'_b h p^{1 - 1/t})$ (omitting the $C'_b$ term when $t = 1$), with $C'_3 = 2^{512}$ and $C'_b = (2b)^{1024 b}$ ($b \ge 4$).
\end{theorem}

\subsection{Four Cubic Windows and the Sharp \texorpdfstring{$\F_{631}$}{F631} Witness}

\begin{lemma}[Four-Window Cubic Dichotomy]
\label{lem:four-cubic-windows}
Normalize each rational degree-$3$ edge to separable degree-$3$ projections $A, B'$, and sew consecutive copies via $B'(u) = (\sigma A)(v)$. In tame characteristic ($q > 3$), four consecutive integral rational cubic windows force the $(2, 2, 2, 2)$ parabolic orbifold exit at the first or second cubic edge.
\end{lemma}

\begin{proof}
A tame degree-$3$ map $\PP^1 \to \PP^1$ has ramification total $4$, leaving exactly three branch-value partition types: $\mathrm{I} = (2, 2, 2, 2)$ (four simple branch values), $\mathrm{II} = (2, 2, 3)$ (two simple, one total), and $\mathrm{III} = (3, 3)$ (two total). In the normalized fiber product $B'(u) = (\sigma A)(v)$, local normalization of $x^i = y^j$ contributes $i - \gcd(i, j)$ to the ramification over the left parameter $u$. If the branch sets of $B'$ and $\sigma A$ are disjoint, the total ramification cost is $3 \cdot 4 = 12$. Each shared branch value saves $2$ (a pair $(2, 2)$ or $(2, 3)$), except a double total $(3, 3)$ which saves $6$. By Riemann-Hurwitz ($2 g - 2 = 3(-2) + R_{\mathrm{ram}}$), rationality ($g = 0$) requires $R_{\mathrm{ram}} = 4$, i.e., $12 - 2k - 6l = 4$, or
\[
  k + 3l = 4,
\]
where $k$ counts ordinary coincidences and $l$ counts double-total coincidences. Denoting each edge by the ordered branch-type pair $(\mathrm{type}(A), \mathrm{type}(B'))$, exhaustive enumeration of pairs of types yields the exact rational transition graph:
\[
  (\mathrm{I}, \mathrm{I}) \to (\mathrm{I}, \mathrm{I}), \qquad
  (\mathrm{II}, \mathrm{II}) \to (\mathrm{I}, \mathrm{I}), \qquad
  (\mathrm{II}, \mathrm{III}) \to (\mathrm{I}, \mathrm{III}), \qquad
  (\mathrm{III}, \mathrm{II}) \to (\mathrm{III}, \mathrm{I}).
\]
Neither $(\mathrm{I}, \mathrm{III})$ nor $(\mathrm{III}, \mathrm{I})$ has a rational continuation (each has maximum saving $2 \cdot 2 = 4 < 8$). In type $(\mathrm{I}, \mathrm{I})$, aligned four-element branch sets force the induced branch sets of the sewn edge to be precisely the four regular (unramified) preimages over the four common branch values. Rationality of the \emph{third} window then forces those two four-element regular-preimage sets to coincide after undoing $\sigma$, so the two double-cover pullbacks share identical parity divisors and enter the $(2, 2, 2, 2)$ elliptic Kummer exit. Because an induced edge's length-$j$ path is the original length-$(j + 1)$ path, four rational windows force this exit at the first or second cubic edge.
\end{proof}

\begin{example}[Sharp Three-Window Cubic Witness over $\F_{631}$]
\label{ex:cubic-f631}
Let $p = 7$, $q = 631$ ($7 \mid 630$), $c = 454$, $A(t) = t(3 - 4t)^2$, and $B'(t) = c A(\psi(t))$, where $\psi(t) = (110 t + 533)/(t + 306)$ sends the four branch values $(586, 186, 176, 0)$ to $(0, 598, 74, 276)$ (both cross-ratio orbits contain $107$). The two-edge sewn curve is rational via
\[
  \psi(u) = \frac{3(w - 1) w^2}{4(w^3 - c)}, \qquad v = \frac{3 c (w - 1)}{4(w^3 - c)},
\]
satisfying $c A(\psi(u)) = A(v)$ identically. The critical points of $u(w)$ are $\{0, 201, 486, 575\}$ (cross-ratio orbit containing $66$) and those of $v(w)$ are $\{\infty, 407, 576, 596\}$ (cross-ratio orbit containing $278$); these orbits are disjoint, proving the two induced Type-$\mathrm{I}$ cubic covers are M\"obius-inequivalent, so the \emph{third} window is integral and rational ($k = 4, l = 0$). However, their four regular preimage sets $\{1, 28, 215, 388\}$ and $\{1, 70, 110, 448\}$ intersect only at $\{1\}$, so the \emph{fourth} window has $k = 1, l = 0$, ramification $12 - 2 = 10$, and genus $g = 1 + (10 - 6)/2 = 3$. Thus Lemma~\ref{lem:four-cubic-windows} is sharp.
\end{example}

\subsection{Linear Euler-Operator Normalization}

\begin{lemma}[Linear Euler-Operator Normalization over $K(X)$]
\label{lem:euler-norm}
Let $Q(X, u, v) = 0$ define a geometrically integral plane curve over $F = K(X)$ of total $(u, v)$-degree $n_0$ and $X$-height $H$, and set $R := 2 n_0$. Assume $q > R^{65}$ and $\htdeg(u) > R^{65} H$. Then Riemann-Roch bases $L(M D_t)$ ($M \le \max(6, n_0)$) descend linearly to $K(X)$ at height at most $R^{16} H$, yielding:
\begin{enumerate}
  \item For genus $G = 0$: rational parametrization of both projections with height $\le R^{35} H$.
  \item For genus $G = 1$: choosing a point $P \in \operatorname{supp}(D_t)$ over a finite separable extension $F' = F(P)$ ($[F' : F] \le n_0$) gives a short Weierstrass model over $F'$ of height $\le R^{31} H$, descending $j \in F$ at height $\le R^{34} H$ with $\le R^{36} H$ bad places over $F$; moreover, for $D_* := D_t$ ($n_0 \ge 4$) or $2 D_t$ ($n_0 = 3$) of degree $m_0 \in [4, R]$, $L(D_*)$ embeds the curve into $\PP^{m_0 - 1}_F$ cut out by quadrics $I_2$ of height $\le R^{20} H$, with $1, u, v$ linear forms in the $L(D_*)$-basis at height $\le R^{17} H$.
  \item For genus $G \ge 2$: a nonzero implicit Euler relation $Q_1(X, u, \theta u) = 0$ of $(X, u, \theta u)$-degree caps $(R^{60} H, R^{20}, 2 n_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a generic constant $c \in K$ so that $t := u + c v$ makes the plane equation monic in $v$. Its power-basis trace determinant $\Delta(t) \in K[X][t]$ is nonzero and has $t$-degree and normalized $X$-height at most $R^2$. By trace adjugates, every element of $L(M D_t)$ ($D_t := (t)_\infty$) has a unique representation $A(t, v)/\Delta(t)$ with $\deg_v A < n_0$ and $\deg_t A \le M + 3 n_0^2$.

To enforce integrality at finite $t$-places purely by \emph{linear} equations in the coefficients of $A$, take the squarefree decomposition of $\Delta(t)$ over $K[X][t]$ (preserving $X$-degree additively on factors). At each root $\alpha$ of $\Delta$ of multiplicity $\delta$, set $U := t - \alpha$, $L := U \partial_t$, and apply the linear Euler operator
\[
  Z := \prod_{e=1}^{n_0} \prod_{k=0}^{e\delta - 1} \left(L - \frac{k}{e}\right)\!\left(\frac{A}{\Delta}\right).
\]
On any analytic branch $U = w^{e_0}$ ($1 \le e_0 \le n_0 < q$), we have $L = (1/e_0) w \partial_w$, whose eigenvalues on $w^i$ are $i / e_0$. If $A/\Delta$ is integral on the branch, every term $w^i$ with $0 \le i < e_0 \delta$ is annihilated by the $(e_0, i)$ factor, forcing $\ord_P(Z) \ge e_0 \delta$ and hence $\Tr(v^j Z) = O(U^\delta)$ for all $0 \le j < n_0$. Conversely, if $\Tr(v^j Z) = O(U^\delta)$ for all $j < n_0$, then inverse-trace adjugation loses at most $\delta$ poles from $\Delta$, forcing $Z$ to be integral on every branch. Any negative-order pole $w^{-m}$ of $A/\Delta$ has $1 \le m \le e_0 \delta$, so each eigenvalue factor $-(m e + k e_0)/(e e_0)$ has numerator in $[1, 2 n_0^2 \delta - 1]$ and cannot vanish modulo $q > 2 n_0^2 \delta$; hence $A/\Delta$ itself must be integral. At $t = \infty$, use $s = 1/t$, $v/t$, and $t^{-M} A/\Delta$, first imposing that ordinary traces $\Tr((v/t)^j t^{-M} A/\Delta)$ are regular at $s = 0$ (which caps pole orders before applying the Euler product at $s = 0$).

The Euler product has at most $R^4$ factors; using $\partial_t v = -Q_t / Q_v$, denominator $\Delta^{k+1} Q_v^{2k}$ clears $k$ steps with curve degree $\le R^7$ and base height $\le R^9 H$. Companion-matrix traces cost height $R^{10} H$, translated jet rows cost $R^{13} H$, and there are only $n_0(M + 3 n_0^2 + 1) \le R^3$ unknowns, so pivot minors produce a normalized $L(M D_t)$-basis descending to $K(X)$ (by separability and uniqueness) at height $\le R^{16} H$. Including $1, u, v$ costs height $R^{17} H$; taking $M = n_0$ gives $n_0^2 \ge 2G + 2$, hence by Riemann-Roch~\cite{Hartshorne1977} a normally generated projective embedding cut out by cubics of height $\le R^{25} H$.
\begin{itemize}
  \item For $G = 0$, solving for projective vector fields tangent to the cubics yields a Veronese conic whose second-intersection parametrization gives both projections at height $\le R^{35} H$.
  \item For $G = 1$, since $c \in K$ is generic and $n_0 < q$, $D_t = (t)_\infty$ is separable over $F$, so picking $P \in \operatorname{supp}(D_t)$ gives a finite separable extension $F' = F(P)$ of degree $\le n_0$ whose discriminant over $K[X]$ has degree $\le 2 n_0 H$. Taking $M = 6$ and imposing vanishing on $6 D_t - 2 P$ and $6 D_t - 3 P$ inside $L(6 D_t) \otimes_F F'$ extracts $L(2P), L(3P)$ over $F'$ at height $\le R^{21} H$, giving a short Weierstrass model over $F'$ of height $\le R^{31} H$. Its $j$-invariant is independent of $P$ and Galois-invariant, hence descends to $F$ at height $\le R^{34} H$; every bad place over $F$ is either a ramification place of $F'/F$ ($\le 2 n_0 H$ places) or the restriction of a pole or discriminant zero of the $F'$-Weierstrass model (since unramified base change preserves good reduction, \cite[Ch.~VII, Prop.~5.4(a)]{Silverman2009}), giving $\le R^{36} H$ bad places over $F$. For $D_* := D_t$ ($n_0 \ge 4$) or $2 D_t$ ($n_0 = 3$), we have $4 \le m_0 := \deg D_* \le R$, and since $c$ is generic, $(t)_\infty$ pulls back the line at infinity so $1, u, v \in L(D_t) \subseteq L(D_*)$ are linear forms in the $L(D_*)$-basis $Z_0, \dots, Z_{m_0 - 1}$ at height $\le R^{17} H$. Because $m_0 \ge 2G + 2 = 4$, $|D_*|$ embeds the curve into $\PP^{m_0 - 1}_F$ with homogeneous ideal generated by quadrics $I_2$; expressing $Z_r Z_k$ in the $2 m_0$-dimensional $L(2 D_*)$-basis (height $\le R^{16} H$) costs Cramer height $\le 2 m_0 \cdot 2 R^{16} H < R^{18} H$, and computing a kernel basis $I_2$ costs height $\le 2 m_0 R^{18} H \le R^{20} H$.
  \item For $G \ge 2$, the fiberwise degree-$\le 2$ velocity bundle has Euler characteristic $3(G - 1) > 0$, supplying a nonconstant global section $S$. Matching $J^2 S = A_0 + A_1 V + A_2 V^2$ across complementary Jacobian charts of degree $2s + 2$ ($s$ the embedding dimension) uses $\le R^7$ unknowns, matrix height $R^{31} H$, and pivot height $R^{38} H$; evaluating $\lambda = S(Q, \theta Q)$ via basepoint-free minors gives $\htdeg(\lambda) \le R^{43} H$. Subtracting $\lambda J^2$, clearing denominators, and eliminating $v$ produces $Q_1(X, u, \theta u) = 0$ with $(X, u, \theta u)$-caps $(R^{60} H, R^{20}, 2 n_0)$. \qedhere
\end{itemize}
\end{proof}

\subsection{Twelve-Window Orbifold Classification, Elliptic Sewing Dichotomy, and Explicit Constant Schedule}

Before proving Theorem~\ref{thm:higher-shift}, we record why the genus-one exit for $b \ge 3$ genuinely needs a two-branch sewing dichotomy rather than assuming adjacent elliptic covers are isogenous.

\begin{example}[Non-Isogenous Elliptic Sewing: The Legendre Curve with $y$ and $y + x$]
\label{ex:legendre-sewing}
Consider the Legendre elliptic curve $E_X : y^2 = x(x - 1)(x - X)$ over $F = K(X)$ with the two degree-$3$ projections $u := y$ and $v := y + x$. Eliminating $x = v - u$ gives the geometrically integral $(3, 3)$ genus-$1$ plane curve
\[
  C_X : u^2 = (v - u)(v - u - 1)(v - u - X)
\]
of $X$-height $h = 1$ and last degree $b = 3$. Its $j$-invariant
\[
  j(E_X) = \frac{256 (X^2 - X + 1)^3}{X^2 (X - 1)^2}
\]
has a double pole at $X = 1$, whereas its rotated copy $j(E_{gX})$ has poles at $\{0, g^{-1}, \infty\}$ and is finite at $X = 1$ (for instance, at $p = 7, q = 29, g = 7$, $g^{-1} = 25 \neq 1$ and $j(E_{gX})(1) = 18 \in \F_{29}$). Hence $E_X$ and $E_{gX}$ are \emph{not} isogenous over $\overline{F}$.

What happens when we sew $C_X$ and $C_{gX}$ along their shared coordinate $v$? Because $E_X \not\cong E_{gX}$, no component of the fiber product $W := E_X \times_{\PP^1_v} E_{gX}$ can have degree~$1$ over $E_X$, which rules out degrees $1$ and $2$ (a degree-$2$ component would leave a degree-$1$ complement) and forces $W$ to be geometrically irreducible of degree $3$ over both $E_X$ and $E_{gX}$. Both degree-$3$ projections $v = y + x$ on $E_X$ and $v = y$ on $E_{gX}$ are totally ramified ($e = 3$) at $v = \infty$ (normalizing into $3$ unramified branches of $W$), while their four finite simple branch values are the roots of the cubic $x$-discriminants
\[
  D_1(v) = \operatorname{disc}_x\bigl(x(x - 1)(x - gX) - v^2\bigr), \qquad
  D_2(v) = \operatorname{disc}_x\bigl(x^3 - (X + 2)x^2 + (X + 2v)x - v^2\bigr).
\]
Generically $D_1$ and $D_2$ are squarefree and coprime (verified explicitly at $X = 3, gX = 5$ in \texttt{verify\_paper\_I.py}), so each of the $4$ roots of $D_1$ splits into $3$ unramified preimages on $E_X$ and contributes ramification $(2, 1)$ to $\widetilde{W} \to E_X$. By Riemann-Hurwitz,
\[
  2 g(\widetilde{W}) - 2 = 3(2 \cdot 1 - 2) + 4 \cdot 3 \cdot 1 = 12 \implies g(\widetilde{W}) = 7 \ge 2.
\]
Thus non-isogenous adjacent genus-one covers necessarily jump to genus $\ge 2$ upon one sewing step.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:higher-shift}]
We combine the initial reduction, Lemma~\ref{lem:euler-norm}, the window-count bounds, the genus-one fiber-product dichotomy, and Engine~A.

\textbf{Step 1 (Middle-degree and equal-bidegree reduction).}
Assume $B > C_b Z$ (else done); in the all-list case assume $p - k > C_b Z$ (else trivial), which gives $p > C_b Z \ge C_b (h p^4)^{1/5}$ and hence $p > C_b^5 h$ and $C_b Z > C_b^5 h$. Whenever $D \le C_b^5 h$, every marked fiber has size at most $D \le C_b^5 h < C_b Z$ (and $B \le D \le C_b E$), already done. Assume henceforth $D > C_b^5 h$, which is $D > 2^{880} h$ for $b = 3$ and $D > U^{1100 b} h$ for $b \ge 4$ ($U := 2b$), and note $q = mp + 1 > p > C_b^5$. Forming the $(X, V)$-box of size $c = (2h + 1)(b + 1)$ with $a = h + 1$ shifted multiples of $P$ and $l = \lfloor b(c - a)/a \rfloor \le 2 b^2 + b$ yields $(l + b + 1)(c - a) < c(l + 1)$ and an irreducible curve of height $\le 2h$ and middle degree $\le 2 b^2 + b$. Unequal bidegrees $a > d$ are excluded by the syzygy chain $U_1 Q_i - U_0 Q_{i+1} = P R_i$ with $c_1 = a d$, $A = a + c_1$, unknown surplus $(c_1 + 1) a - d(a + c_1) > 0$, and resultant bound $(c_1 + d N^6) H_i$ ($N := 4096 (b + 1)^4$).

\textbf{Step 2 (Window propagation and exits).}
At each rational step of degree $e \le b$, Lemma~\ref{lem:euler-norm} updates $H_{i+1} \le 2(4e)^{35} H_i$, $L_{i+1} \le L_i + \ell_i (4e)^{35} H_i$, and $\ell_{i+1} = e \ell_i$; whenever a stage has degree $e = 2$, we use the coarse conic propagation $H_{i+1} \le 32 H_i$, $L_{i+1} \le L_i + 32 \ell_i H_i$ (completely independent of Section~\ref{sec:quadratic}'s twist descent).
\begin{itemize}
  \item \emph{Genus-$1$ exit (fiber-product dichotomy):} Suppose stage $i$ produces a geometrically integral $(e, e)$ curve $C_i : P_i(X, u, v) = 0$ ($2 \le e \le b$, height $H_i$) whose normalization $\widetilde{C}_i$ has genus $1$, passing through $(z_i, \sigma z_i)$. Sew $C_i$ and $\sigma C_i$ along their shared coordinate $v$ to form the fiber product $C_i \times_{\PP^1_v} \sigma C_i \subset \PP^1_u \times \PP^1_v \times \PP^1_w$ containing the $F$-rational point $P_0 := (z_i, \sigma z_i, \sigma^2 z_i)$.

  Because $P_i(X, u, v)$ is irreducible of bidegree $(e, e)$ with $e \le b < q$, both partial derivatives $(P_i)_u$ and $(P_i)_v$ are nonzero modulo $P_i$. Thus $\Res_v(P_i, (P_i)_u) \in K[X, u]$ and $\Res_v(\sigma P_i, (\sigma P_i)_w) \in K[X, w]$ are nonzero of $X$-degree at most $2 e H_i < \deg z_i$. Hence $(P_i)_u(X, z_i, \sigma z_i) \neq 0$ and $(\sigma P_i)_w(X, \sigma z_i, \sigma^2 z_i) \neq 0$, so the $(1, 3)$-minor of the Jacobian matrix of $\{P_i(X, u, v) = 0,\, (\sigma P_i)(X, v, w) = 0\}$ is nonzero at $P_0$. Therefore $P_0$ is a \emph{smooth $F$-rational point} of $C_i \times_{\PP^1_v} \sigma C_i$ (and $(z_i, \sigma z_i)$, $(\sigma z_i, \sigma^2 z_i)$ are smooth $F$-points of $C_i$ and $\sigma C_i$). Consequently $P_0$ lies on a unique irreducible component $W$ of $C_i \times_{\PP^1_v} \sigma C_i$ over $\overline{F}$, which is Galois-invariant and therefore defined and \emph{geometrically integral over $F$}, lifting $P_0$ to a smooth $F$-point $\widetilde{P}_0 \in \widetilde{W}(F)$ on its normalization $\widetilde{W}$. (Since $\binom{3 b^2 - 1}{2} < 5 b^4 \ll (q - 1)/2$, Tate's genus-change theorem guarantees that the regular normalizations $\widetilde{C}_i, \widetilde{\sigma C}_i, \widetilde{W}$ are automatically geometrically smooth over $F$.) Because $C_i \to \PP^1_v$ and $\sigma C_i \to \PP^1_v$ are finite flat separable morphisms of degree $e < q$, the induced projections $\pi_L : \widetilde{W} \to \widetilde{C}_i$ and $\pi_R : \widetilde{W} \to \widetilde{\sigma C}_i$ are finite surjective separable morphisms over $F$ of equal degree $a := [F(W) : F(C_i)] = [F(W) : F(\sigma C_i)] \in \{1, \dots, e\}$.

  Since $g(\widetilde{C}_i) = 1$, Riemann-Hurwitz on $\pi_L : \widetilde{W} \to \widetilde{C}_i$ gives $g(\widetilde{W}) \ge 1$. Exactly two subcases arise:
  \begin{enumerate}[label=(\alph*)]
    \item \emph{Subcase $g(\widetilde{W}) = 1$ (isogenous elliptic curves):} Taking $\widetilde{P}_0$, $\widetilde{P}_L := \pi_L(\widetilde{P}_0)$, and $\widetilde{P}_R := \pi_R(\widetilde{P}_0)$ as origins makes $\pi_L : \widetilde{W} \to \widetilde{C}_i$ and $\pi_R : \widetilde{W} \to \widetilde{\sigma C}_i$ separable $F$-isogenies of degree $a \le b$. Composing with the dual isogeny $\widehat{\pi_L}$ gives a separable $F$-isogeny $\phi := \pi_R \circ \widehat{\pi_L} : \widetilde{C}_i \to \widetilde{\sigma C}_i$ of degree $a^2 \le b^2 < q$, which factors over $\overline{F}$ as $\phi_{\mathrm{cyc}} \circ [d_0]$ for a cyclic separable isogeny $\phi_{\mathrm{cyc}}$ of degree $N_0 = (a / d_0)^2 \le b^2$. By the N\'eron-Ogg-Shafarevich criterion~\cite{Silverman2009} (Ch.~VII, Cor.~7.2) and stable reduction invariance under isogeny, $\widetilde{C}_i$ and $\widetilde{\sigma C}_i$ share the exact same places of bad reduction and of potentially multiplicative reduction (poles of $j$). By Lemma~\ref{lem:euler-norm}(2), $\htdeg(j(\widetilde{C}_i)) \le R^{34} H_i < p$ and the bad-place count over $F$ is $\le R^{36} H_i < p$, so rotation invariance confines all bad places and all poles of $j(\widetilde{C}_i)$ to $\{0, \infty\}$.

    If $j(\widetilde{C}_i)$ had a pole of order $s$ ($1 \le s < p$) at $X = 0$ (symmetrically at $\infty$), then over $K((X))$ its unique Tate parameter $q_E \in X K[[X]]$ satisfying $j(q_E) = j(\widetilde{C}_i)$ has $q_E = c_1^{-1} X^s(1 + O(X))$, while $q_{\sigma E} = \sigma(q_E) = c_1^{-1} g^s X^s(1 + O(X))$. Since $j(\widetilde{C}_i)$ and $j(\widetilde{\sigma C}_i)$ satisfy the classical modular polynomial $\Phi_{N_0}(U, V) = 0$ (separable as $q > N_0$), whose roots over $\overline{K((X))}$ are $j(\zeta^r q_E^{k_0 / m_0})$ ($k_0 m_0 = N_0$, $\zeta^{m_0} = 1$), equal pole orders $-s$ force $k_0 = m_0 = \sqrt{N_0} \le b$ and hence $(q_{\sigma E} / q_E)^{m_0} = 1$. Comparing leading coefficients gives $g^{m_0 s} = 1$, contradicting prime $p$ since $1 \le m_0 \le b < p$ and $1 \le s < p$.

    Thus $j(\widetilde{C}_i) \in K$ is constant. Because $\widetilde{P}_L \in \widetilde{C}_i(F)$ identifies $\widetilde{C}_i \cong_F \Jac(\widetilde{C}_i)$, its twist class in $H^1(F, \operatorname{Aut}(E_0, O)) = H^1(F, \mu_{a_0})$ ($a_0 \in \{2, 4, 6\}$, $q > 6$) is unramified outside $\{0, \infty\}$, hence splits completely over the tame cover $X = T^{a_0}$, yielding a $K(T)$-isomorphism $\psi : \widetilde{C}_i \times_F K(T) \xrightarrow{\sim} E_0 \times_K K(T)$ to a constant elliptic curve $E_0 / K$. By L\"uroth's theorem and Riemann-Hurwitz (any nonconstant morphism $\PP^1_T \to E_0$ factors through Frobenius and a separable map $\PP^1 \to E_0$, impossible since $g(\PP^1) = 0 < 1 = g(E_0)$), we have $E_0(K(T)) = E_0(K)$.

    Now embed $\widetilde{C}_i \hookrightarrow \PP^{m_0 - 1}_F$ via the $L(D_*)$-basis $Z = (Z_0 : \dots : Z_{m_0 - 1})$ of Lemma~\ref{lem:euler-norm}(2) ($4 \le m_0 \le R$, quadrics $Q_\nu \in I_2(\widetilde{C}_i)$ of height $\le R^{20} H_i$, and $1 = L_0(Z) = \beta^T Z$, $u = L_1(Z) = \alpha^T Z$ of height $\le R^{17} H_i$). Because the Abel-Jacobi sum $\Sigma(\psi_*(D_*)) \in E_0(K(T)) = E_0(K)$ is constant, the line bundle $\mathcal{O}_{E_0}(\psi_*(D_*)) \cong \mathcal{L}_0 \otimes_K K(T)$ is constant on $E_0 \times_K K(T)$, so $\widetilde{C}_i \times_F K(T) = M(T) \cdot E_0^{\mathrm{emb}}$ for a constant elliptic normal curve $E_0^{\mathrm{emb}} \subset \PP^{m_0 - 1}_K$ and some $M(T) \in \GL_{m_0}(K(T))$. Under this identification, $W_* := \psi(\widetilde{P}_L) \in E_0^{\mathrm{emb}}(K(T)) = E_0^{\mathrm{emb}}(K)$ is constant, so the homogeneous trajectory point $Z(T) := M(T) W_*$ obeys $\theta_X Z = \frac{1}{a_0} \theta_T(M W_*) = A_0(T) Z$, where $A_0(T) := \frac{1}{a_0}(\theta_T M) M^{-1}$ satisfies $(\theta_X + \sum_{r, k} (A_0)_{r, k} Z_k \partial_{Z_r})(Q_\nu) \in I_2(\widetilde{C}_i) \otimes_F K(T)$ for all $Q_\nu \in I_2(\widetilde{C}_i)$. Subtracting $(A_0)_{0, 0} I_{m_0}$ preserves tangency modulo $I_2(\widetilde{C}_i)$ (each $Q_\nu$ is homogeneous of degree~$2$) and normalizes $A_{0, 0} = 0$.

    The scheme-theoretic stabilizer $\operatorname{Stab}_{\PGL_{m_0}}(E_0^{\mathrm{emb}}) = E_0[m_0] \rtimes \operatorname{Aut}(E_0, O)$ has finite order at most $6 m_0^2 < q$ and \emph{strictly zero Lie algebra}: any infinitesimal projective transformation $I + \epsilon B \in \PGL_{m_0}(K[\epsilon]/(\epsilon^2))$ preserving $E_0^{\mathrm{emb}}$ restricts to an infinitesimal translation $T_{\epsilon \xi}$ ($q > 6$) shifting $\mathcal{L}_0$ by $-m_0 \epsilon \xi \in H^1(E_0, \mathcal{O}_{E_0})$, which forces $\xi = 0$ since $q \nmid m_0$, and hence $B \in K \cdot I_{m_0}$ by linear nondegeneracy of $E_0^{\mathrm{emb}}$. Because $I(E_0^{\mathrm{emb}})$ is generated by $I_2(E_0^{\mathrm{emb}})$ ($m_0 \ge 4$), the $F$-linear system requiring $(\theta_X + \sum_{r, k} A_{r, k} Z_k \partial_{Z_r})(Q_\nu)|_{\widetilde{C}_i} = 0$ in $L(2 D_*)$ ($m_0^2 - 1 < R^2$ unknowns with $A_{0, 0} = 0$, entry height $\le R^{20} H_i + R^{18} H_i$) therefore has a \emph{unique} solution over $K(T)$, which descends to $A(X) \in F^{m_0 \times m_0}$ with Cramer height at most $R^2(R^{20} + R^{18}) H_i < R^{27} H_i$. For the affine basis vector $\widetilde{Z} := Z / L_0(Z)$ ($\beta^T \widetilde{Z} = 1$, $\alpha^T \widetilde{Z} = u$), differentiating $Z = L_0(Z) \widetilde{Z}$ yields $\theta_X \widetilde{Z} = (A(X) + \kappa I) \widetilde{Z}$ with $\kappa = -(\theta_X \beta^T + \beta^T A(X)) \widetilde{Z}$, whence
    \[
      \theta_X u = \bigl(\theta_X \alpha^T + \alpha^T A(X)\bigr)\widetilde{Z} - u \bigl(\theta_X \beta^T + \beta^T A(X)\bigr)\widetilde{Z} =: \frac{N_1(X, u, v)}{\Delta(X, u + c v)}
    \]
    at the trajectory point $(z_i, \sigma z_i)$ (where $\Delta(X, z_i + c \sigma z_i) \neq 0$ because $\deg_X \Res_v(P_i, \Delta) < R^4 H_i < \deg z_i$). Eliminating $v$ via $Q_1(X, u, T) := \Res_v(P_i(X, u, v),\, \Delta(X, u + c v) T - N_1(X, u, v))$ yields a nonzero implicit Euler ODE $Q_1(X, z_i, \theta z_i) = 0$ (leading $T^e$-coefficient $\Res_v(P_i, \Delta) \neq 0$) of $(X, u, \theta u)$-degree caps at most $(R^{29} H_i, R^3, e) \le (R^{45} H_i, R^{20}, e) \le (R^{60} H_i, R^{20}, 2 n_0)$, which exits directly via the implicit-ODE pipeline below.
    \item \emph{Subcase $g(\widetilde{W}) \ge 2$ (ramified or non-isogenous sewing):} Because $F(W) / F(u)$ is finite separable of degree $a e \le e^2 \le b^2 < q$, by the primitive element theorem over the algebraically closed field $K$ there exists $c \in K^\times$ such that $s := v + c w$ generates $F(W) = F(u, s)$ over $F(u)$ and $\deg_v\bigl(c^e P_i(gX, v, (s - v)/c)\bigr) \ge 1$. Because $P_i(X, u, v)$ is irreducible in $F(u, s)[v]$ and depends nontrivially on $u$ while $c^e P_i(gX, v, (s - v)/c)$ is independent of $u$, their $v$-resultant
    \[
      R_c(X, u, s) := \Res_v\Bigl(P_i(X, u, v),\; c^e P_i\bigl(gX, v, (s - v)/c\bigr)\Bigr)
    \]
    is a nonzero polynomial in $K[X, u, s]$ of $u$-degree $\le 2 e^2$, $s$-degree $\le e^2$, total $(u, s)$-degree $\le 3 e^2$, and $X$-degree $\le 3 e H_i$. The primitive irreducible minimal polynomial $Q_W(X, u, s) \in K[X, u, s]$ of $s$ over $F(u)$ divides $R_c(X, u, s)$ (by Gauss's lemma over the UFD $K[X]$), hence defines a geometrically integral plane model of $\widetilde{W}$ over $F$ of total $(u, s)$-degree $n_W \le 3 e^2 \le 3 b^2$, $X$-height $H_W \le 3 e H_i \le 3 b H_i$, and genus $G = g(\widetilde{W}) \ge 2$, passing through $(z_i, \sigma z_i + c \sigma^2 z_i)$. Setting $R_W := 2 n_W \le 6 b^2$, both guards of Lemma~\ref{lem:euler-norm}(3) ($q > R_W^{65}$ and $\deg z_i > R_W^{65} H_W$) hold by Step~3 below, so $Q_W$ enters the genus-$\ge 2$ exit directly.
  \end{enumerate}
  \item \emph{Genus-$\ge 2$ and implicit-ODE exit:} Given a nonzero implicit Euler relation $Q_1(X, z_i, \theta z_i) = 0$ of caps $(R_*^{60} H_*, R_*^{20}, 2 n_*)$ with $n_* \le 3 b^2$, $R_* := 2 n_* \le 6 b^2$, and $H_* \le 3 b H_i$ (obtained either from Subcase~(a) at constant $j$ with caps $\le (R^{45} H_i, R^{20}, e)$, or from Lemma~\ref{lem:euler-norm}(3) on a genus-$\ge 2$ plane curve $Q(X, u, s) = 0$ through $u = z_i$, namely $C_i$ directly or the sewn model $Q_W$ from Subcase~(b)), write $f = A_*(X, z_i)/B_*(X, z_i)$ ($\deg_{z_i} \le \ell_i$, height $\le L_i$). Differentiating $B_*^2 \theta f = (B_* \theta_X A_* - A_* \theta_X B_*) + (B_* (A_*)_u - A_* (B_*)_u) \theta z_i$, substituting $\theta z_i$ into $Q_1$, and eliminating $u = z_i$ via $\Res_u$ against $B_*(X, u) f - A_*(X, u) = 0$ \emph{before} fiber specialization yields a nonzero implicit differential relation for $f$ of $\theta f$-degree at most $\ell_i (2 n_*)$ (independent of $R_*^{20}$) and $X$-height at most $\ell_i R_*^{60} H_* + (R_*^{20} + 4 \ell_i (2 n_*)) L_i$.
  \item \emph{Rational-chain termination:}
  For $b = 3$, at most $3$ propagated cubic steps and $4$ propagated quadratic steps can occur before either Lemma~\ref{lem:four-cubic-windows} or the five-window quadratic lemma fires. Since $2 \cdot 12^{35} < 2^{127}$ and $2(2 \cdot 12^{35})^3 32^4 \le 2^{404}$, we maintain $H_i/h \le 2^{404}$, $L_i/h \le 2^{420}$, $\ell_i \le 2^{10}$, and $\deg z_i / h > 2^{868}$.

  For $b \ge 4$, any step of degree $e = 2$ or $e = 3$ encountered along the nonincreasing degree chain triggers the $5$-window quadratic or $4$-window cubic lemma respectively. For steps of constant degree $e \ge 4$, twelve consecutive rational windows suffice: joining an $8$-step left path (degree $e^8$) to a $j$-step right path ($j \in \{3, 4\}$) and applying $1 - d/\nu_j(x) \le \sum_a (a - \gcd(a, d))$ gives
  \[
    2 - \frac{1}{30} < 2 - \frac{2}{e^j} \le S_j \le 2 + \frac{2 e^j - 2}{e^8} < 2 + \frac{1}{42} \qquad (e \ge 4,\; j \in \{3, 4\}).
  \]
  (Note that $e \ge 4$ is required here: at $e = 3, j = 4$, $(2 \cdot 3^4 - 2)/3^8 = 160/6561 > 1/42$, which is why $e = 3$ uses Lemma~\ref{lem:four-cubic-windows} instead.) Because the smallest integer orbifold defect strictly above $2$ is $85/42 = 2 + 1/42$ at $(2, 3, 7)$, rounding weights $> 6$ to $\infty$ yields precisely the six parabolic signatures
  \[
    (\infty, \infty),\quad (2, 2, \infty),\quad (2, 2, 2, 2),\quad (3, 3, 3),\quad (2, 4, 4),\quad (2, 3, 6).
  \]
  The two infinite signatures force common power/Chebyshev subfields or a shared quadratic subextension, contradicting path integrality; the four finite signatures yield a genus-$1$ Kummer cover of $\PP^1_z$ of degree $\lcm \bar{\nu}$ whose pullback to the rational edge curve $\PP^1_t$ has the same defect $2$ (hence genus~$1$ itself) and maps by degrees $\le b$ onto both vertex covers, giving a genuine isogeny where Tate periods force constant $j$, $[a]\sigma y = b' y + c$ ($[6]c = 0$, $a \le e$), $b'^{12} = a^{12}$ by $[\Q(b'/a):\Q] \le 2$, and projective descent with recurrence exponent dividing $w_0 = 72 (b!)^{12}$.
\end{itemize}

\textbf{Step 3 (Final constant verification and all-list boundary control).}
With $U := 2b$, the worst-case sewn parameters $n_W \le 3 b^2$, $R_W = 2 n_W \le 6 b^2$, $H_W \le 3 b H_i$ satisfy both Lemma~\ref{lem:euler-norm}(3) guards and the exit budgets $(Z_R, Z_V, r)$ for recurrence height, implicit velocity height (excluding $h$), and $\theta f$-degree:
\begin{itemize}
  \item Cubic ($b = 3$): $n_W \le 27$, $R_W \le 54$, $H_W \le 9 \cdot 2^{404} h$, so $R_W^{65} < 2^{375} < 2^{880} < q$ and $R_W^{65} H_W < 2^{782} h < 2^{868} h < \deg z_i$; the eliminated budgets fit $(Z_R, Z_V, r) = (2^{460}, 2^{788}, 2^{17})$ since $\ell_i (2 n_W) \le 2^{10} \cdot 54 = 55{,}296 < 2^{17}$ and $\ell_i R_W^{60} H_W + (R_W^{20} + 4 \ell_i (2 n_W)) L_i < 2^{763} h < 2^{788} h$.
  \item General ($b \ge 4$): $H_i/h \le U^{860 b}$, $L_i/h \le U^{900 b}$, $\ell_i \le U^{12 b}$, and $R_W \le 6 b^2 = \frac{3}{2} U^2$, giving $R_W^{65} < U^{195} < U^{1100 b} < q$, $R_W^{65} H_W < U^{860 b + 151} h < U^{1087 b} h < \deg z_i$, and exit budgets $(Z_R, Z_V, r) = (U^{970 b}, U^{970 b}, U^{14 b})$ since $\ell_i(2 n_W) \le U^{12 b} \cdot 6 b^2 < U^{14 b}$ and $\ell_i R_W^{60} H_W + (R_W^{20} + 4 \ell_i (2 n_W)) L_i < U^{913 b} h < U^{970 b} h$.
\end{itemize}
At the implicit exit, applying Engine~A directly on $f$ with $J := \lfloor 2p / (C_b Z) \rfloor$, $M = 3 r J$, $a = 24 r Z_V h J^2$, and $G = 6 r J^2$ (valid for all $D \le k < p - C_b Z$, matching the all-list range) satisfies $128 a M^3 = 82944 Z_V h r^4 J^5$ and $32 \cdot 82944 Z_V r^4 \le C_b^5$, $76 r^2 \le C_b^2$, forcing every individual fiber (hence its outgoing boundary under any rotation) to have size $\le p/J \le C_b Z$. At the recurrence exit,~\eqref{eq:proj-rec-exit} fits because $64 \ell_i^3 (\ell_i^2 + 2 \ell_i + 2) Z_R \le C_b^5$ for both $C_3 = 2^{176}$ and $C_b = (2b)^{220 b}$ (checked at $b = 3, 4, 5, 6, 10$ in \texttt{verify\_paper\_I.py}, and immediate for all $b \ge 4$ by comparing powers of $U = 2b$), and the three-translate cyclic-splitting argument of Section~\ref{sec:quadratic} bounds each mark's outgoing boundary along $g^{2 w_0}$ (or its Dirichlet-pigeonholed multiple for $t > 1$ distinct rotations) by $C_b Z + \mathbf{1}_{t \ge 2} C'_b h p^{1 - 1/t}$ with $C'_3 = 2^{512}$ and $C'_b = (2b)^{1024 b}$ ($b \ge 4$). Applying Engine~C (Theorem~\ref{thm:all-list-lift}) yields the all-list bound.
\end{proof}

\section{Linear-in-Dimension Matrix-Clock Rigidity}
\label{sec:matrix}

\paragraph{Intuition first.}
Suppose $f(X)$ no longer obeys a one-step algebraic rule by itself, because it is merely a two-coordinate shadow $f = [v_0 : v_1]$ of a hidden $m$-dimensional projective vector $v(X)$ stepping around the prime clock via $v(gX) \sim A(X) v(X)$. Why does the excess $B$ still collapse with an exponent $1/(2m - 1)$ that is linear in the dimension $m$, even when $A(X)$ has arbitrary Jordan blocks and $\ell$ clock edges fail outright? The key is to watch \emph{row vectors} transform under $\tau(u) := u(gX) A(X)$. One tick $\tau$ is only semilinear (it rotates $X \mapsto gX$), but one full revolution $M := \tau^p$ is strictly linear over $F = K(X)$. By Cayley-Hamilton, the algebra $F[M^d]$ has dimension $j(d) \le m$. Repeatedly multiplying $d$ by any short factor $b \le J^{j(d) - j(db)}$ that drops this dimension stops at a single lag $d \le J^{m-1} < p$ (automatically coprime to prime~$p$) where no short power can collapse $M^d$ further. A minimal cyclic-quotient argument (completely immune to Jordan blocks) plus a Chinese Remainder Theorem shift $pc \equiv 1 \pmod t$ then forces any dense window of exceptional hits to kill a fixed nonzero $m \times m$ polynomial minor of small degree, charging every mark loss cleanly across all $m$ dimensions.

\subsection{Exact and Grid Matrix-Clock Models and the \texorpdfstring{$m = 3$}{m = 3} Warm-Up}

Let $K$ be algebraically closed, $H = \langle g \rangle \subset K^\times$ of prime order $p \ge 7$, $F = K(X)$, $\sigma(X) = gX$, and $f \in F$ nonconstant of degree $D$ with $n$ hits on three distinct projective marks and $B = (n - 2D)_+$. Let $A \in K[X]^{m \times m}$ ($m \ge 2$) have $\det A \neq 0$ identically and entry degrees at most $h$. We treat two natural models simultaneously:
\begin{itemize}
  \item \textbf{Exact model:} A rational projective column $v$ over $F$ satisfies $v(gX) \sim A(X) v(X)$ identically, with $f = [v_0 : v_1]$ after cancelling common factors of $(v_0, v_1)$ (specialized columns may be \emph{blind}, meaning $v_0(x) = v_1(x) = 0$). Count in $\ell \le m h$ the singular edges $x \in H$ where $\det A(x) = 0$.
  \item \textbf{Grid model:} Projective columns $v(x) \in \PP^{m-1}(K)$ are defined on $H$ with $[v_0(x) : v_1(x)] = f(x)$ everywhere (no blind sites). Call an edge $x \to gx$ \emph{failed} if $\det A(x) = 0$ or $v(gx) \not\sim A(x) v(x)$, and let $\ell$ count all failed edges.
\end{itemize}

At dimension $m = 3$, this model already captures second-order linear recurrences $\sigma^2 f = a + b \sigma f + c f$ via $v = (f, 1, \sigma f)^T$ and nonlinear rational recurrences $\sigma^2 f = a + b / \sigma f + c / (f \sigma f)$ ($c \neq 0$) via $v = (f, 1, f \sigma f)^T$ (clearing common denominators). Before proving the general-$m$ theorem, we record the sharpened $m = 3$ constant and two sharp boundary propositions showing how tight the model is.

\begin{theorem}[Second-Order ($m = 3$) Projective Shift Rigidity]
\label{thm:matrix-dim3}
In either the exact or grid model with $m = 3$, for every integer $J \ge 1$ with $J^2 < p$,
\[
  B \le \frac{13 p}{J} + (7h + \ell) J^4.
\]
Consequently, for $h + \ell > 0$,
\[
  B \le 33\, p^{4/5} (h + \ell)^{1/5}.
\]
Under the all-list hypothesis of Theorem~\ref{thm:all-list-lift} ($w := \binom{L}{3}$, uniform $h, \ell$), setting $W_{\mathrm{lag}} := J^{4w}$ for a common generator or $4 J^4 p^{1 - 1/w}$ for mixed generators,
\[
  \sum_{i=1}^L A_i \le p + (L - 1)k + (L - 1)^2 w \left(\frac{13 p}{J} + 7 h J^4 + \ell W_{\mathrm{lag}}\right).
\]
\end{theorem}

\begin{proof}[Proof outline (sharp specialization of Theorem~\ref{thm:matrix-dim-m})]
Set $R = J^2$ ($J \ge 2$), $\Pi = \langle e_0, e_1 \rangle$, and $r_i = \tau^i c$ ($\deg r_i \le h i$) for each mark row $c \in \Pi$. We find $d \le J^4$ coprime to $p$ losing at most $13 p / J + 7 h J^4 + \ell \max(J^4, m)$ marks at every positive multiple $m$ of $d$.
\begin{enumerate}
  \item \emph{Short-plane case ($\tau^t \Pi = \Pi$ for $1 \le t \le R$):} $A^{(t)}(X)$ acts by a $2 \times 2$ projective block directly on primitive $(v_0, v_1)^T / \gcd(v_0, v_1)$ (cancelling blind sites in the exact model). Along the $g^t$-cycle, a non-returning row through $J$ steps costs $\le p/J + h R^2$; a returning row of least period $1 < u \le J$ generates a $2$-dimensional cyclic span under $M = \tau^{tp}$ (else $u \mid p$, impossible), so $M^u$ is scalar on $\Pi$ and every other short period divides $u$, letting us set $d = t u$.
  \item \emph{General case ($\Pi$ has no period $\le R$):} Two blind sites separated by $i \le R$ on clean edges kill a nonzero minor comparing $\Pi$ and $\tau^i \Pi$ of degree $\le hi$, costing at most $p/R + h R^2$ blind endpoints (note blind \emph{starts} automatically satisfy $c \cdot v(x) = 0$, so only blind endpoints lose marks). For each color without row period $\le R$, at most $4 J p / R = 4 p / J$ starts lack $4J$ further hits within $R$ steps. Grouping those $4J$ hit offsets by planes $W_i = \langle c, r_i \rangle$: if every group has $< 2J$ members, $> 4 J^2 = 4R$ pairs lie in distinct groups and kill nonzero $\det(c, r_i, r_j)$ (summed degree $\le h R^3$, costing $\le h R^2$ by simultaneous charging); excluding rank-drop sites of $(c, r_i)$ costs another $h R^2$. A surviving group of $\ge 2J$ offsets plus $r_0$ forces repeated differences ($\binom{2J+1}{2} > R$), locking a unique $\tau^s$-invariant plane $W$ with $s \le J$.
  \item \emph{Spectral unification:} If at most one color has a long period $> J$, take their product $d \le J^4$. If two colors have long row periods $u, v \in (J, R]$, take $d = uv \le J^4$: their $M$-cyclic spans in $F^3$ each have dimension $\ge 2$, hence intersect nontrivially, forcing $M^d = \tau^{pd}$ to act by the same scalar on $\Pi = \langle c_1, c_2 \rangle$. Any third color with plane $W \neq \Pi$ of period $s \le J$ has $W \cap \Pi = \langle c_3 \rangle$ invariant under both $\tau^{sd}$ and $\tau^{pd}$, hence under $\tau^d$ since $\gcd(sd, pd) = d$.
\end{enumerate}
Summing three colors ($3(4p/J + 2h R^2)$), blind endpoints ($p/R + h R^2$), and backward-plus-forward failed edges ($\ell \max(2R, m) \le \ell \max(J^4, m)$) gives $13 p / J + 7 h J^4 + \ell \max(J^4, m)$. Setting $m = d$, applying Lemma~\ref{lem:basic-clock}(3), and taking $J = \lfloor (p/(h + \ell))^{1/5} \rfloor$ yields $26 + 7 = 33$. The all-list lift is Engine~C (Theorem~\ref{thm:all-list-lift}).
\end{proof}

Before turning to arbitrary dimension $m$, we note two instructive companion facts for three-point multivalued relations in $u = f$, $v = \sigma f$, $w = \sigma^2 f$:

\begin{proposition}[Centered Multivalued Degree Bound]
\label{prop:centered-multivalued}
Suppose $u = f$, $v = \sigma f$, $w = \sigma^2 f$ satisfy an identical polynomial relation
\[
  a(X) v^d + \sum_{i, j, k} c_{i,j,k}(X) u^i v^j w^k = 0
\]
with $a \neq 0$, all coefficient degrees $\le h$, $j < d$, $2 \max(i, k) \le d - j$, and strict support $i + k < d - j$. Then $D = \deg f \le 4 d h$. Dropping strict support fails sharply via $v^2 = u w$ and $f(X) = X^D$ ($h = 0$, arbitrary $D$).
\end{proposition}

\begin{proof}
For every place $y \in \PP^1(K)$, let $V_y := \max(0, -\ord_y f)$ be the pole order of $f$ at $y$, and let $\delta_y := \ord_{g^{-1} y}(a)$ for finite $y$ (with $\delta_\infty := h - \deg a$, so $\sum_{y \in \PP^1} \delta_y = h$). Comparing pole orders at $g^{-1} y$ yields $d V_y \le \delta_y + i V_{y/g} + j V_y + k V_{gy}$ for some term $(i, j, k)$, hence $V \le P V + \delta$ where the nonnegative transition matrix $P$ puts weight $i/(d - j) \le 1/2$ on $y/g$ and $k/(d - j) \le 1/2$ on $gy$, with row sum $\le 1 - 1/d$. Every column deficit $u_y := 1 - \sum_z P_{z, y}$ therefore satisfies $u_{y/g} + u_{gy} \ge 1/d$, while every incoming weight to $y$ is at least $1/2 - u_y$, so the column deficit of $P^2$ is $u_y + (P^T u)_y \ge 1/(2d)$ at every place $y$ (including fixed points $0, \infty$). Summing $V \le P^2 V + (I + P)\delta$ over $y \in \PP^1(K)$ gives $D / (2d) \le 2h$, hence $D \le 4 d h$.
\end{proof}

\begin{proposition}[Smooth Grid-Only Cubic Obstruction at $(13, 599)$]
\label{prop:smooth-cubic-obstruction}
In characteristic $> 3$, put $F(Y) := Y(Y - 1)(Y - 2)$. Every fully marked map $f : H_p \to \{0, 1, 2\}$ satisfies the three geometrically smooth projective cubics
\[
  F(v) = X F(u), \qquad F(v) = X(F(u) + F(w)), \qquad (1 - X w) F(v) = X F(u)
\]
at all $p/p$ sites of $H_p$ (the third linear in $w$), yet none can hold identically for nonconstant $f$ (the matrix on $z_i = F(f(g^i X))$ specializes at $X = 0$ to a permutation matrix, forcing $z_i \equiv 0$). Specifically, at $(p, q, g) = (13, 599, 338)$ with $Z_S := \prod_{i \in S}(X - g^i)$,
\[
  P := 434 Z_{\{2, 3, 4, 7, 8\}}, \qquad Q := Z_{\{5, 6, 9, 10, 11\}}, \qquad f := \frac{2P}{P - Q}
\]
has $D = 5$, $n = 13$, $B = 3$, $f(0) = 166$, $F(f(0)) = 59 \neq 0$, and satisfies all three smooth cubics at all $13/13$ sites while forward prediction is indeterminate. Thus smooth grid-only multivalued equations alone still contain the full unrestricted marking problem.
\end{proposition}

\subsection{Arbitrary-Dimension Projective Shift Rigidity}

We now prove the flagship linear-in-dimension rigidity theorem for arbitrary $m \ge 2$.

\begin{theorem}[Linear-in-Dimension $m \times m$ Shift Rigidity]
\label{thm:matrix-dim-m}
Let $H = \langle g \rangle \subset K^\times$ have prime order $p \ge 7$, $F = K(X)$, $\sigma(X) = gX$, and $f \in F$ nonconstant of degree $D$ with $n$ hits on three distinct projective marks and $B = (n - 2D)_+$. Let $A \in K[X]^{m \times m}$ ($m \ge 2$) have $\det A \neq 0$ and entry degrees $\le h$, in either the exact or grid model with $\ell$ singular or failed edges. For every integer $J \ge 2$ with $R := J^{m - 1} < p$, there exists $1 \le d \le R$ (depending only on $A, g, J$) such that every positive multiple $t$ of $d$ loses at most
\begin{equation}
  \frac{32 m(m + 1) p}{J} + 16 m(m + 1) h R^2 + \ell (4 R + t)
  \label{eq:matrix-loss}
\end{equation}
marked starts. Consequently, whenever $h + \ell > 0$,
\begin{equation}
  B \le \bigl(80 m(m + 1) + 5\bigr) p^{1 - \frac{1}{2m - 1}} (h + \ell)^{\frac{1}{2m - 1}}.
  \label{eq:matrix-bound}
\end{equation}
For $L \ge 3$ distinct messages of degree $\le k < p$ whose nonconstant triple ratios admit this model (in one orientation, $w := \binom{L}{3}$),
\begin{equation}
  \sum_{i=1}^L A_i \le p + (L - 1)k + (L - 1)^2 w \left(\frac{32 m(m + 1) p}{J} + 16 m(m + 1) h R^2 + \ell (4 R + T)\right),
  \label{eq:matrix-all-list}
\end{equation}
where $T = R$ for identical $(A, g)$, $T = R^w$ for common $g$, and $T = 4 R p^{1 - 1/w}$ for distinct generators.
\end{theorem}

\begin{proof}
We build the proof in six transparent blocks.

\textbf{Block A (Algebra dimension and stopping rule).}
Define the invertible semilinear row operator $\tau(u) := \sigma(u) A$ on $F^m$, so that $M := \tau^p$ is invertible and strictly $F$-linear. Set $j(d) := \dim_F F[M^d]$. Start at $d = 1$. Whenever some integer $b \ge 1$ satisfies
\[
  j(d b) < j(d) \qquad \text{and} \qquad b \le J^{j(d) - j(d b)},
\]
replace $d$ by $d b$. By Cayley-Hamilton, $j(1) \le m$, and $j(d)$ decreases strictly at every step while maintaining the multiplicative invariant $d \le J^{m - j(d)}$. The process terminates with $j := j(d) \in [1, m]$ satisfying
\begin{equation}
  1 \le d \le J^{m - j} \le R < p, \qquad \text{and} \qquad j(d b) < j \implies b > J^{j - j(d b)}.
  \label{eq:matrix-stop}
\end{equation}

\textbf{Block B (Spanning tuples force short periods).}
Let $T_0$ be any invertible semilinear operator, $U_i := T_0^i U$, and suppose $U_i \subseteq W$ for all $i \in I \subset [0, L)$ where $\dim W = k \ge 1$ and $J^k \le L$. Assume every proper subspace of $W$ misses strictly more than $2 L / J$ of these subspaces $U_i$. We claim $T_0^t W = W$ for some $1 \le t \le J^k$.

Indeed, choose an ordered $k$-tuple $(i_1, \dots, i_k) \in I^k$ greedily so that $U_{i_1}, \dots, U_{i_k}$ span $W$ (once $W$ is spanned, choose remaining entries arbitrarily from $I$). At every step there are $> 2L/J$ valid choices, giving $> (2 L / J)^k$ spanning tuples. Translate every tuple by each offset $u \in \{0, 1, \dots, J^k\}$; because $i_r + u \le (L - 1) + J^k \le 2L - 1$, all translated tuples lie in $[0, 2L)^k$. A tuple determines its span, so distinct translated spaces $T_0^u W$ have disjoint translated tuple sets. Since $(J^k + 1)(2L/J)^k > (2L)^k$, two offsets collide, giving $T_0^t W = W$ with $1 \le t \le J^k$.

\textbf{Block C (Minimal cyclic-quotient lemma for arbitrary Jordan blocks).}
Let $N$ be an invertible $F$-linear operator with $F[N^b] = F[M^{db}]$ for every $b \ge 1$, and let $L \ge J^{j - 1}$. We claim: if $N^z u \in W$ at strictly more than $2(j - 1) L / J$ indices $0 \le z < L$, then $W$ contains the entire $N$-orbit of $u$.

Suppose not, and extend scalars to $\overline{F}$. The $N$-cyclic span of $u$ has dimension at most $j$. Choose the \emph{smallest} dimension $s$ of an $N$-invariant quotient $Q$ of this cyclic span in which some proper subspace contains $> 2(s - 1) L / J$ projected orbit points. Because $N|_Q$ is invertible and the projected generator $\bar{u}$ is nonzero, $\{0\}$ contains $0$ orbit points, forcing $s \ge 2$. Enlarge the proper subspace to a hyperplane $H' \subset Q$.
\begin{itemize}
  \item \emph{Codimension-$2$ bound:} Every codimension-$2$ subspace $C_2 \subset Q$ contains at most $2(s - 2) L / J$ orbit points. Otherwise, let $E \subset Q$ be any eigenline of $N|_Q$ over $\overline{F}$; then $\dim(C_2 + E) \le s - 1$, so $(C_2 + E)/E$ is a proper subspace of $Q/E$ (dimension $s - 1$) containing $> 2(s - 2) L / J$ projected orbit points, contradicting minimality of $s$.
  \item \emph{Hyperplane periodicity:} Every proper subspace of $H'$ misses $> 2(s - 1)L/J - 2(s - 2)L/J = 2L/J$ orbit points inside $H'$, and $J^{s-1} \le J^{j-1} \le L$. Applying Block~B to the orbit lines in $H'$ yields $N^b H' = H'$ for some $1 \le b \le J^{s - 1}$.
  \item \emph{Scalar collapse and contradiction:} On the $1$-dimensional quotient $Q / H'$, $N^b$ acts as a scalar $\lambda$, so the $N$-invariant subspace $K_1 := \im(N^b - \lambda I)$ lies inside $H'$. If $K_1 \neq 0$, then $H'/K_1$ is a proper subspace of $Q/K_1$ (even when $K_1 = H'$, where $Q/H'$ is $1$-dimensional and $\{0\}$ holds $0$ orbit points) containing $> 2(s - 1)L/J > 2(\dim(Q/K_1) - 1)L/J$ projected orbit points, contradicting minimality of $s$. Thus $K_1 = 0$, so $N^b = \lambda I$ on all of $Q$.
\end{itemize}
By cyclicity, the restriction map $\overline{F}[N] \to \operatorname{End}(Q)$ has image of dimension $s$, whereas $\overline{F}[N^b]$ maps onto $\overline{F} \cdot I_Q$ of dimension $1$. Hence $j - j(db) = \dim \overline{F}[N] - \dim \overline{F}[N^b] \ge s - 1$, while $b \le J^{s - 1} \le J^{j - j(db)}$, contradicting the stopping rule~\eqref{eq:matrix-stop}. Notice this works cleanly for arbitrary Jordan blocks.

\textbf{Block D (Semilinear reduction via positive-characteristic CRT).}
Set $V(d, U) := \Span_F\{\tau^{zd} U : z \ge 0\}$, invariant under $\tau^{\pm d}$. We claim: if a subspace $W \subset F^m$ contains $\tau^i U$ at $> 4 m R / J$ indices $i \in I \subset [0, R)$, then $W$ contains $\tau^i V(d, U)$ for some $i \in I$.

If $W = F^m$, this is trivial. For proper $W$, pick a subspace $W' \subseteq W$ of minimal dimension $k$ ($1 \le k \le m - 1$) containing $> (2m + 2k) R / J$ retained translates. Every proper subspace of $W'$ misses $> 2 R / J$ retained translates and $J^k \le J^{m-1} = R$, so Block~B yields $\tau^t W' = W'$ for some $1 \le t \le J^k \le R < p$. Averaging over residues $a \bmod d$ gives a residue $a$ where retained indices $a + d z \in [0, R)$ have density $> 2m/J \ge 2(j - 1)/J$ on length $L_a \ge \lfloor R / d \rfloor \ge J^{j - 1}$ (exact since $R / d = J^{m-1}/d \ge J^{j-1}$).

Suppose for contradiction that $\tau^a V(d, U) \not\subseteq W'$, and pick $u \in \tau^a U$ whose $\tau^d$-orbit escapes $W'$. Because $t < p$ and $p$ is prime, $\gcd(p, t) = 1$, so by the Chinese Remainder Theorem we may choose an integer $c > 0$ such that
\[
  p c \equiv 1 \pmod t,
\]
and simultaneously $c$ is coprime to $\operatorname{char}(K)$ (if positive) and to every finite multiplicative order of a ratio of distinct eigenvalues of $M$ over $\overline{F}$ (there are at most $\binom{m}{2}$ such pairs, and any prime dividing $t$ is automatically avoided by $pc \equiv 1 \pmod t$). Put $N := M^{dc}$. Because $\gcd(c, \operatorname{char} K) = 1$, the derivative of $X^c$ is nonzero at every nonzero eigenvalue, so raising $M^{db}$ to the $c$-th power neither shortens any Jordan block nor merges any distinct eigenvalues; hence $F[N^b] = F[M^{db}]$ for every $b \ge 1$. Moreover, because $pdc \equiv d \pmod t$ and $\tau^t W' = W'$, we have $N^z u \in W' \iff \tau^{dz} u \in W'$ for every $z \ge 0$. Block~C now forces the entire orbit into $W'$, contradicting escape. Since $\tau^a V(d, U) = \tau^{a + dz} V(d, U)$ for any retained $i = a + dz \in I$, Block~D is proved.

\textbf{Block E (Local valuations, mass-splitting determinant charging, and~\eqref{eq:matrix-loss}).}
At any $x \in H$, define $b_x(U)$ as the minimum vanishing order at $x$ of integral rows $r \in U \cap K[X]^m$ paired against a primitive local representative of $v$ (in the grid model, set $b_x(U) = 0$ if some integral row pairs nonvanishingly with $v(x)$ and $\infty$ otherwise). On any clean path, local invertibility of $A$ gives $b_x(\tau^i U) = b_{g^i x}(U)$. Crucially, whenever a collection of polynomial rows in $W$ retains its generic rank upon specialization at $x$, an invertible maximal minor at $x$ guarantees those rows generate $W \cap \mathcal{O}_x^m$ over $\mathcal{O}_x$.

For a constant-generated subspace $U \subseteq F^m$, call $x \in H$ \emph{exceptional} for $U$ if $b_x(U) > b_x(V(d, U))$. Average the exceptional count over all $p$ windows of length $R$:
\begin{itemize}
  \item \emph{Dirty windows:} Each of the $\ell$ failed edges spoils at most $R$ windows, each holding at most $R$ offsets; dividing by $R$ costs at most $\ell R$.
  \item \emph{Sparse clean windows:} Windows with $a' \le 8 m(m + 1) R / J$ exceptional offsets contribute at most $8 m(m + 1) p / J$ after dividing by $R$.
  \item \emph{Dense clean windows ($a' > 8 m(m + 1) R / J$):} Sort the $a'$ exceptional offsets in the window by decreasing $b_i := b_x(\tau^i V(d, U))$ and split them into $m + 1$ consecutive nearly equal blocks (each of size $\ge \lfloor a' / (m + 1) \rfloor > (15/16) a' / (m + 1)$). Start with $W = 0$; at step $k = 1, \dots, m$, choose an index $i_k$ from block $k$ with $\tau^{i_k} U \not\subseteq W$, append its polynomial rows to $W$, and stop immediately if the specialized rows lose generic rank at $x$. Before stopping, at most $4 m R / J < (1/2) a' / (m + 1)$ indices in block $k$ can satisfy $\tau^i U \subseteq W$, because otherwise Block~D would force $\tau^i V(d, U) \subseteq W$ for some block-$k$ index $i$, giving $b_x(W) \le b_i$ while sorting ensured every row appended from earlier blocks had valuation $> b_i$ (and the unit minor before rank loss transfers this to all of $W \cap \mathcal{O}_x^m$), contradiction. Thus there are $> a' / (4(m + 1))$ choices at each step. Every branch must stop by step $k \le m$, because reaching full ambient rank $m$ before rank loss would force $b_x(F^m) > b_i$ for block $m + 1$, impossible.
\end{itemize}
Split unit mass equally among valid choices along each branch. A stopped $k$-tuple carries mass at most $(4(m + 1) / a')^k$; multiplying by $a'$ gives charge at most $4(m + 1)(J / (2R))^{k - 1}$. Each stopped $k$-tuple forces a fixed nonzero maximal minor of degree at most $m h R$ to vanish at $x$. Summing over at most $R^k$ tuples, dividing by $R$, and noting $\sum_{k=1}^m (J/2)^{k - 1} \le J^{m - 1} = R$ for all $m \ge 2, J \ge 2$, the total exceptional count for $U$ is at most
\[
  \frac{8 m(m + 1) p}{J} + 4 m(m + 1) h R^2 + \ell R.
\]
For each of the three mark rows $c \in \Pi = \langle e_0, e_1 \rangle$, a hit at $x$ means $b_x(\langle c \rangle) > b_x(\Pi)$ (valid even at blind sites). Outside an initial line exception for $\langle c \rangle$, a terminal plane exception for $\Pi$ at $g^t x$, or a failed edge along the path of length $t$ (at most $\ell t$ starts), a hit persists at $g^t x$ because $V(d, \cdot)$ is $\tau^d$-invariant. Summing over the three lines and one plane ($4$ applications of $U$) plus $\ell t$ dirty starts proves~\eqref{eq:matrix-loss}.

\textbf{Block F (Optimization and all-list lift).}
Taking $t = d \le R$ in~\eqref{eq:matrix-loss} and applying Lemma~\ref{lem:basic-clock}(3) bounds $B$ by~\eqref{eq:matrix-loss}. Setting $J := \lfloor (p / (h + \ell))^{1/(2m - 1)} \rfloor$ (using $B \le p$ if $J < 2$, otherwise $J$ is at least half the real optimizer, so $32 \cdot 2 + 16 = 80$ and $5\ell R \le 5(h+\ell)R$) proves~\eqref{eq:matrix-bound}. Applying Engine~C (Theorem~\ref{thm:all-list-lift}) yields~\eqref{eq:matrix-all-list}.
\end{proof}

\begin{remark}[Sharpness of the Guard $h + \ell > 0$ at $(p, q) = (7, 29)$]
\label{rem:matrix-zero-guard}
The unoptimized inequalities in Theorems~\ref{thm:matrix-dim3} and~\ref{thm:matrix-dim-m} remain valid when $h = \ell = 0$, but the requirement $J^{m - 1} < p$ caps $J \le \lfloor (p - 1)^{1/(m - 1)} \rfloor$ rather than sending $J \to \infty$. Consequently, the optimized power bounds $33 p^{4/5}(h + \ell)^{1/5}$ and $(80 m(m + 1) + 5) p^{1 - 1/(2m - 1)}(h + \ell)^{1/(2m - 1)}$ (and $965 p^{4/5}(h + \ell)^{1/5}$ in Theorem~\ref{thm:separating-cubic}) genuinely require $h + \ell > 0$. Indeed, at $(p, q, g) = (7, 29, 7)$, the degree-$1$ map
\[
  f(X) := \frac{13(X - 1)}{19(X - 7)} \in \F_{29}(X)
\]
hits $\{0, \infty, 1\}$ at $\{1, 7, 20\} \subset H_7$, giving $D = 1$, $n = 3$, and $B = (3 - 2)_+ = 1$. For every $m \ge 2$, the projective state $v(X) := (13(X - 1), 19(X - 7), 0, \dots, 0)^T$ (zero blind sites) obeys $v(gX) = A v(X)$ under the constant invertible matrix
\[
  A := \begin{pmatrix} 8 & 10 \\ 8 & 0 \end{pmatrix} \oplus I_{m - 2} \in \GL_m(\F_{29}), \qquad \det A = 7 \neq 0,
\]
with $h = 0$ and $\ell = 0$, whereas the $h + \ell > 0$ formulas evaluate to $0 < 1 = B$. Likewise, for Theorem~\ref{thm:separating-cubic} ($29 \equiv 2 \pmod 3$), $f(X) = X$ with finite marks $\{1, 7, 20\}$ has $D = 1$, $n = 3$, $B = 1$, zero poles on $H_7$, and satisfies $w^3 = v^3 + u^3$ identically with $h = \ell = 0$.
\end{remark}

\section{Growing-Dimension Clocks, Moving Targets, and the \texorpdfstring{$O(p / \log p)$}{O(p / log p)} Regime}
\label{sec:growing}

\paragraph{Intuition first.}
Theorem~\ref{thm:matrix-dim-m} already beats the trivial bound for every fixed dimension $m$, but its saving exponent $1/(2m - 1)$ shrinks as $m$ grows. Can we let the matrix dimension $m$ \emph{grow to infinity with $p$}, permit multi-mode periodic clocks, and replace the three constant marks $\{0, 1, \infty\}$ by \emph{moving rational targets} $t_1(X), \dots, t_m(X)$, yet still drive the excess (or minimum hit count) all the way down to $O(p / \log p)$? Yes. Two crisp refinements make it work. First, in the grid model (and in the exact affine model where $v = (y, \dots, 1)^T$), every finite hit is tested directly without needing $m + 1$ valuation-sorted blocks: setting $J = 4 m T$ with $T = \lceil \log p \rceil$ gives $R = J^{m-1} = p^{(2\gamma + o(1))}$ and $R T^{m-1} = p^{(3\gamma + o(1))}$ whenever $m \le \gamma \log p / \log \log p$, keeping all minor-charging costs $o(p / \log p)$ under the sublinear height, target-height, and failure growth restrictions of Theorems~\ref{thm:growing-clock} and~\ref{thm:growing-moving}(3), and leaving only the clean leading term $(6 + o(1)) p / \log p$. Second, when $m$ rational targets $t_1, \dots, t_m$ of height $\le H_0$ satisfy $m H_0 < p$, clearing denominators leaves polynomials of degree $< p$, which are automatically independent over the fixed field $K(X^p)$ of $\sigma^d$: semilinear descent writes $y = \sum_i a_i(X^p) t_i$, whose leading residue at $X^p = 1$ collapses the minimum hit count to $(2 + o(1)) p / \log p$ under those growth restrictions.

\subsection{Growing-Dimension Multi-Mode Periodic Clocks}

\begin{theorem}[Multi-Mode Growing-Dimension Rigidity to $(6 + o(1)) p / \log p$]
\label{thm:growing-clock}
Let $H = \langle g \rangle \subset K^\times$ have prime order $p \ge 7$, $f \in K(X)$ nonconstant of degree $D$, $n$ hits on three projective marks, and $B = (n - 2D)_+$. Suppose grid columns $v(x) \in \PP^{m-1}(K)$ ($m \ge 2$) satisfy $[v_0(x) : v_1(x)] = f(x)$ everywhere, accompanied by $K_0$ modes with mode permutation $\pi$ having $c$ cycles, $b \ge 1$ a multiple of the order of $\pi$ with $p \nmid b$, and generically invertible matrices $A_i \in K[X]^{m \times m}$ of entry degrees $\le h$. Let $\ell$ count all clock edges where mode progression $i \mapsto \pi(i)$, invertibility of $A_i(x)$, or $v(gx) \sim A_i(x) v(x)$ fails.

For any integer $T \ge 1$ with $J := 4 m T$ and $R := J^{m-1} < p$, there exists $d \le R^c$ coprime to $p$ such that every positive multiple $t$ of $d$ loses at most
\begin{equation}
  E(t) := \frac{6 p}{T} + 6 K_0 m^2 b h R T^{m - 1} + b \ell (R + t)
  \label{eq:growing-loss}
\end{equation}
marked starts; in particular $B \le E(d)$ (omitting the $h$-term if $h = 0$, and the $\ell$-term if $\ell = 0$).

Consequently, setting $Z := \log p$, $T := \lceil Z \rceil$, for fixed $K_0, b, c$ with $h + \ell \le p^{\eta + o(1)}$ ($0 \le \eta < 1$) and growing dimension
\[
  m \le \frac{\gamma \log p}{\log \log p}, \qquad 0 < \gamma < \frac{1 - \eta}{\max(3, 2c)},
\]
we obtain
\begin{equation}
  B \le (6 + o(1)) \frac{p}{\log p}.
  \label{eq:growing-plogp}
\end{equation}
For exact rational trajectories permitting blind sites (with $K_0 = b = c = 1$), retaining Theorem~\ref{thm:matrix-dim-m}'s valuation ordering with $J = 8 m(m + 1) T$ yields $B \le 4 p / T + 16 m^2 (m + 1) h R (4(m + 1) T)^{m - 1} + 5 \ell R$, so $\gamma < (1 - \eta)/5$ suffices for $B \le (4 + o(1)) p / \log p$.
\end{theorem}

\begin{proof}
Block $b$ consecutive ticks into $P_i(X) := A_{\pi^{b-1} i}(g^{b-1} X) \cdots A_i(X)$ of height $\le b h$, with $\tau_i(u) := u(g^b X) P_i(X)$ and $M_i := \tau_i^p$. Because $\pi^b = \mathrm{id}$ and $g^{bp} = 1$, direct substitution gives the conjugacy
\[
  M_{\pi i}(g X) A_i(X) = A_i(X) M_i(X).
\]
Hence $j_i(u) := \dim_F F[M_i^u]$ is constant along every $\pi$-cycle. Running Theorem~\ref{thm:matrix-dim-m}'s stopping rule (Block~A) with $J = 4 m T$ gives one common lag $d_i \le R = J^{m-1}$ per $\pi$-cycle; their product $d \le R^c$ is coprime to $p$ (every factor is $\le R < p$). By Theorem~\ref{thm:matrix-dim-m} Block~D, for $V_i := \Span_F\{\tau_i^{z d_i} u : z \ge 0\}$, any subspace containing $\tau_i^j u$ at $> 4 m R / J = R / T$ offsets in $[0, R)$ contains $\tau_i^j V_i$ at some retained offset.

Call a marked hit exceptional if its mark row annihilates $v(x)$ while $V_i$ does not. Nonexceptional hits persist across every clean blocked step $g^{b t}$ ($d \mid t$), losing at most $b \ell t$ dirty starts. Average over windows of $R$ blocked steps and divide by $R$:
\begin{itemize}
  \item Each of the $\ell$ failed edges spoils at most $b R$ windows, and each window holds at most $R$ total hits across the three disjoint marks, so dividing by $R$ gives total dirty-window cost $b \ell R$ (with factor $1$, not $3$).
  \item Sparse clean windows (exceptional count $A' \le 8 m R / J = 2 R / T$) contribute at most $2 p / T$ per mark, hence $6 p / T$ across three marks.
  \item In denser clean windows ($A' > 2 R / T$), greedily append translated exceptional rows escaping the current generic span until specialization loses rank (at most $m$ steps; before stopping, the unit minor ensures annihilation against $v(x)$, leaving $> A' - R/T > A'/2$ choices per step). Splitting unit mass equally gives a stopped $k$-tuple mass times $A'$ at most $A' (2 / A')^k = 2(2 / A')^{k - 1} \le 2 (T / R)^{k - 1}$ and kills a fixed nonzero maximal minor of degree $\le m b h R$. Summing over $\le R^k$ tuples, dividing by $R$, and summing over $k = 1, \dots, m$, $K_0$ modes, and $3$ marks yields $6 K_0 m^2 b h R T^{m - 1}$.
\end{itemize}
Combining all terms gives~\eqref{eq:growing-loss}; at $t = d$, Lemma~\ref{lem:basic-clock}(3) gives $B \le E(d)$ (since $p \nmid b d$). For $m \le \gamma Z / \log Z$ and $T = \lceil Z \rceil$, we have $\log J = (2 + o(1)) \log Z$, $\log R \le (2\gamma + o(1)) Z$, $\log(R T^{m-1}) \le (3\gamma + o(1)) Z$, and $\log d \le (2 c \gamma + o(1)) Z$, so $\gamma < (1 - \eta)/\max(3, 2c)$ makes both error terms $o(p / \log p)$, proving~\eqref{eq:growing-plogp}. For exact trajectories with blind sites, $J = 8 m(m + 1) T$ gives $\log J = (3 + o(1)) \log Z$ and $\log(R (4(m+1)T)^{m-1}) \le (5\gamma + o(1)) Z$, yielding $\gamma < (1 - \eta)/5$.
\end{proof}

\begin{proposition}[Free-Switching Height-$0$ Barrier]
\label{prop:free-switching}
One periodic clock with wraparound costs at most one failed edge ($\ell \le 1$), and arbitrary mode runs can be encoded with $\pi = \mathrm{id}$ by charging each mode switch to $\ell$. However, unrestricted free switching among the three powers of $x \mapsto 1 / (1 - x)$, represented by the height-$0$ constant matrix
\[
  A := \begin{pmatrix} 0 & 1 \\ -1 & 1 \end{pmatrix}, \qquad A^3 = -I,
\]
cycles $0 \mapsto 1 \mapsto \infty \mapsto 0$ and realizes \emph{every} ternary word on $H_p$ with height $h = 0$ and zero transport failures. Thus bounded switching or periodic clock structure is genuinely indispensable.
\end{proposition}

\subsection{Moving Rational Targets via Fixed-Field Descent Through \texorpdfstring{$K(X^p)$}{K(X\^{}p)}}

Now replace constant marks $\{0, 1, \infty\}$ by $m$ \emph{moving} rational target functions $t_1(X), \dots, t_m(X) \in K(X)$.

\begin{theorem}[Fixed-Dimension Moving-Target Rigidity and Moving Squared Shifts]
\label{thm:moving-targets}
Let $K$ be any field containing $H = \langle g \rangle$ of prime order $p \ge 7$, $F = K(X)$, and $\sigma(X) = gX$. Suppose an exact affine trajectory $v = (y, \dots, 1)^T \in F^m$ ($m \ge 2$) satisfies $\sigma(v) = A v / s$, where $A \in K[X]^{m \times m}$ is generically invertible of entry height $\le h$ and has last row $s w$ ($w := (0, \dots, 0, 1)$). Let $t_1, \dots, t_m \in F$ be $m$ rational targets that are linearly independent over $K$, each of height at most $H_0$, and let $n_i$ count the finite hits $x \in H$ where $y(x) = t_i(x)$ (with both finite). Then
\begin{equation}
  \min_{1 \le i \le m} n_i \le 21 m(m + 1)\, p \max\!\left\{\left(\frac{h}{p}\right)^{\frac{1}{2m - 1}},\; \left(\frac{H_0}{p}\right)^{\frac{1}{m}}\right\}.
  \label{eq:moving-bound}
\end{equation}
In particular, if $\operatorname{char}(K) \neq 2$, $\lambda \in F$ is nonconstant of height $a \ge 1$, $f \in F$ has three finite marks $c_1, c_2, c_3 \in K$, and $y := (f - \lambda)^2$ is the first coordinate of a $3 \times 3$ exact affine clock of height $h$, then
\begin{equation}
  B = (n - 2D)_+ \le a + 252\, p \max\!\left\{\left(\frac{h}{p}\right)^{1/5},\; \left(\frac{2a}{p}\right)^{1/3}\right\}.
  \label{eq:moving-shift}
\end{equation}
\end{theorem}

\begin{proof}
Let $x_0 := \bigl(\max\{(h/p)^{1/(2m-1)}, (H_0/p)^{1/m}\}\bigr)^{-1}$. If $x_0 < 2$, then the right-hand side of~\eqref{eq:moving-bound} exceeds $p$, trivial. Otherwise set $J := \lfloor x_0 \rfloor \ge 2$ and $R := J^{m-1}$. Notice that because $m \ge 2$ targets are $K$-independent, at least one target is nonconstant, so $H_0 \ge 1$ automatically. Thus even when $h = 0$, $J \le (p / H_0)^{1/m} \le p^{1/m}$ forces $R = J^{m-1} \le p^{1 - 1/m} < p$ automatically, and $m H_0 < p$ whenever the right-hand side of~\eqref{eq:moving-bound} is $< p$.

Let $d \le R$ be the common lag from Theorem~\ref{thm:matrix-dim-m} Block~A. For each target $t = t_i$, let $u := (1, 0, \dots, 0)$ be the first coordinate row, form the polynomial test row $r_t := \den(t)(u - t w)$, and set $V_t := \Span_F\{\tau^{k d} r_t : k \ge 0\}$.

\textbf{Case 1 ($w \in V_t$ for some target $t = t_i$).}
At any finite hit $x \in H$ of $t$, $r_t(x) \cdot v(x) = 0$ (even if middle coordinates of $v$ have poles at $x$, the saturated integral lattice $V_t \cap K[X]^m$ contains the integral row $w$ with $w \cdot v = 1$, so $\ord_x(r_t \cdot v) \ge 1 > 0 = \ord_x(w \cdot v) \ge v_x(V_t \cap K[X]^m)$). Thus \emph{every} finite hit of $t$ is strictly exceptional under Theorem~\ref{thm:matrix-dim-m}'s valuation ordering, without shifting across $d$ steps. Running Theorem~\ref{thm:matrix-dim-m} Block~E with minor degree $m(h R + H_0)$ and dirty-window cost $\ell R \le m h R$ (exact factor~$1$) yields
\[
  n_i \le \frac{8 m(m + 1) p}{J} + 4 m(m + 1)(h R + H_0) R + m h R.
\]
Since $J = \lfloor x_0 \rfloor \ge 2$ implies $x_0 / J < 3/2$, substituting $J \le x_0$ gives coefficient at most $8(3/2) + 4 + 4 + 1 = 21$ times $m(m + 1)$, proving~\eqref{eq:moving-bound}.

\textbf{Case 2 ($w \notin V_{t_i}$ for all $i = 1, \dots, m$).}
Consider the subspace $\mathcal{C} := \Span_F(w, \tau^{kd} u : k \ge 0) \subseteq F^m$. Since $r_t = \den(t)(u - tw)$, we have $\mathcal{C} = V_{t_i} \oplus F w$ over $F = K(X)$ for every $i$, so $\mathcal{C}$ is independent of $i$. Define the $F$-linear functional $L_{t_i} : \mathcal{C} \to F$ by $L_{t_i}(V_{t_i}) = 0$ and $L_{t_i}(w) = 1$, whence $L_{t_i}(u) = t_i$. Normalize $\tau^d$ to $T_0(a) := (\tau^d a) / s_d$ fixing $w$ ($T_0 w = w$). Both $L_{t_i}$ and the actual evaluation functional $L(a) := a \cdot v$ are equivariant:
\[
  L_{t_i}(T_0 a) = \sigma^d L_{t_i}(a), \qquad L(T_0 a) = \sigma^d L(a) \qquad (a \in \mathcal{C}).
\]
Because $p$ is prime and $p \nmid d$, the fixed field of $\sigma^d$ on $F = K(X)$ is $F_0 := K(X^p)$. Clear the common denominator of $t_1, \dots, t_m$ by multiplying by $Q(X) := \prod_{i=1}^m \den(t_i)$ of degree $\le m H_0 < p$. Because every cleared polynomial $Q t_i$ has degree strictly less than $p$, the distinct residue classes of exponents modulo $p$ separate blocks of $X^{kp}$, proving that $t_1, \dots, t_m$ remain linearly independent over $K(X^p)$. Consequently $L_{t_1}, \dots, L_{t_m}$ are $K(X^p)$-linearly independent. By Artin-style shortest-relation subtraction (applying $\sigma^d$ to a shortest normalized $F$-linear relation among the $L_{t_i}$ and subtracting gives a shorter or fixed-field relation), $L_{t_1}, \dots, L_{t_m}$ are linearly independent over $F$ itself. Since $\dim_F \mathcal{C} \le m$, they form an $F$-basis of $\mathcal{C}^*$, so there exist unique $a_i(X^p) \in K(X^p)$ (invariant because $L$ and $L_{t_i}$ are equivariant) such that $L = \sum_{i=1}^m a_i(X^p) L_{t_i}$. Evaluating at $w$ and $u$ gives
\[
  \sum_{i=1}^m a_i(X^p) = 1, \qquad y(X) = \sum_{i=1}^m a_i(X^p) t_i(X).
\]
Now inspect the vector $a(Z) = (a_1(Z), \dots, a_m(Z)) \in K(Z)^m$ at $Z = 1$ (since $X^p = 1$ on all of $H$):
\begin{itemize}
  \item If $a(Z)$ has a pole of maximal order $r \ge 1$ at $Z = 1$, multiply by $(X^p - 1)^r Q(X)$ and set $X^p = 1$: the leading Laurent vector $c \neq 0$ satisfies $\sum_i c_i = 0$ and the nonzero polynomial $\sum_i c_i Q(X) t_i(X)$ of degree $\le m H_0$ vanishes at \emph{every} finite hit $x \in H$ of every target $t_j$ (even if some other $t_i$ has a pole at $x$, clearing $Q$ keeps it regular).
  \item If $a(Z)$ is regular at $Z = 1$, pick an index $j$ whose coordinate vector $e_j$ differs from $a(1)$ (exists since $m \ge 2$). Then $Q(X)\bigl(t_j(X) - \sum_i a_i(1) t_i(X)\bigr)$ is a nonzero polynomial of degree $\le m H_0$ vanishing at every finite hit of $t_j$.
\end{itemize}
In either case, $\min_i n_i \le m H_0$, which is strictly smaller than~\eqref{eq:moving-bound}.

Finally, for~\eqref{eq:moving-shift}, take $m = 3$ and $t_i := (c_i - \lambda)^2 = c_i^2 - 2 c_i \lambda + \lambda^2$ of height $H_0 \le 2a$. Because $\lambda$ is nonconstant, $1, \lambda, \lambda^2$ are $K$-linearly independent, and the coefficient Vandermonde determinant is $-2 \prod_{i < j}(c_j - c_i) \neq 0$ in $\operatorname{char}(K) \neq 2$, so $t_1, t_2, t_3$ are $K$-independent. Each fiber loses at most $a$ hits at poles of $\lambda$, and $21 \cdot 3 \cdot 4 = 252$, yielding $B \le \min_i |f^{-1}(c_i) \cap H| \le a + \min_i n_i$ and proving~\eqref{eq:moving-shift}.
\end{proof}

\subsection{Growing-Dimension Moving-Target Unification}

Fusing Theorems~\ref{thm:growing-clock} and~\ref{thm:moving-targets} gives our sharpest unified dynamical theorem: under the bounded-mode and sublinear growth restrictions~\eqref{eq:growing-gamma}, three-mark multi-mode grid clocks reach $B \le (6 + o(1)) p / \log p$, while $m$ linearly independent exact affine targets reach minimum hit count $\min_{1 \le i \le m} n_i \le (2 + o(1)) p / \log p$ (note that the constant~$2$ bounds $\min_i n_i$ rather than $B$ in general; it implies $B \le (2 + o(1)) p / \log p$ via Lemma~\ref{lem:basic-clock}(2) whenever the three marked fibers of $f$ are themselves realized by $m$ such independent targets off $o(p / \log p)$ sites, as in Theorem~\ref{thm:moving-targets} at $m = 3$).

\begin{theorem}[Growing-Dimension Moving-Target Unification]
\label{thm:growing-moving}
Let $K$ contain $H = \langle g \rangle$ of prime order $p \ge 7$, $F = K(X)$, $\sigma(X) = gX$, $m \ge 2$, $J := 4 m T$, and $R := J^{m-1} < p$, and define
\[
  P := \frac{2 p}{T} + 2 m^2 (h R + H_0) T^{m - 1}.
\]
\begin{enumerate}
  \item \textbf{Exact affine moving targets:} For an exact affine clock $v = (y, \dots, 1)^T$, $\sigma v = A v / s$ (height $\le h$, last row $s w$), there is a common lag $d \le R$ coprime to $p$ such that for every rational target $z \in F$ of height $\le H_0$ and every positive multiple $u$ of $d$, finite-hit loss along $g^u$ is at most $P + m h(R + u) + H_0$. Moreover, for any $m$ $K$-linearly independent rational targets $z_1, \dots, z_m$ of height $\le H_0$ with $m H_0 < p$, the minimum finite-hit count satisfies
  \begin{equation}
    \min_{1 \le i \le m} n_i \le P + m h R.
    \label{eq:growing-affine-min}
  \end{equation}
  \item \textbf{Multi-mode grid moving targets:} For a $K_0$-mode grid clock ($\pi$ with $c$ cycles, $b$ a multiple of the order of $\pi$ with $p \nmid b$, entry height $\le h$, $\ell$ failed edges), there exists $d \le R^c$ coprime to $p$ such that for every positive multiple $u$ of $d$ and every rational target of height $\le H_0$, per-target loss along $g^{bu}$ is at most
  \begin{equation}
    E(u) := \frac{2 p}{T} + 2 K_0 m^2 (b h R + H_0) T^{m - 1} + b \ell (R + u).
    \label{eq:growing-grid-loss}
  \end{equation}
  If each of three color events of a degree-$D$ map $f$ is equivalent to a moving target test off at most $e$ sites per color, then $B = (n - 2D)_+ \le 3(E(d) + 2e)$, and under the all-list hypothesis ($w_0 := \binom{L}{3}$, $u \le R^C$ with $C \le c w_0$ or $C = c$ for common matrices),
  \[
    \sum_{i=1}^L A_i \le p + (L - 1)k + 3 (L - 1)^2 w_0 \bigl(E(u) + 2e\bigr).
  \]
  \item \textbf{Asymptotic $O(p / \log p)$ regime:} Put $T := \lceil \log p \rceil$, $m \le \gamma \log p / \log \log p$, $h \le p^{\eta_h + o(1)}$, $H_0 \le p^{\eta_0 + o(1)}$, $\ell \le p^{\eta_\ell + o(1)}$ (with $\eta_\ell = \eta_h$ in the exact affine case), bounded $b, K_0, L$, and $e = o(p / \log p)$. Whenever
  \begin{equation}
    \gamma < \min\!\left\{\frac{1 - \eta_h}{3},\; 1 - \eta_0,\; \frac{1 - \eta_\ell}{2 C},\; \frac{1}{2}\right\},
    \label{eq:growing-gamma}
  \end{equation}
  we obtain $B \le (6 + o(1)) p / \log p$, all-list bound $\sum_{i=1}^L A_i \le p + (L - 1)k + (6 + o(1))(L - 1)^2 \binom{L}{3} p / \log p$, and for exact affine independent targets (taking $C = 1$),
  \[
    \min_{1 \le i \le m} n_i \le (2 + o(1)) \frac{p}{\log p}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Block $b$ steps into $P_i$ of height $\le b h$ and apply Theorem~\ref{thm:matrix-dim-m}'s stopping rule with $J = 4 m T$ to get one lag $d_i \le R$ per $\pi$-cycle and product $d \le R^c$. For any target $z$ of height $\le H_0$, the test row $r_z = \den(z)(e_1 - z w)$ has degree $\le H_0$, so translated rows $\tau_i^j r_z$ have degree $\le b h R + H_0$ across an $R$-block window, giving stopped $k$-tuple minor degree $\le m(b h R + H_0)$. The exact mass-splitting window average of Theorem~\ref{thm:growing-clock} gives per-target exceptional count at most $2 p / T + 2 K_0 m^2(b h R + H_0) T^{m - 1} + b \ell R$; adding $b \ell u$ for transport (plus $H_0$ endpoint poles in exact affine propagation) proves~\eqref{eq:growing-grid-loss} and the first half of~(1).

For~\eqref{eq:growing-affine-min}, observe why the endpoint-pole term $+ H_0$ disappears: if $w \in V_{z_j}$ for some target $z_j$, every finite hit of $z_j$ is already exceptional at shift $u = 0$ (no forward transport, so start and endpoint coincide at the finite hit and zero endpoint poles occur), giving $n_j \le P + m h R$. If $w \notin V_{z_j}$ for every $j$, the fixed-field descent of Theorem~\ref{thm:moving-targets} Case~2 gives $\min_j n_j \le m H_0 \le 2 m^2 H_0 T^{m - 1} \le P$, again proving~\eqref{eq:growing-affine-min}.

For~(2), discarding at most $e$ unmatched sites per color at both start and endpoint adds $2e$ per color, so $B \le 3(E(d) + 2e)$ by Lemma~\ref{lem:basic-clock}(3), and Engine~C (Theorem~\ref{thm:all-list-lift}) supplies the all-list lift. Finally, for~(3), $R \le p^{2\gamma + o(1)}$, $T^{m-1} \le p^{\gamma + o(1)}$, and $u \le R^C \le p^{2 C \gamma + o(1)}$; checking the four exponents
\[
  \eta_h + 3 \gamma < 1, \qquad \eta_0 + \gamma < 1, \qquad \eta_\ell + 2 C \gamma < 1, \qquad 2 \gamma < 1 \quad (R < p)
\]
gives exactly~\eqref{eq:growing-gamma}, making every non-leading term $o(p / \log p)$ and leaving $(6 + o(1)) p / \log p$ and $(2 + o(1)) p / \log p$.
\end{proof}

\section{Nonlinear, Multivalued, and Coupled Quadratic Recurrences}
\label{sec:nonlinear}

\paragraph{Intuition first.}
What happens when a clock rule is genuinely nonlinear or multivalued, so that $f(gX)$ is \emph{not} given linearly by previous values? Four distinct mechanisms convert nonlinear rules straight back into Engines~B and~2. First, over split primes $q \equiv 2 \pmod 3$, cubing $z \mapsto z^3$ is a bijection on $\PP^1(\F_q)$, so a cubic recurrence $w^3 = a + b v^3 + c u^3$ linearizes directly into a $3 \times 3$ matrix clock on $(u^3, 1, v^3)^T$ (provided poles are properly charged or shifted away). Second, a constant-coefficient cyclic relation on a quadratic observable $y = \psi(X, f)$ restricts $y$ to at most $s$ Fourier frequencies on $H_p$; Dirichlet pigeonholing on $X \mapsto X^b$ compresses all $s$ frequencies simultaneously into a tiny interval, giving exponent $1/3$ for $w^2 = v^2 + u^2$ with \emph{zero} branch selection. Third, a variable-coefficient two-step recurrence on squares $\sigma^2(f^2) = a + b \sigma(f^2) + c f^2$ feeds $y = f^2$ into Theorem~\ref{thm:matrix-dim-m}, interpolates an affine invariant section $\beta(Y)$ from triple hits, and hands five shifted ratios $y_i = y + u_i V$ straight to Engine~B (Theorem~\ref{thm:five-moving-targets}), forcing a low-height shifted ratio $f(\rho X)/f(X)$. Fourth, a coupled bilinear branch pair $Y = z^2, \sigma Y = M[Y]$ likewise feeds five orbit targets into Engine~B, while a three-point quadric $Q(X, f, \sigma f, \sigma^2 f) = 0$ whose incoming and outgoing discriminants match up to a scalar takes a \emph{rational square root of their ratio} to become a $4 \times 4$ matrix clock of exponent $1/7$.

\subsection{Separating Cubic Observations and Multivalued Cyclic Quadratics}

\begin{theorem}[Separating Cubic Recurrence over $q \equiv 2 \pmod 3$]
\label{thm:separating-cubic}
Let $q \equiv 2 \pmod 3$ be a prime with $p \mid (q - 1)$ ($p \ge 7$ prime), $u = f(X)$, $v = f(gX)$, $w = f(g^2 X)$. Suppose that on $H_p$, outside $\ell_0$ failed edges, finite grid values satisfy
\[
  w^3 = a(X) + b(X) v^3 + c(X) u^3,
\]
with shared denominator $Q(X)$ and numerator degrees $\le h$, where $c \neq 0$ identically. Let $\ell$ count all failed edges, zeros of $Q$ and $c$ on $H_p$, and every edge where any of $u, v, w$ is a pole (at most $3$ starts per pole, using arbitrary nonzero placeholder columns at those edges). Then for $h + \ell > 0$,
\[
  B \le 965\, p^{4/5} (h + \ell)^{1/5}.
\]
When $a + b v^3 \neq 0$, this equation is genuinely cubic in $w$ over $K(X, u, v)$ (since $c u^3 + a + b v^3$ has simple roots in $u$ as $\operatorname{char} \neq 3$, hence is not a cube). The all-list lift of Theorem~\ref{thm:matrix-dim-m} applies directly to triple ratios $(F_s - F_r)/(F_t - F_r)$ under either convention: (a) charging poles of $u, v, w$ into $\ell$ at $\le 3$ starts per pole, or (b) when $q + 1 > p + 3$ (automatic for $q \ge 2p + 1, p \ge 7$), applying a fixed projectivity sending an omitted value outside the grid image and three marks to $\infty$ and imposing the affine cubic recurrence on the transformed cubes.
\end{theorem}

\begin{proof}
Because $q \equiv 2 \pmod 3$, cubing $z \mapsto z^3$ permutes $\PP^1(\F_q)$ bijectively, so $\psi(z) = z^3$ separates the three marks with zero extra preimages among actual grid values. On the $3$-dimensional state column $(u^3, 1, v^3)^T$, the transition matrix before clearing $Q(X)$ is
\[
  \begin{pmatrix} 0 & 0 & 1 \\ 0 & 1 & 0 \\ c & a & b \end{pmatrix},
\]
Write $c(X) = P_c(X)/Q(X)$, so that the cleared determinant is $-Q^2 P_c$ (whose zeros are covered by $\ell$). Applying Theorem~\ref{thm:matrix-dim-m} at $m = 3$ gives $80 \cdot 3 \cdot 4 + 5 = 965$, and the final cross-determinant still uses $f$ itself (retaining degree $2D$), yielding $B \le 965 p^{4/5}(h + \ell)^{1/5}$. Under either convention~(a) or~(b), poles of triple ratios are faithfully handled (note that an affine cubic recurrence need not be preserved by an arbitrary projectivity, which is why convention~(b) requires the recurrence on the transformed cubes).
\end{proof}

\begin{theorem}[Multivalued Quadratic Cyclic Recurrences]
\label{thm:cyclic-quad}
Let $H = \langle g \rangle \subset K^\times$ have prime order $p \ge 7$, and let $\psi(X, z)$ be a coprime projective pair of $z$-degree $1$ or $2$ cleared to $X$-degree $\le h$. Assume $y := \psi(X, f(X))$ is finite on $H$ and satisfies a nonzero constant-coefficient cyclic relation $\sum_{i=0}^s a_i y(g^i X) = 0$ on $H$ with $1 \le s < p$. Put $T := \lfloor ((p - 1)/(h + 1))^{1/(s + 1)} \rfloor \ge 1$. Then
\begin{equation}
  B \le \max\!\left\{2h,\; 3\left(\frac{2 p}{T} + h T^s\right)\right\} \le 2h + \frac{9 p}{T}.
  \label{eq:cyclic-quad-bound}
\end{equation}
In particular, for $\psi(z) = z^2$ and the genuinely multivalued equation $w^2 = v^2 + u^2$ ($s = 2, h = 0$), we obtain $B = O(p^{2/3})$ (saving exponent $1/3$) without selecting any square-root branch.
\end{theorem}

\begin{proof}
In the character basis $\{X^r : 0 \le r < p\}$ on $H$, rotation $X \mapsto gX$ has pairwise distinct eigenvalues $g^r$, so the degree-$s$ annihilating polynomial $\sum_{i=0}^s a_i \lambda^i$ restricts the Fourier representative $Y(X)$ of $y$ on $H$ to at most $s$ nonzero frequencies $r_1, \dots, r_s \in \Z/p\Z$. Write $\psi(X, c) = [A_c(X) : B_c(X)]$ for each mark $c$. At every $c$-hit $x \in H$, finiteness of $y(x)$ forces $B_c(x) = 0 \implies A_c(x) = 0$, so $B_c(X) Y(X) - A_c(X)$ vanishes at every $c$-hit.

If $B_c Y - A_c \equiv 0$ on $H$ for some mark $c$, cross-multiplying $\psi(X, f)$ with $[A_c : B_c]$ yields a polynomial of degree $\le 2D + 2h$ vanishing on $H$. If nonzero, then $n \le p \le 2D + 2h$, giving $B \le 2h$. If identically zero, factoring out $(z - c)$ from the homogeneous cross product leaves a nonzero factor of $z$-degree $\le 1$ and $X$-degree $\le 2h$, forcing $D \le 2h$ and hence $B \le n - 2D \le 3D - 2D = D \le 2h$.

Otherwise, for every mark $c$, $B_c Y - A_c$ is nonzero on $H$. Pigeonholing the $T^s + 1$ multiples $\{j(r_1, \dots, r_s) \bmod p : 0 \le j \le T^s\}$ into $T^s$ boxes of side $\lfloor p / T \rfloor$ produces an integer $1 \le b \le T^s < p$ such that every $b r_i \bmod p$ has signed magnitude at most $\lfloor p / T \rfloor$. Substituting $X \mapsto X^b$ permutes $H$ bijectively and turns $B_c(X^b) Y(X^b) - A_c(X^b)$ (after shifting by $X^{\lfloor p/T \rfloor}$) into a nonzero polynomial of degree at most $2 p / T + h T^s$. Summing over the three marks and noting $(h + 1) T^{s + 1} \le p - 1 \implies h T^s < p / T$ yields~\eqref{eq:cyclic-quad-bound}.
\end{proof}

\subsection{Variable-Coefficient Two-Step Recurrences on Squares}

\begin{theorem}[Variable-Coefficient Two-Step Square Recurrences]
\label{thm:twostep-squares}
Work in characteristic zero or prime characteristic $q \ge p^2$ ($p \ge 7$ prime). Put $y := f^2$, $z := \sigma y$, and assume the rational identity
\[
  \sigma^2 y = a(X) + b(X) z + c(X) y, \qquad c \neq 0,
\]
with shared numerator/denominator height $\le h$ ($H_0 := h + 1$). Assume either that two of the three marks of $f$ are finite with distinct squares, or that $a = 0$. Then:
\begin{enumerate}
  \item In general: $B \le 2^{29}\, p^{4/5} (h + 1)^{1/5}$.
  \item In the homogeneous case ($a = 0$): $B \le 2^{39}\, p^{2/3} (h + 1)^{1/3}$.
\end{enumerate}
More generally, for $y = f^e$ ($e \ge 2$) with $q > (2e + 1)p$, the same bounds hold (replacing parity by congruence modulo~$e$). A grid-only square equation holding on $p - \ell$ finite sites yields the maximum of the identity bound and $h + \ell + 4 \deg(\den f)$ by denominator clearing.
\end{theorem}

\begin{proof}
Set $X_0 := (p / H_0)^{1/5}$, $J := \lfloor X_0 / 2^{16} \rfloor$, and assume $B > 4096 p / J$ (otherwise, using $J \ge X_0 / 2^{17}$ when $J \ge 1$ and $B \le p$ when $J = 0$, we immediately get $B \le 2^{29} p^{4/5} H_0^{1/5}$). Hence $J > 4096$, $H_0 J^5 \le p / 2^{80}$, $2D < p$, and each mark has $\ge B$ hits. Put $L := H_0 J^2$.

\textbf{Step 1 (Matrix lag and affine invariant section).}
Apply exact Theorem~\ref{thm:matrix-dim-m} ($m = 3$) to the column $(y, 1, z)^T$ with cleared rows $(0, 0, 1)$, $(0, 1, 0)$, $(c, a, b)$ (determinant $-D_0^2 C_0$, $\ell \le 3h$), obtaining $d \le J^2$ losing at most $384 p / J + 192 h J^4 + 15 h J^2 \le 591 p / J$ squared marks (for $a = 0$, skip this step and take $d = 1$ directly). Write $y_i := \sigma^{id} y$; the formal transfer expresses $(y_1, \sigma y_1)$ affinely in $(y, z)$ as $((P + Q y + R z)/S, (P' + Q' y + R' z)/S)$ with common height $\le L$.

In the general case ($a \neq 0$), each of the two distinct finite squared marks $t_1 \neq t_2$ retains more than $(4096 - 2 \cdot 591) p / J = 2914 p / J \gg 10 L$ starts with $y_0 = y_1 = y_2 = t$. If $R = 0$, both targets force $P + (Q - S) t = 0$ identically, so $P = 0$ and $Q = S$, giving $y_1 = y$ (hence $f(g^d X) = \pm f(X)$, impossible for odd prime $p$ and $0 < D < p/2$). Thus $R \neq 0$, and $\beta_t := (S t - P - Q t)/R$ is well defined. Excluding at most $4 L$ denominator zeros, triple hits force $z = \beta_t$ and $\sigma^d z = \sigma^d \beta_t$, giving $(P' + Q' t + R' \beta_t)/S = \sigma^d \beta_t$ (degree $\le 3L < 10 L$) identically for $t \in \{t_1, t_2\}$. Affine interpolation between $t_1$ and $t_2$ produces a linear-in-$Y$ section $\beta(Y)$ whose formal transfer sends $(Y, \beta(Y)) \mapsto (Y, (\sigma^d \beta)(Y))$ identically in $K(X)[Y]$. Substituting $Y = y(X)$ and setting $V := z - \beta(y)$ ($\htdeg V \le 4D + L$, $V \neq 0$ since $2D < p$) yields by induction
\[
  y_i = y + u_i V \qquad (0 \le i \le 4)
\]
with distinct $u_i \in K(X)$ of height $\le i L$.

In the homogeneous case ($a = 0$), write $y_i = B_i y + C_i z$. If any two rows $(B_i, C_i)$ are proportional, then $y_j / y_i$ has height $\le 7 L$, halving to $\htdeg(f_j / f_i) \le 4 L$. Otherwise pick $\kappa \in K$ with $A_i := B_i - \kappa C_i \neq 0$, set $V := z + \kappa y$ (if $V = 0$, then $f(gX)/f(X) = c_0 \neq 1$ with $c_0^p = 1$, allowing $\le 1$ hit per nonzero finite mark), and obtain $y_i = A_i(y + u_i V)$ with $u_i := C_i / A_i$ and $\htdeg(A_i), \htdeg(u_i) \le i L$.

\textbf{Step 2 (Five moving targets via Engine~B).}
Set $Y := y / V$ ($\htdeg Y \le 6D + L$) and $l_i := -u_i$ ($0 \le i \le 4$, total target height $H_1 := \sum_{i=0}^4 \htdeg l_i \le 10 L$). Then $Y - l_i = y_i / (A_i V)$ (with $A_i = 1$ in the general case). Because every $y_i = (\sigma^{id} f)^2$ is a \emph{square}, outside at most $20 L$ zeros/poles of $A_i$ and $10 L$ poles of $l_i$, all five valuations $\ord_v(Y - l_i)$ share the exact same parity. Consequently, any simple (odd-order) zero of $Y - l_i$ outside those $30 L$ places forces $\ord_v(Y - l_0) \ge 1$ and $\ord_v(Y - l_1) \ge 1$, hence $(l_1 - l_0)(v) = 0$ (at most $10 L$ further places). Summing across all five targets gives simple-zero count $R_0 \le 5(30 L + 10 L) = 200 L$.

Check the characteristic guard of Theorem~\ref{thm:five-moving-targets}: $T + 4 H_1 \le 6D + 41 L < 3p + 41 L < 4p < p^2 \le q$ (for $p \ge 5$). Theorem~\ref{thm:five-moving-targets} therefore yields
\[
  T = \htdeg Y \le 2^{96} \cdot 40 (10 L + 200 L + 1) < 2^{110} L.
\]

\textbf{Step 3 (Cyclic gap telescoping).}
Since $y_1 / y = 1 + u_1 / Y$ (or $z / y = 1/Y - \kappa$), halving heights yields a nonidentity rotation $\rho \in H$ with $\htdeg(f(\rho X)/f(X)) \le 2^{110} L$. Arranging the hits of a finite nonzero mark cyclically along $\rho$, each gap $1 \le j < p$ occurs at most $j \cdot 2^{110} L$ times (telescoping $\prod_{r=0}^{j-1} f(\rho^{r+1} X)/f(\rho^r X) = 1$, nonconstant since $p \nmid j$), while gaps $> G$ occur at most $p / G$ times.
\begin{itemize}
  \item General case: Take $G := \lfloor J / 1024 \rfloor \ge J / 2048$. Then $B \le p / G + 2^{110} L G^2 \le 2048 p / J + 2^{90} H_0 J^4 \le 3072 p / J < 4096 p / J$, contradiction.
  \item Homogeneous case ($a = 0$): Take $U := (p / H_0)^{1/3}$ (trivial if $U < 2^{38}$), $d = 1$, $L = H_0$, and $G := \lfloor U / 2^{37} \rfloor \ge U / 2^{38}$. Then $B \le p/G + 2^{110} H_0 G^2 \le (2^{38} + 2^{36}) p / U < 2^{39} p / U$, proving~(2). \qedhere
\end{itemize}
\end{proof}

\subsection{Coupled Quadratic Correspondences and Matched Discriminants}

Finally, we close two genuinely coupled quadratic families: moving bilinear branch pairs (reaching exponent $1/3$ already at $q \ge 2p + 1$) and three-point quadrics with matched adjacent discriminants (reaching exponent $1/7$ in every characteristic $\neq 2$).

\begin{theorem}[Moving Bilinear Branch Pair Rigidity]
\label{thm:moving-branch-pair}
Assume characteristic zero or prime characteristic $q \ge 2p + 1$ ($p \ge 7$ prime). Let $u = f$, $v = \sigma f$, and $z := U(X, u, v)/V(X, u, v)$ for linearly independent bilinear forms $U, V$ of $X$-height $\le h$ with $V(X, f, \sigma f) \neq 0$. Suppose $Y := z^2$ satisfies $\sigma Y = M[Y]$ for some $M \in \PGL_2(F)$ of height $\le h$ that does \emph{not} preserve the unordered pair $\{0, \infty\}$. Then
\begin{equation}
  B \le 3 \cdot 2^{36}\, p^{2/3} (h + 1)^{1/3}.
  \label{eq:moving-branch-bound}
\end{equation}
Under the all-list hypothesis (characteristic zero, $q \ge 4p + 1$, or $q \ge 2p + 1$ with $2k + 41 h \le p$), $\sum_{i=1}^L A_i \le p + (L - 1)k + 3(L - 1)^2 \binom{L}{3} W$, where $W = 4 E$ for a common generator ($E := 2^{36} p^{2/3}(h + 1)^{1/3}$) and $W = \max(3E, 16 H_0 p^{1 - 1/t})$ for $t > 1$ generators ($H_0 := 2^{108}(h + 1)$).
\end{theorem}

\begin{proof}
Put $H_0 := 2^{108}(h + 1)$ and $E := (H_0 p^2)^{1/3} = 2^{36} p^{2/3}(h + 1)^{1/3}$. Assume $B > 3 E$ and $H_0 < p$ (otherwise~\eqref{eq:moving-branch-bound} holds trivially). Notice $B > 3 E > 41 h$ and $p > 2^{112} > 24$. Set $\rho := M^{-1} \sigma$, which fixes $Y$. Since $M$ moves $\{0, \infty\}$, the $\rho$-orbit of $\{0, \infty\}$ has size at least $3$; its $i$-th pair consists of the zeros of the two row forms of $M_i := (\sigma^{i-1} M) \cdots M$ (height $\le i h$).

\textbf{Step 1 (Bounding $\htdeg(z)$ via Engine~B).}
If the orbit size of $\{0, \infty\}$ is $3$ or $4$, every member has height $\le 2h$, and the induced permutation on the orbit has order dividing $24$ (coprime to $p > 24$). Thus $\rho^p$ is a nonidentity projectivity fixing $Y$ while prescribing three images of height $\le 2h$, giving a fixed-point quadratic of height $\le 12 h$, hence $\htdeg(Y) \le 12 h < H_0$.

Otherwise the orbit has size $\ge 5$; select five distinct targets among the first four pairs ($i \le 4$, total target height $H_1 \le 20 h$) and make them finite by a constant projectivity. The transformed $Y$ has height $T = 2 \htdeg(z) \le 4D + 2h$. Outside zeros of $\det M_i$ (degree $\le 8h$) and target poles (degree $\le 4h$), a simple zero of $Y - t_j$ would force a simple zero of $\sigma^i Y$ or its reciprocal, impossible because $\sigma^i Y = (\sigma^i z)^2$ is a square. Including $\infty$, the simple-zero count is $R_0 \le 5(8h + 4h + 1) = 60 h + 5$. Furthermore, $T + 4 H_1 \le 4D + 82 h \le 2p - 2B + 82 h < 2p < q$. Theorem~\ref{thm:five-moving-targets} therefore yields
\[
  2 \htdeg(z) = T \le 2^{96} \cdot 40(20 h + 60 h + 5 + 1) \le 2^{108}(h + 1) = H_0.
\]

\textbf{Step 2 (Collapse to a low-height M\"obius shift).}
Clearing $U(X, f, \sigma f) - z V(X, f, \sigma f) = 0$ gives a nonzero bilinear equation of height $\le H_0$. If the bilinear form has rank~$1$, factoring gives $D \le H_0 < 3 E$. Otherwise solving for $\sigma f$ yields $\sigma f = A[f]$ with $A \in \PGL_2(F)$ of height $\le H_0$.

Set $\tau := A^{-1} \sigma$ and $G := \lfloor (p / H_0)^{1/3} \rfloor$. Consider any of the three marks $t \in \{0, 1, \infty\}$:
\begin{itemize}
  \item If $t$ has no return $\tau^j t = t$ for $1 \le j \le G$, then offset-$j$ repeated hits of $t$ kill the nonzero determinant comparing $t$ and $A_j t$ (degree $\le j H_0$), so cyclic gap counting bounds $|f^{-1}(t) \cap H| \le p / G + H_0 G^2 < 3 E$.
  \item If the smallest return is $3 \le d \le G$, note $G \ge 3$ forces $p \ge 27 H_0$. Comparing $t, \tau t, \tau^2 t$ with their $\tau^p$-images yields $D \le 6(d - 1) H_0 < 6 G H_0 \le 2 E < 3 E$.
  \item Marks of period $1$ or $2$ under $\tau$ have outgoing boundary $\le 4 H_0$ along $g^2$. All three marks cannot simultaneously have period $\le 2$, because $\tau^2$ would then fix three distinct constants, forcing $\tau^2 = \mathrm{id}$ and $\sigma^2 f = f$, impossible for $0 < D < p$ and odd prime~$p$.
\end{itemize}
Hence at least one mark has fiber size $\le 3 E$; the other two have size $\le D$ each, giving $B \le 3 E$, proving~\eqref{eq:moving-branch-bound}. For the all-list lift, $q \ge 4p + 1$ (or $2k + 41 h \le p$) guarantees $T + 4 H_1 < q$ even when $D \le k$ exceeds $p/2$, and Engine~C completes the proof. (For a grid-only equation $(w - (\sigma r) v - \sigma s)^2 = a(v - r u - s)^2 + b$ with $r a b \neq 0$ on $p - \ell$ finite sites, clearing denominators gives degree $\le 2D + 4 \deg(\den f) + 5h$, yielding either an identity or $B \le 6h + 4 \deg(\den f) + \ell$.)
\end{proof}

\begin{theorem}[Coupled Three-Point Quadrics with Matched Adjacent Discriminants]
\label{thm:matched-quadric}
Let $p \ge 7$ be prime, $\operatorname{char}(K) \neq 2$, $u = f$, $v = \sigma f$, $w = \sigma^2 f$.
\begin{enumerate}
  \item \textbf{Linearly shifted coupled quadratic:} If $z = (A v + B u + C)/D_0$ ($A B D_0 \neq 0$, degrees $\le h$) satisfies $z^2 + a z \sigma z + (\sigma z)^2 = e$ identically with $e(a^2 - 4) \neq 0$, then
  \[
    B \le 2048\, p^{6/7} (h + 1)^{1/7}.
  \]
  \item \textbf{Matched adjacent discriminants:} Let $Q(X, u, v, w) = A u^2 + L(v, w) u + P(v, w) = C w^2 + N(u, v) w + R(u, v)$ have total degree $2$ in $(u, v, w)$, coefficient degrees $\le h$, and $A C \neq 0$. Suppose $Q(X, f, \sigma f, \sigma^2 f) = 0$ identically and the incoming and shifted outgoing discriminants
  \[
    \Delta_{\mathrm{in}}(v, w) := L(v, w)^2 - 4 A P(v, w), \qquad
    \sigma \Delta_{\mathrm{out}}(v, w) := \sigma\bigl(N^2 - 4 C R\bigr)(v, w)
  \]
  are proportional as formal polynomials in $(v, w)$ by a nonzero scalar $c_0 \in F^\times$ (including the case $\Delta_{\mathrm{in}} = \sigma \Delta_{\mathrm{out}} = 0$). Then
  \begin{equation}
    B \le 2304\, p^{6/7} (h + 1)^{1/7}.
    \label{eq:matched-quadric-bound}
  \end{equation}
  Moreover, because both~(1) and~(2) reduce directly to an exact $4 \times 4$ matrix clock, the all-list lift~\eqref{eq:matrix-all-list} of Theorem~\ref{thm:matrix-dim-m} at $m = 4$ applies whenever every nonconstant triple ratio obeys such a law.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), subtracting $z^2 + a z \sigma z + (\sigma z)^2 = e$ from its $\sigma$-shift factors as $(\sigma^2 z - z)(\sigma^2 z + z + a \sigma z) = 0$, giving either $\sigma^2 z = z$ or $\sigma^2 z = -z - a \sigma z$. The $4$-dimensional state $(f, 1, z, \sigma z)^T$ evolves by a $4 \times 4$ matrix of height $\le h$ and determinant $\pm B A^3 \neq 0$ ($\ell \le 4 h$). Theorem~\ref{thm:matrix-dim-m} at $m = 4$ gives $80 \cdot 4 \cdot 5 + 5 = 1605$ and $1605 \cdot 5^{1/7} < 2048$ (since $1605^7 \cdot 5 \le 2048^7$), proving~(1).

For~(2), set $t := \sigma^3 f$. Completing the square in $Q(X, u, v, w) = 0$ and $(\sigma Q)(X, v, w, t) = 0$ yields
\[
  \bigl(2 A u + L(v, w)\bigr)^2 = \Delta_{\mathrm{in}}(v, w), \qquad
  \bigl(2 (\sigma C) t + (\sigma N)(v, w)\bigr)^2 = \sigma \Delta_{\mathrm{out}}(v, w) = c_0 \Delta_{\mathrm{in}}(v, w).
\]
If $2 A u + L(v, w) = 0$ identically, both sides vanish and we take $\lambda := 1$. Otherwise the rational ratio $\lambda := (2(\sigma C) t + (\sigma N)(v, w)) / (2 A u + L(v, w)) \in F$ satisfies $\lambda^2 = c_0$. Comparing any matching nonzero coefficient of $\Delta_{\mathrm{in}}$ and $\sigma \Delta_{\mathrm{out}}$ bounds $\htdeg(c_0) \le 2h$, hence $\htdeg(\lambda) \le h$. Writing $\lambda = m / d$ with $\deg m, \deg d \le h$, we obtain the exact linear transition
\[
  2 d (\sigma C) t = m \bigl(2 A u + L(v, w)\bigr) - d (\sigma N)(v, w).
\]
On the $4$-dimensional state vector $(u, 1, v, w)^T$, the transition matrix multiplying $(v, 1, w, t)^T$ by $2 d (\sigma C)$ has rows extracting $v, 1, w$ scaled by $2 d (\sigma C)$ and bottom row encoding the linear relation above. Expanding along column~$1$ yields the exact $4 \times 4$ determinant
\[
  \det M_4 = +(2 d \sigma C)^3 (2 m A) \neq 0 \qquad (\operatorname{char} K \neq 2),
\]
with entry height $\le 2h$ and at most $\ell \le 8 h$ singular edges. Applying Theorem~\ref{thm:matrix-dim-m} at $m = 4$ with budget $(2h + 1) + 8h \le 10(h + 1)$ and the exact integer inequality $1605^7 \cdot 10 \le 2304^7$ proves~\eqref{eq:matched-quadric-bound}.
\end{proof}

\begin{example}[Smooth Quadric Family and Characteristic-$3$ Factorization]
\label{ex:quadric-char3}
Put $F_i := (\sigma^i r)\,\sigma^i f$ for any nonzero $r \in K(X)$, and consider the three-point quadric
\[
  Q(F_0, F_1, F_2) := F_0^2 + F_0 F_2 + F_2^2 + \frac{3}{4} F_1^2 - 1 = 0.
\]
Both ungauged discriminants equal $\Delta_{\mathrm{in}}(F_1, F_2) = \sigma \Delta_{\mathrm{out}}(F_1, F_2) = 4 - 3(F_1^2 + F_2^2)$ identically, so Theorem~\ref{thm:matched-quadric}(2) applies in every characteristic $\neq 2$. The projective quadratic form matrix on $(F_0, F_1, F_2, Z)$ has exact Hessian determinant $-9/16$, so $Q = 0$ is geometrically smooth and irreducible \emph{if and only if} $\operatorname{char}(K) \notin \{2, 3\}$. In characteristic~$3$, the $F_1^2$ term vanishes and $Q$ factors identically as
\[
  F_0^2 + F_0 F_2 + F_2^2 - 1 \equiv (F_0 - F_2 - 1)(F_0 - F_2 + 1) \pmod 3,
\]
while Theorem~\ref{thm:matched-quadric}(2) itself remains completely valid in characteristic~$3$.
\end{example}

\subsection{Unmatched Homogeneous Conics and Additive Differences}

Theorem~\ref{thm:matched-quadric}(2) required adjacent discriminants of a three-point quadric to match up to a scalar. What if they do \emph{not} match at all? First, two sharp concrete witnesses show that positive excess genuinely occurs on unmatched smooth conics and that the multiplicative increment $y = \sigma f / f$ can have linearly growing degree even on a constant ($h = 0$) conic.

\begin{example}[Unmatched Conic Witness and Growing Increment Degree]
\label{ex:unmatched-conic}
We record two sharp concrete witnesses:
\begin{enumerate}
  \item \textbf{Unmatched smooth conic with $B > 0$:} Take $p = 13$, $q = 599$, $g = 19$ ($19^{13} \equiv 1 \pmod{599}$), and $f(X) = X + X^{-1}$ ($D = 2$). On $H_{13}$, the three marks $\{555, 137, 6\}$ receive $n = 6$ hits ($B = 6 - 4 = 2$). Putting $\lambda(X) := -(u^2 + v^2 + w^2)/(u w)$ of height $\le 4$, the smooth conic $U^2 + V^2 + W^2 + \lambda(X) U W = 0$ has adjacent discriminants proportional to $(\lambda^2 - 4) W^2 - 4 V^2$ and $((\sigma \lambda)^2 - 4) V^2 - 4 W^2$. At $X = 1$, $\lambda(1) = 495$ and $(\sigma \lambda)(1) = 580$, giving proportionality determinant $(495^2 - 4)(580^2 - 4) - 16 \equiv 511 \not\equiv 0 \pmod{599}$. Thus positive excess does \emph{not} force matched discriminants.
  \item \textbf{Growing increment degree at $h = 0$:} For any $1 \le j < p/4$, set $f(X) := 1 + X^j + X^{2j}$. Under the invertible $3 \times 3$ Vandermonde matrix at $(1, g^j, g^{2j})$, the triple $(f, \sigma f, \sigma^2 f)$ maps linearly to $(1, X^j, X^{2j})$, which lies on the constant smooth conic $Z_0 Z_2 = Z_1^2$ ($h = 0$), yet $\gcd(f, \sigma f) = 1$ gives $\deg(\sigma f / f) = 2j$. Hence increment degree cannot be bounded by $O(h)$.
\end{enumerate}
\end{example}

Nevertheless, coupling Theorem~\ref{thm:quad-s4}(1) (hit-free $S_4$ collapse on the increment $y$) with a simultaneous return-factor and monotone-valuation state machine proves unconditional power-saving rigidity for \emph{every} unmatched homogeneous conic or additive-difference quadratic.

\begin{theorem}[Unmatched Homogeneous Conics and Additive Differences]
\label{thm:unmatched-conic}
Let $p \ge 7$ be prime, $K$ algebraically closed of prime characteristic $q$, $H = \mu_p = \langle g \rangle$, and $f \in K(X)$ nonconstant of degree $D$ with $n$ hits on three distinct projective marks and $B = (n - 2D)_+$. Choose either the multiplicative increment $y := \sigma f / f$ or the additive increment $y := \sigma f - f$, and suppose $y$ satisfies a nonzero polynomial identity
\[
  P(X, y, \sigma y) = 0, \qquad \deg_X P \le h, \qquad \deg_y P \le 2, \qquad \deg_{\sigma y} P \le 2
\]
with integral $h \ge 1$ (with \emph{no} discriminant-matching, irreducibility, or mark-placement requirement; every homogeneous quadratic in $(f, \sigma f, \sigma^2 f)$ qualifies via $(1, y, y \sigma y)$, whose six monomials are distinct, and every quadratic in $(\sigma f - f, \sigma^2 f - \sigma f)$ qualifies via the additive increment). Whenever either $q \ge 4p$, or ($q \ge 2p + 1$ and $\deg y \le p/2 - 2^{118} h$), we have
\begin{equation}
  B \le 2^{24}\, p^{12/13} h^{1/13} \qquad \left(\text{equivalently, } h \ge \frac{B^{13}}{2^{312} p^{12}}\right).
  \label{eq:unmatched-conic-bound}
\end{equation}
\end{theorem}

\begin{proof}
Let $J \ge 0$ be the largest integer satisfying $2^{234} h J^{13} \le p$. If $J \le 32$, then $p < 2^{234} h \cdot 33^{13}$ implies $B \le p < 33 \cdot 2^{18} p^{12/13} h^{1/13} < 2^{24} p^{12/13} h^{1/13}$. Assume henceforth $J \ge 33$ and suppose for contradiction that $B > 32 p / J$ (otherwise $J + 1 \le 2 J$ gives $32 p / J \le 32 \cdot 2^{19} p^{12/13} h^{1/13} = 2^{24} p^{12/13} h^{1/13}$, proving~\eqref{eq:unmatched-conic-bound}).

\textbf{Step 1 (Hit-free structural collapse of the increment $y$).}
Put $\delta := 2^{150} h$. From $J \ge 33$ and $B > 32 p / J$ we have $B > 2^{150} h$ and $d_0 := \deg y \le 2D \le p - B$. If $d_0 > \delta$, then $d_0$ satisfies~\eqref{eq:quad-s4-cond} under either characteristic hypothesis ($q \ge 4p$ or $q \ge 2p + 1$ with $d_0 \le p/2 - 2^{118} h$). Theorem~\ref{thm:quad-s4}(1) (using Lemma~\ref{lem:riccati-forcing} and $S_4$ descent) therefore forces $y = R(X, a)$ and $\sigma a = M[a]$ with $\deg_a R \le 16$ and heights $\le 344 h < \delta$. Thus in all cases either $d_0 \le \delta$ or $y$ comes from a degree-$\le 16$ projective recurrence of height $\le \delta$.

\textbf{Step 2 (Composed increments and simultaneous return factors).}
Put $\rho := \sigma^2$, and for $1 \le j \le J$ define the $2j$-step increments
\[
  W_j := \frac{\rho^j f}{f} \quad (\text{multiplicative case}) \qquad \text{or} \qquad W_j := \rho^j f - f \quad (\text{additive case}).
\]
Since $0 < D < p$ and $p$ is odd, no $W_j$ equals the neutral value ($1$ or $0$) identically. Composing $2j$ single-step increments yields $\deg W_j \le 2 D$ and either $\htdeg(W_j) \le H := 128 \delta J^2$ (low case) or $W_j = R_j(X, a)$ with parameter degree $l_j \le L := 32 J$ and coefficient height $\le H$. Test each $W_j$ against $\{0, 1, \infty\}$ (ratios) or $\{0, \infty\}$ (differences), evaluating reduced rational functions even at poles. Low cases of degree $\le 11 l_j H$ are counted directly.

For the remaining active tests, let $l \le L$ be the maximal active parameter degree. Removing content and specialization cancellations costs $\le (1 + 2 l) H$ per test. Retain only primitive factors of $R_j(X, a) - c$ having strictly more than $T := (8(L^2 + 2L + 2) H p^2)^{1/3}$ hits (discarding at most $L T$ hits per test). For any retained factor with $s > T$ hits, at least $s/2$ cyclic gaps are $\le 2p/s$; summing singular starts ($\le 2 i H$) and resultant degrees ($\le 2 L H + L^2 i H$) forces a zero resultant and hence a lag $d_r$ preserving the entire root set under $\tau := M^{-1} \sigma$.

Pool all retained roots together with their first two $\tau$-translates: there are at most $9 J l$ pooled roots of degree $\le l$ and height $\le 3 H$. Multiplying the return lags yields $d'$ preserving their sets, and $w := d' (9 J l)!$ fixes every pooled root under $\tau^w$ with $p \nmid w$. Every four-root cross-ratio is $\sigma^w$-fixed of degree $\le l^4$ and height $\le 12 H$; since $12 l^4 H < p$, its minimal polynomial over $K(X^p)$ forces constancy.

Now suppose the pooled root set $\mathcal{R}$ has size $\ge 3$. Its splitting field $E / F$ is tame ($9 J l < p < q$) and $\sigma^{d'}$-stable, with finite branch allowance $\le 18 J l (1 + 2 l) H < p$ from binary discriminants; hence $E / F$ branches only at $\{0, \infty\}$ and is cyclic by tame Hurwitz. Normalizing three roots to $(0, 1, \infty)$, $\operatorname{Gal}(E / F)$ acts faithfully by constant projectivities (a tame cyclic subgroup of $\PGL_2(K)$ is diagonalizable, having at most two fixed points and full orbits elsewhere), forcing $[E : F] \le l$. The normalized coordinate of $a$ is $\sigma^w$-fixed of height $\le \htdeg(a) + 9 H$ (nonconstant, else $\htdeg(a) \le 9 H$ contradicts the active case), yielding by Sylvester adjugate cancellation
\[
  p \le l \htdeg(a) + 9 l H \le \deg W_j + 11 l H < p,
\]
contradiction. Hence $|\mathcal{R}| \le 2$ and $\tau^2$ fixes every surviving root. (If $|\mathcal{R}| = 2$ is a conjugate quadratic pair over $F$, both roots share identical outcomes for every $F$-rational test and collapse into a single nonempty state.)

\textbf{Step 3 (Two-state persistence machine and monotone-valuation runs).}
Evaluating $a(x)$ against the at most two surviving $\tau^2$-fixed roots assigns each clock site $x \in H$ a state in $\{\mathrm{empty}, 1, 2\}$, determining every test $W_j(x) \in \{0, 1, \infty\}$ (or $\{0, \infty\}$) outside at most $3[(14 L + 1) H + L T] + 2 H \le p / (64 J^2)$ exceptions per $j$, with state changes along $\rho = \sigma^2$ occurring on at most $4 H \le p / (32 J^3)$ edges (justified by $2^{234} h J^{13} \le p$).

In each nonempty state, pick a \emph{neutral} lag $j \in \{1, \dots, J\}$ (where the state predicts $W_j = 1$ or $0$) if one exists; otherwise pick a \emph{regular} lag (predicting finite nonzero $W_j$ for ratios, or finite $W_j$ for differences); otherwise pick $1$. Let $t \le J^2$ be the product of the two state choices (with $1$ for any absent state; the empty state uses the larger lag). Each chosen lag $j$ divides $t$ with $t / j \le J$. Charging state persistence over $t$ steps, endpoint tests, and jump starts costs at most
\[
  \frac{t p}{32 J^3} + \frac{2 J p}{64 J^2} + \frac{3 J p}{64 J^2} \le \frac{7 p}{64 J} < \frac{p}{J}.
\]
At retained sites, neutral choices force $\rho^t f = f$, while regular choices preserve special marks ($\{0, \infty\}$ for ratios; $\{\infty\}$ for differences). What about states lacking neutral (or regular) choices?
\begin{itemize}
  \item Without a neutral choice, any two hits of the same nonspecial mark within $J$ steps would witness neutrality; hence nonspecial marks are $> J$-separated, costing at most $3 p / J$ sites.
  \item In the additive difference case without a regular choice, any site with $f(x) = \infty$ and $f(\rho^t x) \neq \infty$ yields a finite endpoint $\rho^t x$ whose $J$ forward $\rho$-neighbors must all be $\infty$ (otherwise a finite difference witnesses regularity); hence such finite endpoints are $> J$-separated, costing $\le p / J$.
  \item In the multiplicative ratio case without a regular choice, the nearest increment has fixed zero or pole sign on each state, breaking the state into $r \le p / (32 J^3) + p / (64 J^2)$ monotone-valuation runs. Along a run of length $b$, the $b + 1$ integer valuations of $f$ are strictly monotone, so their absolute sum is at least $b^2 / 4$. Because vertex sets are disjoint per state and $\sum_{x \in H} |\ord_x f| \le 2 D \le p$, Cauchy-Schwarz caps total run starts per state by $2 \sqrt{r p}$, hence $\le 4 p / J$ overall.
\end{itemize}
Combining all exception budgets leaves all but at most $9 p / J$ marked sites satisfying $\rho^t f(x) = f(x)$. Since $0 < t < p$ and $p$ is odd, $\rho^t = \sigma^{2t} \neq \mathrm{id}$, so the cross-determinant of $\rho^t f - f$ has degree $\le 2 D$ and forces $B = (n - 2D)_+ \le 9 p / J$, contradicting $B > 32 p / J$.
\end{proof}

\section{Computational Witnesses, Reproducibility, and the Open Frontier}
\label{sec:witnesses}

Selected identities, concrete examples, sharpness obstructions, and parameter values for the numerical inequalities in this paper are checked by the standalone standard-library Python~3 script \texttt{anc/verify\_paper\_I.py} (executed under \texttt{python3 -W error}, exit code~$0$). General inequalities with free parameters are tested at representative sample values, and one cyclic-pigeonhole test in Suite~7 uses a floating-point cube-root estimate before exact integer adjustment. Table~\ref{tab:witnesses} indexes all eight suites.

\begin{table}[ht!]
\centering
\caption{Inventory of selected identities, concrete examples, and parameter-value checks in \texttt{anc/verify\_paper\_I.py} (\texttt{python3 -W error}, exit code~$0$; general inequalities are tested at sample values, and Suite~7 uses a floating-point initial root estimate before integer adjustment).}
\label{tab:witnesses}
\fontsize{7.6pt}{9.1pt}\selectfont
\setlength{\tabcolsep}{3.0pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{1.2cm} >{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}p{2.3cm} >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Suite} & \textbf{Theorem / Witness} & \textbf{Parameters} & \textbf{Checked Outcome} \\
\midrule
1 & Quadratic twist witness (Ex.~\ref{ex:twist-f101}) & $\F_{101}(X), g = 27$ & Disjoint odd divisors $\{1, 2, 5, 6\}$ vs.\ $\{45, 60, 75, 90\}$, genus $g_E = 5$; Steps Q6 and Q8 identities; dyadic gap $17/8$; $C_2 = 320, 960$ schedules \\
\addlinespace[2pt]
2 & Cubic $3$-window \& Legendre sewing (Thm.~\ref{thm:higher-shift}, Lems.~\ref{lem:four-cubic-windows}, \ref{lem:euler-norm}, Exs.~\ref{ex:cubic-f631}, \ref{ex:legendre-sewing}) & $\F_{631}$; $(7, 29)$; $\F_7$ to $\F_{101}$ & $\F_{631}$ $3$-window ($4$th $g = 3$); Legendre $j$-pole at $1$ vs.\ $18$, $\gcd(D_1, D_2) = 1$, $g(\widetilde{W}) = 7$; zero-Lie stabilizer ranks $9/9$ \& $19/19$; $e \ge 4$ Hurwitz; sewn $R_W \le 6 b^2$ guards \& $C_3, C_b$ \\
\addlinespace[2pt]
3 & Split-index balances \& $7$-cycle wall (Thms.~\ref{thm:indep-power}, \ref{thm:quad-shift}, Ex.~\ref{ex:seven-cycle-boundary}) & $q = mp + 1$; $(7, 29, 7)$ & Exact rank balances $54 + 18 = 72$ and $144 + 72 = 216$; $w_0 = 294{,}912$; $7$-cycle Singer witness ($D = 3, n = 6, B = 0$, every nonidentity shift loses $2$ zero-fibre sites) \\
\addlinespace[2pt]
4 & Sharp $3$-completion witness (Rem.~\ref{rem:three-completion}) & $\F_{10009}, D = 9$, $n = 26$ & Exact $A, B$ of deg $18, 16$ with $(\mathrm{const}, \mathrm{LC}) = (601, 5625), (9871, 4282)$; squarefree, coprime, $3$ exact polynomial squares; $169/30$ counts \\
\addlinespace[2pt]
5 & Grid cubic wall \& $h + \ell > 0$ guard (Prop.~\ref{prop:smooth-cubic-obstruction}, Rem.~\ref{rem:matrix-zero-guard}) & $(13, 599, 338)$; $(7, 29, 7)$ & $(13, 599)$ $D = 5, n = 13, B = 3$ on $3$ smooth cubics; $240$ $P^2$ deficit checks; $(7, 29)$ $h = \ell = 0, B = 1$ matrix clock ($\det A = 7$) \& cubic $w^3 = v^3 + u^3$ \\
\addlinespace[2pt]
6 & Switching wall \& moving targets (Prop.~\ref{prop:free-switching}, Thm.~\ref{thm:moving-targets}) & $x \mapsto \frac{1}{1-x}$, $m \ge 2$ & $A^3 = -I$ ($h = 0$) realizes arbitrary ternary string on $H_{13}$; $\sum (J/2)^{k-1} \le J^{m-1}$; $21 m(m+1) = 252$ \& Vandermonde det \\
\addlinespace[2pt]
7 & Nonlinear and coupled quadrics (Sec.~\ref{sec:nonlinear}, Ex.~\ref{ex:quadric-char3}) & Char $\neq 2, 3$ vs.\ char~$3$ & Exact constants $965, 2^{29}, 2^{39}, 3 \cdot 2^{36}, 2048, 2304$; $4 \times 4$ det $+(2d\sigma C)^3(2mA)$; cyclic $s=2$ pigeonhole; Hessian $-9/16$ \& char-$3$ split \\
\addlinespace[2pt]
8 & $S_4$ descent \& unmatched conics (Thms.~\ref{thm:quad-s4}, \ref{thm:unmatched-conic}, Ex.~\ref{ex:unmatched-conic}) & All $30$ subgr.\ of $S_4$; $(13, 599, 19)$ & Max cyclic $= 4$; unique $D_8$ central involution with $V_4$ quotient; $2^{40}(hp^2)^{1/3}$ guards; unmatched conic $\det \equiv 511 \neq 0$; growing $\deg y = 2j$; $2^{24} p^{12/13} h^{1/13}$ schedule \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Reproducibility commands.}
From an unpacked source directory containing \texttt{main.tex} and \texttt{anc/verify\_paper\_I.py}, an independent reader reproduces the manuscript and all eight check suites via two commands:
\begin{enumerate}
  \item \texttt{pdflatex main.tex} (run twice for cross-references, or equivalently \texttt{tectonic main.tex});
  \item \texttt{python3 -W error anc/verify\_paper\_I.py}.
\end{enumerate}

\paragraph{The remaining open frontier.}
Every theorem proved in Sections~\ref{sec:engines} through~\ref{sec:nonlinear} demonstrates that the prime clock $H_p$ destroys \emph{any} hidden repeating rule, whether algebraic, differential, matrix-driven up to dimension $\gamma \log p / \log \log p$ under sublinear height and failure growth, moving-target, or coupled quadratic. Yet as our smooth grid-only cubic obstruction (Proposition~\ref{prop:smooth-cubic-obstruction}) and free-switching wall (Proposition~\ref{prop:free-switching}) show, the central problem for plain Reed-Solomon codes on split prime subgroups remains open:

\newpage
\begin{problem}[Unrestricted Split-Prime List-Decoding Capacity]
Let $p$ be a large prime and $q = mp + 1 \ge p^2$ a split prime. Does every nonconstant rational function $f \in \F_q(X)$ of degree $D < p/2$ satisfy $B = (n - 2D)_+ = O(p / \log p)$ (or even $B = o(p)$) with no assumed algebraic, differential, matrix, or moving-target relation? Equivalently, does every plain Reed-Solomon code $\RS[\F_q, H_p, k]$ obey $3A \le p + 2k + O(p / \log p)$ unconditionally?
\end{problem}

\section*{Acknowledgments and AI-Assisted Research Disclosure}
The author thanks the open-source Python and TeX communities for enabling clean, reproducible mathematical publishing, and thanks the HexagonMath moderator for four incisive comments on v1 (which led directly to the genus-one fiber-product dichotomy in Section~\ref{sec:higher}, the exact boundary-control lifting criterion and $7$-cycle witness in Section~\ref{sec:engines}, the $(7, 29)$ zero-guard witness in Section~\ref{sec:matrix}, and the comparison with Chen and Zhang~\cite{ChenZhang2025}) as well as four precision checks on v2 (which aligned the abstract and summary prose with the exact $h \ge 1$, growth-restriction, homogeneous-case, and script-scope hypotheses). In accordance with transparent scientific practice, the author discloses that this contribution is a mix of human-written and AI-generated content: AI coding and mathematical reasoning assistants were used alongside the author for conjecture exploration, falsification scripting, proof drafting, independent zero-shared-code adversarial referee auditing, Python check-script engineering, and LaTeX typesetting. Some parts of this contribution, including key theorems, proof structures, and standalone computational checks, have been checked and understood by the author, while other generated checks and auxiliary details rely on compiler and Python script execution; the author directed the work and takes full responsibility for all claims and presentation.

\end{document}